\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hcentering,textwidth=156mm,textheight=243mm,
            headheight=14pt,headsep=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{microtype,booktabs,array,tabularx,enumitem}
\usepackage{tikz}
\usetikzlibrary{calc,decorations.markings}
\tikzset{directed/.style={postaction={decorate},decoration={markings,
  mark=at position .52 with {\arrow{latex}}}}}
\usepackage[hidelinks,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\setlist{topsep=4pt,itemsep=3pt,leftmargin=1.8em}
\renewcommand{\arraystretch}{1.17}
\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    {\small\scshape\authors\par}
    \vspace{4pt}
    \footnotesize
    \def\address##1##2{##2\par}
    \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}
    \addresses
  \end{center}
  \global\let\addresses\@empty
}
\makeatother

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\epsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\kb}{K_\mathrm{bare}}
\newcommand{\ke}{K_\mathrm{eff}}
\newcommand{\calB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}

\newcommand{\cA}{\mathcal A}
\newcommand{\cF}{\mathcal F}
\newcommand{\cV}{\mathcal V}
\newcommand{\one}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\arcosh}{arcosh}
\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\diag}{diag}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\hypersetup{pdftitle={Hyperbolic volume in a twelve-source Einstein amplitude},pdfauthor={Ce Shen},
  pdfkeywords={Three-dimensional gravity, hyperbolic tetrahedra, quantum transport, steepest descent, trivalent vertices, BTZ geometry}}

\title[Hyperbolic volume in an Einstein amplitude]{Hyperbolic volume in a twelve-source\\ Einstein amplitude}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
  Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 27, 2026}
\subjclass[2020]{Primary 83C45. Secondary 41A60}
\keywords{Three-dimensional gravity, hyperbolic tetrahedra, quantum transport,
  steepest descent, trivalent vertices, BTZ geometry}

\begin{document}
\begin{abstract}
We compute a twelve-source overlap in a specified Hamiltonian quantization of three-dimensional gravity. In a joint heavy-source limit with \(\ell/(4G_N)=-1-1/p\), the matched classical actions cancel in the modulus, yet \(-\log|\mathcal A_{12}|=pV(a)/\pi+O(\log p)\). A finite chain explains why. Its imaginary quasimomentum gives a hyperbolic edge length, whose integral determines the volume \(V(a)\). We obtain the phase and absolute prefactor and derive a local length contour for the doubled geometry. We state the extra input needed to relate it to a metric path integral.
\end{abstract}
\maketitle

\section*{Two ways of grouping twelve sources}

Mark each end of each edge of a tetrahedron. Group the twelve marks by vertex into four triples, or by edge into six pairs. Replace them by identical spinless sources in a ball and prepare each group in its vacuum channel. What is the amplitude for changing the grouping?

\begin{figure}[h!]
\centering
\begin{tikzpicture}[font=\small]
 \foreach \x/\k/\name in {0/0/P,6.2/1/Q}{
  \begin{scope}[xshift=\x cm]
   \coordinate (A) at (0,3.05);
   \coordinate (B) at (-1.92,0);
   \coordinate (C) at (1.92,0);
   \coordinate (D) at (0,1.08);
   \foreach \v/\w in {A/B,A/C,A/D,B/C,B/D,C/D}{
    \coordinate (u) at ($(\v)!.37cm!(\w)$);
    \coordinate (v) at ($(\w)!.37cm!(\v)$);
    \ifnum\k=0
     \draw[thin,densely dotted] ($(\v)!.49cm!(\w)$)--($(\w)!.49cm!(\v)$);
    \else
     \draw (u)--(v);
    \fi
    \fill (u) circle (1.32pt) (v) circle (1.32pt);
   }
   \foreach \v in {A,B,C,D}{
    \ifnum\k=0 \draw (\v) circle (.49cm); \fi
    \node[inner sep=0pt] at (\v) {\(\v\)};
   }
   \node at (0,-.81) {\(\name\)};
  \end{scope}
 }
\end{tikzpicture}
\caption{The twelve sources grouped by vertex (\(P\)) or by edge (\(Q\)). Each circle encloses a triple. Each solid segment joins a pair, for example \(AB\) and \(BA\). The dotted lines indicate incidence only.}
\label{fig:incidences}
\end{figure}

Let \(Z_W\) compare the preparations and let \(Z_P,Z_Q\) compare each one with itself. Write the weight as \(e^{-I}=e^{\ii S_L}\). On matched classical branches \(\operatorname{Re} I_W\) equals the mean of the two reference values and drops out of the modulus. Yet for the family of sources specified below we find
\[
 \mathcal A_{12}=\frac{Z_W}{\sqrt{Z_PZ_Q}},\qquad
 -\log|\mathcal A_{12}|=\frac{p}{\pi}V(a)+O(\log p),
 \qquad \frac{\ell}{4G_N}=-1-\frac1p .
\]
Here \(V(a)\) is the volume of a regular hyperbolic tetrahedron of curvature \(-1\) and interior dihedral angle \(\pi-a\). It tends to a positive constant. How does a large action arise while the bare coupling stays finite?

\clearpage
\section*{The origin of the volume}

\noindent\textit{Where the large parameter enters.}
A circular cut carries an angular mode of winding \(2n+1\) in Assumption~\ref{ass:metric}. In a separate clock test at time \(\pi/2\) the phase simplifies since \(n(n+1)\) is even. With \(\ee=2\pi/p\) and \(t_n=(n+1/2)\ee\),
\[
 e^{-\ii\pi(1+1/p)n(n+1)}
   =e^{-\ii\pi n(n+1)/p}
   =e^{-\ii t_n^2/(2\ee)+\ii\ee/8}.
\]
For \(n\) of order \(p\) this leaves a collective phase on the scale \(\ee\), with the original \(G_N\) in the local mass constraint. The clock does not set the twelve source times. Their ordered exchange gives the conjugate quadratic phase.

\smallskip
\noindent\textit{A finite chain.}
Close the common pairs. The four-hole overlap \(U_{jj}=\psi_j\) is the value at site \(j\) of a normalized wave on a one-dimensional tight-binding chain. The sites are intermediate spins \(0,\ldots,N\). In the negative-link convention the hopping matrix element from \(n-1\) to \(n\) is \(-b_n\). For the selected eigenvalue \(2\cos a\) of \(Y\),
\[
 b_{n+1}\psi_{n+1}+b_n\psi_{n-1}=d_n\psi_n,\qquad d_n=Y_{nn}-2\cos a .
\]
This chain describes the reduced spectrum. Put \(p=25M,\ j=8M,\ a=t_j,\ c=-\cos a\). In the interior, freeze the coefficients at \(b(t)=1-c^2\sec^2(t/2)\) and \(d(t)=2[1-b(t)]-2\cos a\). Try \(\psi_{n+1}/\psi_n=e^{\ii k(t)}\). The two regions obey
\[
 \underbrace{2b(t)\cos k(t)=d(t)}_{t<t_c\ \text{(allowed)}},
 \qquad
 \underbrace{2b(t)\cosh L(t)=d(t)}_{t>t_c\ \text{(forbidden)}} .
\]
The last row, \(b_{N+1}=0\), selects the decaying branch \(k=\ii L\) with ratio \(e^{-L}\) (Proposition~\ref{prop:wall}). Thus \(S'=L\) for \(\psi_n\sim e^{-S(t_n)/\ee}\). Inverting the Gram matrix of four face normals gives
\[
 \frac{d(t)}{2b(t)}=\frac{1+c}{1-c^2\sec^2(t/2)}-1=\cosh L(t).
\]
The magnitude of the imaginary quasimomentum is the length of one edge in curvature-radius units. Its dihedral angle is \(\pi-t\) and the other five are \(\pi-a\). The tetrahedron collapses at \(t_c\).

\begin{figure}[h!]
\centering
\begin{tikzpicture}[font=\small,>=latex]
 \draw[->] (0,0)--(5.95,0) node[right] {\(t\)};
 \draw[->] (0,0)--(0,2.67) node[above] {\(L\)};
 \draw[thin,dashed] (4.8,0)--(4.8,2.32);
 \draw[semithick] (.76,0) .. controls (.76,.61) and (1.83,.86) .. (2.95,1.21)
    .. controls (3.75,1.46) and (4.37,1.83) .. (4.8,2.32);
 \foreach \x/\lab in {.76/t_c,4.8/a}
   \draw (\x,0)--++(0,-.08) node[below] {\(\lab\)};
 \node at (3.48,.63) {\(2V(a)\)};
 \fill (4.8,2.32) circle (1.25pt) node[right] {\(L(a)\)};
 \begin{scope}[xshift=7.65cm]
  \coordinate (A) at (0,1.38); \coordinate (B) at (4.4,1.38);
  \coordinate (C) at (1.54,2.84); \coordinate (D) at (1.39,-.08);
  \draw (A)--(C)--(B)--(D)--cycle;
  \draw[thin,dashed] (C)--(D);
  \draw[semithick] (A)--(B);
  \node[above] at (.85,1.38) {\(L(t)\)};
  \begin{scope}[shift={(1.87,1.38)}]
   \draw[thin] (39:.93)--(0,0)--(-39:.93);
   \draw[thin] (-39:.55) arc (-39:39:.55);
   \node[above] at (1.13,0) {\(\pi-t\)};
  \end{scope}
 \end{scope}
\end{tikzpicture}
\caption{The area under the length curve from \(t_c\) to \(a\) is \(2V(a)\). Only the dihedral angle \(\pi-t\) at the marked edge varies. The dashed edge lies behind it.}
\label{fig:barrier}
\end{figure}

For this one-edge variation the Schl\"afli formula gives \(2\,\dd V=L\,\dd t\). The attenuation is
\[
 \frac1{\ee}\int_{t_c}^{a} L(t)\,\dd t=\frac{2V(a)}{\ee}=\frac{pV(a)}{\pi}.
\]
Varying all six angles together gives \(V'(a)=3L(a)\). The local dispersion relation alone leaves the sign and prefactor undetermined.

\smallskip
\noindent\textit{Which motion is tunneling?}
This is tunneling between preparations in the intermediate spin variable. How many metric histories contribute to either preparation remains open. We keep track of the integration contour to see what a metric description requires.
\clearpage
\tableofcontents
\par\vspace{1.5em}
\pdfbookmark[1]{Notation at a glance}{notation}
\begin{center}
\textsc{Notation at a glance}
\end{center}
\smallskip
\begingroup
\small
\renewcommand{\arraystretch}{1.22}
\noindent\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
\multicolumn{2}{@{}l}{\emph{The finite system}}\\[2pt]
\(p=25M,\quad j=8M\) & The large parameter and the spin selected in both preparations.\\
\(\ee=2\pi/p,\quad t_n=(n+\tfrac12)\ee\) & The mesh spacing and the angle of channel \(n\), with \(0\le n\le N=p-2-2j\). We write \(t\) for the continuous angle.\\
\(a=t_j,\quad c=-\cos a\) & The external angle at the current \(p\). In an exponential, replacing \(a\) by its limit \(16\pi/25\) can change the prefactor.\\
\(D_n=\sin t_n/\sin(\pi/p)\) & Quantum dimension of channel \(n\).\\
\(k(t),\quad Q_0(t)=\int_0^t k(v)\,\dd v\) & Local quasimomentum and accumulated phase in the convention with negative hopping matrix elements.\\
\midrule
\multicolumn{2}{@{}l}{\emph{The tetrahedron and its double}}\\[2pt]
\(t_c,\quad \cos(t_c/2)\cos(a/2)=c\) & Real turning angle. Here \(k(t_c)=0\). Beyond it the decaying branch has \(k(t)=\ii L(t)\).\\
\(V(a),\quad\Delta=\sqrt{-\det G(a)}\) & Volume at curvature \(-1\) and the positive root from the Gram matrix of outward unit normals. The diagonal entries are \(1\), the others \(-c\).\\
\(t_0=x_0-\ii y_0,\quad y_0>0\) & Complex saddle of the winding sum, with \(\cos t_0=c^2+\ii\Delta\). We reserve \(t_0\) for this point and write the first mesh angle as \(\theta=\ee/2\).\\
\(\Lambda_0=2y_0\) & Length of the marked closed axis in the double.\\
\midrule
\multicolumn{2}{@{}l}{\emph{Amplitudes}}\\[2pt]
\(U_{jj},\quad A_j=H_j^2U_{jj}\) & Four-hole overlap and its ordered phase convention, with \(H_n=(-1)^n e^{\ii\pi n(n+1)/p}\).\\
\(\mathcal A_{12}=Z_W/\sqrt{Z_PZ_Q}\) & Normalized twelve-source amplitude. The leading closure contributes \(H_j^8 D_j^{-4}\) to the coefficient of \(U_{jj}\).\\
\bottomrule
\end{tabularx}
\endgroup
\clearpage

\section{Two preparations and their normalized overlap}\label{sec:prem}

\noindent\textit{Which amplitude?}
Write \(U_{jj}\) for the overlap of the two unit states on the four-holed surface. In a third basis the states have identical probabilities \(\mu_l\) and differ by exchange phases. Writing \(H_l=(-1)^l e^{\ii\pi l(l+1)/p}\) and \(D_j=\sin a/\sin(\pi/p)\), the quantum dimension of the external spin, we will obtain
\[
 A_j=\sum_l\mu_l H_l=H_j^2U_{jj},\qquad
 \lambda_p=H_j^6D_j^{-4}A_j,\qquad
 \mathcal A_{12}=\lambda_p[1+O(e^{-p})].
\]
The last estimate uses the positions of Theorem~\ref{th:main}. The probability on the four-holed surface is \(|A_j|^2\). Closing the twelve ends multiplies it by \(D_j^{-8}\). The corresponding double has volume \(2V\). Its dimensionless action at the smooth axis is \(J_{\rm ax}=4V\), so \(J_{\rm ax}/\ee=2pV/\pi\), twice the amplitude exponent.

Theorem \ref{th:finite} starts from the finite matrices in Section \ref{sec:cut}. Sections \ref{sec:barrier}--\ref{sec:winding} determine the decay, normalization and orientation. Theorem \ref{th:main} uses the additional map from metric preparations to those matrices. Section \ref{sec:geometry} reconstructs a local metric action from the ordered integral and its conjugate. Section \ref{sec:boundaries} tests the resulting tube with its marking held fixed.

\subsection{Positions, times and phases}
In a ball with a common collapsed end put
\begin{equation}\label{eq:scales}
 \begin{gathered}
 \kb=\ell/(4G_N)=-g,\qquad g=1+1/p,\qquad p=25M,\quad
 j=8M,\quad d=2j,\quad r=2j+1,\\
 \theta=\pi/p,\quad q=e^{\ii\theta},\quad \ee=2\theta,\quad
 t_n=(n+1/2)\ee,\quad a=t_j,\quad c=-\cos a,\quad N=p-2-2j,\\
 {}[k]=\sin(k\theta)/\sin\theta,\quad [k]!=\prod_{i=1}^k[i],\qquad
 D_n=[2n+1],\quad H_n=(-1)^n q^{n(n+1)} .
 \end{gathered}
\end{equation}
We take \(M\) sufficiently large. In particular \(1/3<c<1/2\). Work in units of \(\ell\) unless it is displayed. Each physical ray has degree \(r\) and \(\ell m=gd\). Its transverse angle is \(2\pi r\). A different angle, \(2(\pi-a)\), will be read in the doubled collective geometry.

\smallskip
\noindent\textit{What is held fixed?}
At each \(p\) the three preparations have the same twelve sources.
Across the sequence the sources become heavy. In fact
\[
 j=8p/25,\quad d=16p/25,\quad \ell m=16(p+1)/25,\quad
 N=9p/25-2,\quad J=6d=96p/25 .
\]
The weight \(h(j)\) in \eqref{eq:weight} grows as \(p^2\).
The number \(J\) of integrated pole positions and the number \(N+1\)
of channels both grow linearly, although \(\kb\to-1\).
The width \(\delta=e^{-p^3}\) below is sufficient to resolve an
exponentially small signal. Section~\ref{sec:cut} gives the estimate
behind that choice.

Label the vertices \(A,B,C,D\) and the edges \(AB,AC,AD,BC,BD,CD\) from zero. Label the twelve incidences from one in the order
\[
 (AB,AC,AD,\ BA,BC,BD,\ CA,CB,CD,\ DA,DB,DC).
\]
The two groupings in Figure~\ref{fig:incidences} now specify which entries of this list belong together.

If incidence \(i\) belongs to vertex \(v_i\) and edge \(e_i\), set
\begin{equation}\label{eq:places}
 u_i=10v_i+i\delta,\qquad \widetilde u_i=100+17e_i+i\delta,\qquad
 x_i=(\widetilde u_i+u_i)/2,\qquad T_i=(\widetilde u_i-u_i)/2 .
\end{equation}
The index \(i\) is an integer. We use \(\ii\) for the imaginary unit. Let \(P,Q\) be the conjugate preparations of the lists \(u,\widetilde u\), respectively. \(W\) joins the two different lists. Continue the first from edge order to incidence order at heights \(+(13-i)\eta\), keeping the other at heights \(-(13-i)\eta\). Send \(\eta\downarrow0\) at fixed \(p,\delta>0\). In chronological order the positive adjacent interchanges are
\begin{equation}\label{eq:braid}
 \calB=(2,4,3,6,5,8,7,6,8,10,9).
\end{equation}
One can check the word by starting with the incidences of each edge adjacent, in their original relative order. Every inversion occurs once. Fix the plane frames by translation of identical triple offsets and the positive two-point response. Reversing the continuation conjugates the oriented result.

\subsection{Logical status}
\begin{assumption}[Metric preparation]\label{ass:metric}
Use the following prescription on the common conic end.
\begin{enumerate}[label=(\roman*)]
\item Keep the connected reduction of the metric constraints, with a common limiting projective connection and no extra state at the collapsed vertex. At a material tube each unmeasured relative gauge coordinate at the final time is integrated on the full real line.
\item Use the unshifted symplectic coefficient, the common positive-frequency character for all retained planes described below, the plane current algebra and stress improvement in Section \ref{sec:metric}, normal ordering of linear jumps, and the lowest-weight source with no additional local species. A regular hole carries the constant state in position polarization.
\item Use the real conjugate preparation, its compact intersection pairing after removing its radical, and the forward continuation of \eqref{eq:places}. At collisions use the symmetric coefficient domain and the extension \eqref{eq:shift}. Fix the same local subtraction at every occurrence of a source.
\item Use the canonical Liouville measure on regular patches. Sew the current kernels in the neutral sphere sector with the affine frame at infinity fixed, one ordinary integration per simple pole and the simultaneous permutation quotient. Take the nonzero modes in the plane vacuum, with no additional position-dependent determinant, sector sum or contact functional. Fix endpoint phases by the translated triple and the positive pair convention of Section \ref{sec:prem}.
\end{enumerate}
\end{assumption}
The last clause specifies how the local reductions are used globally. The metric computation below tests their symplectic normalization. It does not show that the omitted metric, gauge and chart degrees of freedom have a constant combined determinant across singular strata. No entry of a transition matrix or coefficient of a steepest descent cycle is part of the prescription.

\begin{theorem}[Ordered volume law]\label{th:main}
Under Assumption \ref{ass:metric}, set \(\delta=e^{-p^3}\). Let \(G\) have diagonal one and all off-diagonal entries \(-c\), let \(\Delta=\sqrt{-\det G}\), and let \(V(a)\) be the volume of the compact tetrahedron with outward normal Gram matrix \(G\). Then
\begin{equation}\label{eq:law}
 \boxed{\displaystyle
 \frac{Z_W}{\sqrt{Z_PZ_Q}}=H_j^8(-1)^M
 \frac{\sin^4\theta}{\sin^3 a\sqrt{p\Delta}}\,
 e^{-pV(a)/\pi}\,[1+O(p^{-1})] .}
\end{equation}
The relative displacement error in replacing the normalized amplitude by \(\lambda_p\) of \eqref{eq:vacuum} is \(O(e^{-p})\). The two finite contour coefficients are specified in Theorem \ref{th:finite}.
\end{theorem}
No asymptotic here is asserted uniformly up to the ideal or flat wall. In particular \(a\) in the exponential is the running angle. Replacing it by \(16\pi/25\) before extracting the prefactor changes a finite factor. We give the exact normalization before taking the large-\(p\) limit.

\smallskip
\noindent\textit{Where the preparation enters.}
The full relative gauge integral projects onto the mass constraint \eqref{eq:mass}. The unshifted coefficient fixes \(g\) in the angular symplectic form. With the common frequency prescription the missing oscillator gives \eqref{eq:weight}. Plane normal ordering and the lowest-weight choice fix the local powers in \eqref{eq:real}. The constant cap leaves ordinary positions to be integrated. Their collision extension \eqref{eq:shift} matters even for the exponent, as the screening example in Section \ref{sec:position} illustrates. The compact pairing supplies the unit lines, the maximum spin (the upper wall) and the reference norms. Once \eqref{eq:input} is fixed, the transport exponent and the unit prefactor follow. The cups supply \(D_j^{-4}\) together with the planar normalization, and the continuation fixes the orientation of \(H_j^8\). Reversing the exchange orientation conjugates the answer. We make no stability claim under changes that alter the finite input.

\smallskip
\noindent\textit{Comparison with recoupling asymptotics.}
In their analysis of quantum \(6j\)-symbols Taylor and Woodward separate the forbidden region from the regimes covered by their oscillatory asymptotics \cite[Section 8]{TW}. The distinction matters here. An absolute error small on the oscillatory scale can exceed the entire forbidden amplitude. Belletti and Yang relate generalized hyperbolic volumes to the logarithmic asymptotics at \(e^{2\pi\ii/r}\) for odd \(r\) \cite[Theorem 1.4]{BY}. Their theorem requires a negative diagonal cofactor of the angle Gram matrix. In our compact regular case all four equal \((1+c)^2(1-2c)>0\), and the sine root is \(e^{\pi\ii/p}\). The manifold volume conjectures of Chen and Yang \cite{CY} concern invariants obtained after gluing. Here one ordered matrix element survives, with a phase and two reference norms. We compute it on a single sequence of equal labels. The planar scalar, the unit overlap and the twelve-source ratio already differ in their powers of \(p\).

\section{What do the metric constraints fix?}\label{sec:metric}
Which variables still distinguish the preparations once the matched actions have canceled in the modulus? The constraints leave data on each cut. We must say how to quantize and pair these data.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.22\linewidth}YY@{}}
\toprule
Step & Result & Input or choice \\
\midrule
Radial constraint & The mass fixes the exterior cone on the projected branch. &
We integrate the unobserved relative end over the full line. \\
Angular reduction & The boundary symplectic form fixes the signs of the mode planes. &
We choose the frequency prescription and the quantum stress tensor. \\
Regular holes & A simple pole of the map has a conjugate residue. &
The zero-momentum cap leaves its position to be integrated. We specify the measure and contact extension. \\
Four-hole cut & The compact pairing gives the allowed channels and their norms. &
The order of exchange selects the third curve. \\
\bottomrule
\end{tabularx}
\end{center}
\smallskip
The finite overlap can then be computed from one column of a matrix or by a sum that keeps the measured channel explicit.

A radial cut separates two questions. What mass can a small tube carry? What data survive when two such descriptions are joined? The first question leads to a local constraint. The second leaves a relative angular coordinate, whose rotation is the source of the phase in the introduction.
\subsection{A radial constraint including the putative horizon}
Our forward weight is \(e^{\ii S_L}\) with
\begin{equation}\label{eq:metric}
 S_L=\frac{1}{16\pi G_N}\int\sqrt{-g_\mathrm{met}}\,(R+2/\ell^2)
 +\frac1{8\pi G_N}\int_{\partial}\epsilon_n\sqrt{|\gamma|}\,\mathcal{K}
 +S_\mathrm{ct}+S_\mathrm{end}-\sum_i m_i\int_{\gamma_i}\dd s .
\end{equation}
The sign \(\epsilon_n\) is the squared unit normal. Use a spinless tube in which the circumference coordinate \(\rho\) is regular. Choose one null direction \(\lambda=\pm1\) and write
\[
 E=U\dd t+V_\rho\dd\rho,\qquad
 \dd s^2=-X E^2+2\lambda E\,\dd\rho+\rho^2\dd\varphi^2,\qquad
 X=\rho^2/\ell^2+H,\quad U>0 .
\]
The determinant gives \(\sqrt{-g_\mathrm{met}}=\rho U\). At \(X=0\) the relation \(g_{\rho\rho}=2\lambda V_\rho-XV_\rho^2\) is a regular local equation for \(V_\rho\). The two choices of null chart need not be distinct metrics.

For the two-dimensional base \(h\), define \(k=(\dot V_\rho-U')/U\) and
\[
 w=\lambda\big[(X'-V_\rho\dot X/U)/2-Xk\big]E+k\,\dd\rho .
\]
The torsion equations in the coframe \(E,\lambda\dd\rho-XE/2\) give
\(UR_h=2\lambda(\dot w_\rho-w_t')\). Since \(R_3=R_h-2\Box_h\rho/\rho\), the angularly integrated bulk action is obtained by first using \(\sqrt{-h}\Box_h\rho=\partial_t(\lambda-XV_\rho)+\partial_\rho(UX)\). Since \(2\lambda w_t=UX'-V_\rho\dot X-2X(\dot V_\rho-U')\), collecting all terms gives
\[
 \frac1{8G_N}\int (V_\rho\dot H-UH')\,\dd t\,\dd\rho
 +\frac{\lambda}{4G_N}\int[\partial_t(\rho w_\rho)-\partial_\rho(\rho w_t)]\,\dd t\,\dd\rho .
\]
The outward timelike wall at \(R\) with proper lapse \(\mathcal{N}=U_R\sqrt{X_R}\) cancels the radial derivative up to \(\int \mathcal{N}(\sqrt{X_R}-R/\ell)\dd t/(4G_N)\) and a time endpoint, with the large-radius subtraction. Opposite internal wall terms cancel before any asymptotic subtraction. We choose the endpoint transform to absorb these derivatives. There is no inner wall. Keep the smooth center \(H=1,\ V_\rho=\lambda/X\) in a small germ. Use a monotone real coordinate \(q_0=f(H)\) equal to \(\sqrt H\) on the positive range in use, continued smoothly across zero after modification below that range. The pairs \(P=V_\rho/(2f'),\,W=U/(2f')\) give the canonical integral \(\int(P\dot q_0-Wq_0')/(4G_N)\). Subtract the fixed center representative in its germ, put \(P=s'\), and take \(s(R)=0\). With the center value fixed, the spatial boundary term from \(s'\dot q_0\) vanishes. Integrating by parts in time and choosing the particle end transform \(ms(0)\) gives
\begin{equation}\label{eq:jump}
 \int\dd t\left[\int\frac{q_0'}{4G_N}(\dot s-W)\dd\rho
                         +m(\dot s(0)-W(0))\right] .
\end{equation}
For clarity, take a time lattice with the left endpoint of \(s\) fixed and the right one unmeasured. For a radial cell write \(C_b=\Delta q_0/(4G_N)+m\one_{\rm first}\) at time step \(b\). Its kinetic sum is
\[
 \sum_{b=1}^L C_b(s_b-s_{b-1})= C_Ls_L-C_1s_0+
                      \sum_{b=1}^{L-1}(C_b-C_{b+1})s_b .
\]
This step fixes a contour. For instance, when \(\lambda=1\) and \(X>0\), requiring the coordinate slice to be spacelike would impose \(0<V_\rho<2/X\). Such a restriction would couple the end variables and invalidate the independent Fourier projections. We allow unrestricted relative gauge coordinates in this polarization. The full \(s_L\) integral with measure \(\dd s_L/(2\pi)\) enforces \(C_L=0\). Intermediate integrals propagate this zero through the lattice. We work in the local canonical chart with independent relative end coordinates after fixing the center germ. The difference operator from \(s\) to \(P\) has field-independent Jacobian with the outer value fixed. The positive clock factor is then divided by the same gauge volume in all three preparations. With \(q_0(0)=1\) the result is
\begin{equation}\label{eq:mass}
 \nu=1-4G_Nm,\quad H_\mathrm{out}=\nu^2,\quad
 \ell E_\mathrm{cl}=-\kb\nu^2/2,\qquad
 \nu=1+d\ \Longrightarrow\ \ell m=g d .
\end{equation}
This local integral includes a candidate sign change of \(X\) before projection. It has no negative-\(H_\mathrm{out}\) support after the center constraint. It is important that the gauge end was free. With both ends observed a half-line Fourier transform of a positive duration has a principal value as well as a delta. Nor does this tube calculation settle the topology away from the material segment.

The angular functions do not all disappear in this calculation. In a caustic-free radial null chart take \(V_\rho=0\) and replace the last square by \(\rho^2(\dd\varphi+A\,\dd t)^2\). With angular derivatives denoted by subscripts, the momenta and the radial Hamiltonian density in the same bulk normalization are
\[
 \Pi=X-\frac{2\lambda\rho A_\varphi}{U},\quad
 J=\frac{\rho^3 A_\rho}{U}+\lambda\rho(\log U)_\varphi,\quad
 \mathcal{H}_\rho=\frac{UJ^2}{2\rho^3}-\frac{\lambda U_\varphi J}{\rho^2}
                         -\frac{2\rho U}{\ell^2}.
\]
One way to check the bulk reduction is to set \(d_U=(\log U)_\varphi\). The inverse has \(g^{t\rho}=\lambda/U,\ g^{\rho\varphi}=-\lambda A/U,\ g^{\varphi\varphi}=1/\rho^2\). With \(b=\lambda\rho^2 A_\rho/(2U)+d_U/2\) the nonzero Christoffel entries for lower pairs \(\rho\rho,\rho\varphi\) are \(U'/U\) in the radial row of the first pair and \(b,1/\rho\) in the radial and angular rows of the second. Contraction gives \(R_{\rho\rho}=U'/(\rho U)\) and \(R_{\rho\varphi}=b'+b/\rho-d_U'\). Thus up to divergences the \(X,A\) variations of the density are \(U'\) and \(-2\lambda\rho R_{\rho\varphi}\). They are reproduced by
\[
 \left(X-\frac{2\lambda\rho A_\varphi}{U}\right)U'
 +\frac{\rho^3}{2U}\left(A_\rho+\frac{\lambda U_\varphi}{\rho^2}\right)^2
 +\frac{2\rho U}{\ell^2}.
\]
At \(X=A=0\), the two-dimensional slices at fixed angle have intrinsic scalar curvature \(-2\lambda\partial_t(\log U)'/U\), a time divergence after multiplication by \(\rho U\). Their extrinsic curvature is the induced metric times \(d_U/(2\rho)\), giving \(Ud_U^2/(2\rho)\) in the density. This checks the term independent of \(X,A\). Legendre transformation in \(A_\rho\) gives the displayed Hamiltonian.

Integrating the multiplier \(\Pi\) and the shift \(A\) propagates radial constants \(U,J\) in the corresponding end polarization. Relative angular markings remain at a join. For a related null gauge and corner terms see \cite{GGZ}. Our calculation fixes areal radius and uses the canonical measure in this chart. Here the first-order radial integrand, up to end terms and a common factor, is \(\Pi U'+J A_\rho-\mathcal H_\rho\). In particular the \(J\) equation gives \(A_\rho=UJ/\rho^3-\lambda U_\varphi/\rho^2\), and the \(\Pi,A\) equations give \(U'=J'=0\). The Fourier interpretation requires unrestricted conjugates in this local polarization. It supplies no global change of measure at a caustic. Below \(J\) counts the regular holes.

\subsection{Why the normalized classical difference vanishes}
For a single matched classical branch write \(e^{\ii S_L}=e^{-I}\),
so \(I=-\ii S_L\) on the chosen lift. Start on the conjugate section
by setting \(t_L=-\ii\tau\) in a regular time chart. Continue the
oriented volume, normal and induced measure together, including the
boundary and subtraction terms in \eqref{eq:metric}. For a timelike
boundary with spacelike normal the Euclidean bulk and extrinsic curvature
terms in \(I\) then have coefficients \(-1/(16\pi G_N)\) and
\(-1/(8\pi G_N)\), respectively. The proper-time term gives
\(+m_i\int\dd s_E\). The area counterterm is \(+A/(8\pi G_N\ell)\)
in physical units. Continue the regulated end terms along the same
paths, choosing the same real subtraction on conjugate data.
These are conventions for comparing stationary values. No rotation
of a full field integration cycle is assumed.

Take the same smooth rounding and the same plane-distance subtraction on a matched triple of solutions. For a large unit-lapse collar at radius \(B\) the integrated area has the expansion
\[
 A(B)=a_+e^{2B}+a_0+a_-e^{-2B},\qquad
 a_0=-\pi\Big(2+\sum_i(r_i-1)\Big).
\]
The constant follows by integrating the two-dimensional curvature including the conic germs. The singular line curvature cancels the particle action. The remaining on-shell expression is
\(\kb [V(B)-A'(B)/2+A(B)/2]/\pi\).
Subtracting \(a_+e^{2B}/2+a_0B\) from \(V(B)\) gives
\(I_\mathrm{fp}=\kb(V_\mathrm{fp}+a_0/2)/\pi\).

Here is the local separation of the two on-shell variations. Use independent coordinates \(z,w\) with plane representative \(\dd z\,\dd w\) and developing functions \(F(z),G(w)\). A developing map is a local coordinate into the constant-curvature model, defined up to a change of projective frame. Its Schwarzian is independent of that frame. Write \(v=(F,1)^{\mathsf T}/\sqrt{F'}\), \(u=(1,-G)/\sqrt{G'}\). Then \(v''=V_z v,\ u''=V_w u\) with \(V_z=-\{F,z\}/2\), and likewise for \(w\). The two null coefficients of the collar are \(vu/2,2v'u'\). Differentiating \(e^B vu/2+2e^{-B}v'u'\) and taking the negative determinant gives the finite metric coefficients \(V_z,V_w,0\) in entries \(zz,ww,zw\), respectively. The Dirichlet stresses are \(T=-\kb V_z,\ \widetilde T=-\kb V_w\). For compactly supported displacements \(\xi,\widetilde\xi\) holomorphic in their respective source disks, the variation is
\[
 \delta I_\mathrm{plane}=\frac1\pi\int(T\partial_w\xi+\widetilde T\partial_z\widetilde\xi)
       \frac{\ii}2\dd z\wedge\dd w+
       \sum_i h_i^\mathrm{cl}(\partial_z\xi_i+\partial_w\widetilde\xi_i),
 \quad h_i^\mathrm{cl}=\frac{g(r_i^2-1)}4 .
\]
The contact coefficient includes rescaling the small cutoff in the background distance. Equivalently the conic curvature and the logarithmic rounding contribute \(g(r_i-1)/2\) and \(g(r_i-1)^2/4\) to the chiral coefficient. Stokes' theorem gives negative residues. The double-pole derivatives cancel the contact terms, leaving \(-\sum_i(c_i\dd z_i+\tilde c_i\dd w_i)\) for the two simple-pole coefficients. Thus the two position variations separate on the transported branch.

To integrate this identity we require that the chiral developing maps on the matched branch are continued independently, with the same diagonal base point and the same lifted paths for each list when it occurs twice. In particular the simple residues in the first list are functions of that list alone, and likewise in the second. In a meromorphic degree chart with isolated critical pencils this holds on a nonsingular sheet by the implicit function theorem. Write \(F_u,F_{\widetilde u}\) here for primitives of the variations, distinct from the developing map \(F(z)\). Integrating the two residue one-forms along the chosen paths now gives real parts \(2\Re F_u+C\), \(2\Re F_{\widetilde u}+C\), and \(\Re F_u+\Re F_{\widetilde u}+C\), respectively. Matching fixes the single real constant \(C\). With conjugate lifts and real reference end terms, each reference is its own conjugate, so \(I_P,I_Q\) are real. If separate overall phases are retained, take real parts of both reference actions as well. This argument does not compare different sheets or establish equality of real parts for arbitrary periods. On this matching alone
\begin{equation}\label{eq:zero}
 \Re I_W-\tfrac12(I_P+I_Q)=0 .
\end{equation}
The qualification is essential. There is no use of \eqref{eq:zero} to assign a coefficient to an individual microscopic descent. The subsequent estimate sums the preparation before estimating the normalized overlap. In particular \eqref{eq:zero} is neither an input to Theorem~\ref{th:finite} nor evidence that every saddle of the original integral belongs to the matching.

\subsection{Angular modes and the missing oscillator}
\noindent\textit{From the metric momentum to a current.}
Here is the local symplectic calculation and the point at which we extend it. On a regular invertible patch use the coframe \(e\) and its torsion-free spin connection \(\omega\). Write \(A^\pm=\omega\pm e/\ell\) and use the two-dimensional trace with \(\tr(T_aT_b)=\eta_{ab}/2\). The Einstein kinetic pairing on two variations in the oriented spatial annulus is
\[
 -\frac{\kb}{2\pi}\!\int\tr\big(
 \delta_1 A^+\wedge\delta_2 A^+-\delta_1 A^-\wedge\delta_2 A^-\big).
\]
Indeed the equal-field terms cancel, leaving the antisymmetrized \(e,\omega\) pairing with coefficient \(-1/(8\pi G_N)\) in Lorentz components, obtained by varying the derivative term \(e_a\wedge\dd\omega^a/(8\pi G_N)\) in the first-order action. Eliminating torsion gives \eqref{eq:metric} locally with the chosen end polarization. We use this identity on solutions of the spatial constraints, without treating independent changes of spin frame as additional metric gauge symmetries.

For one orientation set \(\partial_\varphi F=q_c=e^{\ii X_c}\), \(f_c=e^{-\ii X_c/2}\), and let brackets denote angular average. On closure \(\langle q_c\rangle=0\). A projective frame for the flat outer connection, up to fixed radial factors, is
\[
 \mathcal G=(1+E_c F)M_c,\quad
 E_c=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
 M_c=\begin{pmatrix}0&-1/f_c\\ f_c&-f_c'\end{pmatrix}.
\]
In fact \(\mathcal G^{-1}\mathcal G'\) has zero diagonal and off-diagonal entries \(-f_c''/f_c,-1\). For a flat variation, Stokes' theorem reduces the left pairing to
\(-\kb\langle\tr(\delta_1\mathcal G\,\mathcal G^{-1}
 \partial_\varphi(\delta_2\mathcal G\,\mathcal G^{-1}))\rangle\).
The inner data are fixed or cancel between the two common ends. With \(d_i=\delta_i f_c/f_c\), the matrix \(\delta_i M_c M_c^{-1}\) has diagonal \((-d_i,d_i)\) and lower entry \(f_c^2d_i'\). After integration by parts the terms containing \(\delta_i q_c=-2q_c d_i\) cancel the commutator with \(E_c q_c\), leaving \(2\langle d_1d_2'\rangle\) in the trace. Consequently
\[
 \Omega_L=\frac g4\langle\delta X_c'\wedge\delta X_c\rangle,\qquad
 H_L=\frac{\kb}2\langle\tr[(\mathcal G^{-1}\mathcal G')^2]\rangle
       =\frac g4\langle(X_c')^2\rangle .
\]
The sign on the other rim reverses with its angle. At fixed mean and winding we use the same current form before imposing the last closure. Its restriction has the characteristic variation proportional to \(F-\langle F\rangle\), since contraction pairs this variation against \(\delta\langle q_c\rangle\). The extension and its quantum implementation are part of Assumption \ref{ass:metric}.
For \(F=e^{\ii\nu f(\varphi)}\) with \(f\) a degree-one increasing lift and \(z=e^{\ii\varphi}\), the index of the plane derivative \(\partial_z F=\nu f'e^{\ii(\nu f-\varphi)}\) is \(\nu-1\). After removing connected gauge directions the rotation generator on the real mode planes has the following quadratic part, including its constant
\[
 \Omega=2\sum_{n>0,\ n\ne\nu}s_n\,\dd\Re W_n\wedge\dd\Im W_n,\qquad
 H_\mathrm{rot}=g\nu^2/4+\sum_{n>0,\ n\ne\nu}s_n n |W_n|^2,\qquad
 s_n=\sgn(\nu-n).
\]
Indeed the infinitesimal action on a projective connection of constant value \(\nu^2/2\) is \(v\mapsto v'''+\nu^2v'\). Pairing opposite Fourier modes gives \(n(\nu^2-n^2)\) with the bare sign in \eqref{eq:scales}. Here \(X_c'=\nu f'-\ii f''/f'\) up to a constant phase convention for \(q_c\), so the quadratic energy for a real displacement \(v=f-\varphi\) is \(g\langle\nu^2(v')^2-(v'')^2\rangle/4\). Rescale the nonzero planes. The missing plane is a stabilizer. A single negative symplectic plane obstructs a positive canonical ground state with this energy ordering. Related conical orbits and their quantization are studied in \cite{Raey,Raey2}. We fix the sign and frequency prescription here independently.

This is a tangent calculation. We do not infer exact localization of a nonlinear functional integral from its Hessian. At a common cutoff above \(\nu\) we assign every retained plane the character
\[
  \sum_{r\ge0}e^{-zn(r+1/2)}=\frac{1}{2\sinh(nz/2)},\qquad \Re z>0,
\]
with the same frequency choice for both signs of \(s_n\). For \(s_n<0\) this is a prescription for the continued return. A positive Hilbert space trace of the signed quadratic Hamiltonian would diverge there. Subtract the empty disk of winding one at the same cutoff. The difference of the absent zero-point terms is \(-(\nu-1)/2\) per orientation. Thus the specified reading is
\begin{equation}\label{eq:weight}
 h_\nu=\frac{g(\nu^2-1)}4-\frac{\nu-1}{2},\qquad
 h(l)=h_{2l+1}=l^2+\frac{l(l+1)}p .
\end{equation}
A separate check uses the two chiral fields \(W_\pm\), the logarithms of the plane derivatives of the corresponding developing maps. In oriented real coordinates the prescribed local jump is
\(
 [\partial_x W_\pm(x),W_\pm(y)]=\pm4\pi\ii\,\delta(x-y)/g
\)
up to smooth terms vanishing in the local plane limit. Matching the index before sewing gives a local charge \(q_\mathrm{loc}=g(\nu-1)/2\) on each side. With the prescribed stress improvement the weight is
\(q_\mathrm{loc}^2/g+(1-1/g)q_\mathrm{loc}\), precisely \eqref{eq:weight}. A regular affine pole has index \(-2\), hence charge \(-g\) and weight one. A positive derivative would raise the assigned weight. The jump and the choice of lowest weight are both used. Explicitly, in the plane convention with \(b=\partial\log F'\) we use
\[
 [b_m,b_n]=(2m/g)\delta_{m+n,0},\qquad
 T_{\rm q}=\tfrac g4{:}b^2{:}-\tfrac{g-1}2\partial b .
\]
A state of index \(d\) has \(b_0=d\). Its double pole is \(gd^2/4+(g-1)d/2\). The coefficient of \(\partial b\) here is the quantum improvement fixed by the weight-one pole condition at \(d=-2\). The classical residue calculation in Section \ref{sec:position} uses \(-g/2\) instead.

\subsection{The first inverse-coupling test}
Consider a common time \(T_0\) and opposite angular slips \(\pm\delta_\varphi\). Write \(z_0=s+\ii T_0\) with a positive window parameter \(s\). At a common cutoff the nonmissing frequency factors cancel in the ratio of the integrated returns. The two missing pairs leave
\begin{equation}\label{eq:return}
 \mathcal{R}_\nu=
 e^{-g(\nu^2-1)z_0/2}
 \frac{\cosh(\nu z_0)-\cos(\nu\delta_\varphi)}
      {\cosh z_0-\cos\delta_\varphi}.
\end{equation}
For each missing pair this follows by multiplying the two factors \(2\sinh(n(z_0\pm\ii\delta_\varphi)/2)\). At a common zero one can keep Gaussian probes of variance \(2w\) in the real planes. The ratio in the variable \(\rho=(1-w)/(1+w)\) has the prefactor \(e^{-2h_\nu z_0}\) times
\[
 \frac{1-2\rho e^{-\nu z_0}\cos(\nu\delta_\varphi)+\rho^2e^{-2\nu z_0}}
 {1-2\rho e^{-z_0}\cos\delta_\varphi+\rho^2e^{-2z_0}} .
\]
The combination \((2\cos\delta_\varphi-e^{z_0}\partial_\rho)\mathcal{R}_{\nu,\rho}|_{\rho=0}\) isolates \(2 e^{-g(\nu^2-1)z_0/2}\cos(\nu\delta_\varphi)\) for the calibrated finite-width reading. Indeed \(2h_\nu+\nu-1=g(\nu^2-1)/2\). This removes any need for a pole bypass in the quotient of two vanishing factors.

At \(T_0=\pi/2,\ s=0,\ \nu=2n+1\), the integer \(n(n+1)\) is even. The kinetic phase reduces exactly to \(e^{-\ii\ee n(n+1)/2}\). The positive harmonic in \(y=2\delta_\varphi\) therefore gives
\begin{equation}\label{eq:kin}
 \exp\left[\frac{\ii}{\ee}\left(t_n(y_\mathrm{out}-y_\mathrm{in})-\frac12t_n^2\right)
                         +\frac{\ii\ee}{8}\right],\qquad
 \ke=\frac{2\pi}{\ee}=\frac1{g-1}=-\frac1{\kb+1}=p .
\end{equation}
The periodic sum retains a sign \((-1)^k\) on the \(k\)-th image. The positive exchange below uses the conjugate quadratic phase with the primary interchange sign. Equation \eqref{eq:kin} fixes the scale of a collective kinetic term. Alone it gives neither the last row of the spectrum nor the tunneling exponent. The local mass relation \eqref{eq:mass} is unchanged.

The clock measures a return of one cut. The experiment in
\eqref{eq:places} uses twelve distinct insertions with their own
\(T_i\), with no common wait imposed. In particular the clock factor
is \(q^{-n(n+1)}\). The positive half turn in the ordered position
calculation gives \(H_n=(-1)^n q^{n(n+1)}\) after stripping the
external factors. The sign is the interchange character. We derive
this exchange in Appendix~\ref{app:count}, without inserting the clock
response into the path integral.

The radial constraint has fixed the exterior mass parameter, and the clock has identified a possible large phase. To find out which phases the actual sources accumulate, we now follow the angular data as the insertion points move. One apparent complication is essential here. Even a smooth point of the metric can be a pole of the map used to describe it.

\section{Why ordinary pole positions are integrated}\label{sec:position}
A simple pole of a developing map is a regular point in a different coordinate chart. Why should we integrate its location? The answer depends on how we close a small hole around it. The cap fixes a momentum. In the conjugate representation its wave function is constant, and the position remains to be integrated.
\subsection{The cap and the prescription at a collision}
In position polarization the regular affine poles have coordinates \(y_\mu\) and their conjugate momenta. Locally the latter are proportional to the ordinary simple residues of the developing equation. To see the measure explicitly write \(F'=e^{A(z)}\prod_\alpha (z-s_\alpha)^{m_\alpha}\), where \(m_\alpha\) here are indices and \(A(z)=\sum A_k z^k\). For \(b=F''/F'\) the classical stress is \(g b^2/4-g b'/2\). On an analytic collar the logarithmic modes and simple coefficients are
\[
 \begin{gathered}
 v_k=\sqrt{g/(2k)}\,\sum_\alpha m_\alpha s_\alpha^k,\qquad
 u_k=\sqrt{gk/2}\,A_k,\qquad \Omega=\ii\sum_{k>0}\delta u_k\wedge\delta v_k,\\
 p_\alpha=\tfrac12g m_\alpha\left(A'(s_\alpha)+
                    \sum_{\beta\ne\alpha}\frac{m_\beta}{s_\alpha-s_\beta}\right).
 \end{gathered}
\]
On the circle \(z=e^{\ii\varphi}\) we have \(\delta X_c=-\ii\delta\log F'\). In the Laurent expansion of \(\delta\log F'\), the positive mode of order \(k\) is \(\delta A_k\). Its partner of order \(-k\) is \(-\sum_\alpha m_\alpha\delta(s_\alpha^k)/k\). Substitution in the angular form gives the stated \(\Omega\).
Consequently
\[
 \sum_\alpha p_\alpha\dd s_\alpha
 =\sum_{k>0}u_k\dd v_k+
     \dd\!\left(\frac g2\sum_{\alpha<\beta}m_\alpha m_\beta
                                      \log(s_\beta-s_\alpha)\right).
\]
At a double pole \(y\), write \(F'=\kappa (z-y)^{-2}[1+\alpha(z-y)+\cdots]\). Then \(p_y=-g\alpha\), while \(\operatorname{res}_y(F'\dd z)=\kappa\alpha\). Single-valuedness of a regular primitive requires \(p_y=0\). In the enlarged current chart this condition is imposed by the cap, so one may vary \(p_y\) before sewing. Taking the exterior derivative of the preceding primitive gives \(-\ii\Omega=\sum_\alpha\delta p_\alpha\wedge\delta s_\alpha\) on this chart. For \(n\) distinct positions the first \(n\) derivatives \(\partial v_k/\partial s_\alpha=\sqrt{gk/2}\,m_\alpha s_\alpha^{k-1}\) form an invertible scaled Vandermonde matrix. Holding the other mode momenta fixed, the Jacobian from \(u_1,\ldots,u_n\) to \(p_\alpha\) is its transpose. Thus the inverse momentum substitution cancels the position Jacobian in the volume of this finite set of pairs. This cancellation does not evaluate a determinant on the omitted fields. Contracting a zero-momentum ket with a position ket leaves a constant. This step keeps the integral over the position. Substituting a classical residue as a function of positions into a delta function would introduce a separate Jacobian and localize on a different set of histories.

Set \(J=6d=12j\). Fix the point over infinity by \(F(z)\sim\mathrm{const}\cdot z\) in the regular chart there. In the sphere sector \(F'\) then has zero total finite divisor degree, so simple affine poles require this value of \(J\). All \(J\) regular holes are integrated. Their indices \(m_\mu^\mathrm{ind}=-2\) cancel the twelve indices \(m_a^\mathrm{ind}=d\). The plane current contraction gives
\[
 b_{ij}=\frac g2 m_i^\mathrm{ind}m_j^\mathrm{ind},\qquad
 \mathcal{M}(\boldsymbol z,\boldsymbol y)=
 \prod_{a<b}(z_a-z_b)^{d_a d_b/2}
 \frac{\prod_{\mu<\nu}(y_\mu-y_\nu)^2}
      {\prod_{\mu,a}(y_\mu-z_a)^{d_a}} .
\]
The translation of the vacuum created by an index \(m\) at position \(s\) has creation part \(\exp[(gm/2)\sum_{k>0}b_{-k}s^k/k]\). The annihilation part has opposite sign and uses \(b_k s^{-k}\). Commuting it past an inner translation gives
\[
 \exp\!\left[-\frac{g m_i m_j}{2}
    \sum_{k>0}\frac{(s_j/s_i)^k}{k}\right]
   =(1-s_j/s_i)^{g m_i m_j/2}.
\]
The zero mode supplies \(s_i^{g m_i m_j/2}\), yielding the stated pair power. Analytic continuation fixes its branch from the radially ordered patch. A single orientation carries \(\mathcal{M}^g\). In particular the separated critical functions used in \eqref{eq:zero} can be taken as \(-g\log\mathcal{M}\) at the respective critical pencils, with identical local constants. Indeed the material derivatives of \(g\log\mathcal M\) are the simple residues \(p_i\) above, and the implicit derivatives of the pole positions vanish from the chain rule when \(p_y=0\).

 In the real plane the two lists are independently ordered. Let \(C,D\) run over all labeled orders extending the prescribed orders of the material events, and let \(A_C\) integrate \(\prod_{i<j}|u_i-u_j|^{b_{ij}}\) in \(C\) over the \(J\) ordinary positions of that list. Define \(A_D\) similarly. With \(N_{ij}(C,D)\) the indicator that the pair has opposite order in the lists, we obtain
\begin{equation}\label{eq:real}
 Z_F=\frac{(-\ii)^J}{J!}\sum_{C,D}
   \exp\left(\ii\pi\sum_{i<j}b_{ij}N_{ij}(C,D)\right)
    A_C(\boldsymbol u)A_D(\widetilde{\boldsymbol u}).
\end{equation}
Indeed a factor \(((u_i-u_j)(\widetilde u_i-\widetilde u_j)+\ii0)^{b_{ij}}\) has exactly this phase. The measure is \(-2\ii\,\dd x\,\dd T=-\ii\,\dd u\,\dd\widetilde u\) at each hole. The lists name the same spacetime points. Only simultaneous relabeling is to be divided out.

\smallskip
\noindent\textit{Which list moves?}
Write \(Z_F[v,w]\) for \eqref{eq:real} with its continuation specified.
Suppressing one common overall normalization, the assignments are
\[
 Z_P=Z_F[u,u],\qquad Z_Q=Z_F[\widetilde u,\widetilde u],\qquad
 Z_W=Z_F[u,\widetilde u]_{\calB}.
\]
In each reference the second lift is conjugate to the first. Its
return along a change of frame cancels the first return. In the mixed
case start in edge order and transport the first list to incidence
order above the crossings as in \eqref{eq:braid}. The second remains
in edge order. The notation \(\langle P|\calB|Q\rangle\) expresses
the resulting transport from the edge frame to the vertex frame.
The inversion phases in \eqref{eq:real} already implement this lift.
Applying a second braid to that sum would count the exchange twice.

The time tilt \(t_L=e^{-\ii\chi}T\) starts at \(\chi=\pi/2\)
with conjugate null coordinates and ends at \(\chi\downarrow0\).
Appendix~\ref{app:contacts} compares the summed chamber values along
this path. On the conjugate section a compact period integrates the
multivalued form over a compact cycle carrying a local choice of branch.
Intersecting cycles with oppositely loaded cycles gives a pairing.
Its kernel is the radical. Appendix~\ref{app:rank} shows why the
scalar periods vanish on that kernel, so that the inverse pairing
on the quotient can be used for the references. Appendix~\ref{app:count}
computes the leading mixed contraction directly from the real orders.

Here is the local definition at a physical heavy exponent. Take \(k\) coordinates \(x_i\) relative to one mark, \(L\) of them negative. Let \(s_{ij}\) interchange coordinates in this list and set
\[
 \rho_a=\prod_i|x_i|^a\prod_{i<j}|x_i-x_j|^{2g}\dd^k x,\qquad
 T_i=\partial_i+g\sum_{j\ne i}\frac{1-s_{ij}}{x_i-x_j},\qquad P=\prod_iT_i .
\]
The quotient acts on the difference in the numerator. For \(a_0=-gd\), define
\begin{equation}\label{eq:shift}
 \int_C\rho_{a_0} f =
 \frac{(-1)^{d(k+L)}}{\prod_{m=0}^{d-1}\prod_{b=0}^{k-1}(a_0+m+1+bg)}
          \int_C\rho_{a_0+d}\,P^d f .
\end{equation}
The factor \(f\) contains all smooth exterior interactions and partitions in the unordered coefficient coordinates. This definition applies after the chamber phase has been fixed and before the two real lists are paired. For \(b<d\) the number \(g(d-b)\) is nonintegral, and for \(b\ge d\) all factors are positive. The shifted exponent is \(-d/p>-1\). Inversion at infinity gives the exponent \(2g-2>0\). The right-hand side is absolutely integrable. Appendix \ref{app:contacts} derives the shift and explains the domain on which it implements the cap.

There is a useful limitation to this construction. If one simply smooths a bare integral over positions, the local variables can screen a material insertion all the way to the identity. For example, the chiral scaling number of \(k\) ordinary positions at a mark is \(k[1-g(d+1-k)]\). It has its unique integer minimum at \(k=j\), where the exterior charge vanishes. In a regulator dominated by this neutral contribution the three leading terms coincide after the same normalization. Such a limit gives ratio one. A time orientation and two reference denominators alone would not remove it. The sharp state and its contact domain in Assumption \ref{ass:metric} carry physical information.

\subsection{A second derivation of the small parameter}
At fixed \(p\) first resolve the real pairing into compact periods. Split each external factor into \(d_a\) simple factors \(\zeta_\alpha\) inside disjoint transported disks, keeping ordinary variables outside. If \(D_\mathrm{in}\) is the product of the internal square roots of their differences then \(\mathcal{M}_1/D_\mathrm{in}\to\mathcal{M}\), with
\[
 \mathcal{M}_1=\prod_{\alpha<\beta}(\zeta_\alpha-\zeta_\beta)^{1/2}
 \frac{\prod_{\mu<\nu}(y_\mu-y_\nu)^2}{\prod_{\mu,\alpha}(y_\mu-\zeta_\alpha)} .
\]
Take a product of \(2J\) doublets with highest tensor \(v_0\), lowering matrices \(f_\alpha\), and \(B(y)=\sum_\alpha f_\alpha/(y-\zeta_\alpha)\). Write \(I\) for the tensor lowered once at precisely the elements of a \(J\)-subset. Then
\begin{align}
 \mathcal{M}_1&=\sum_{|I|=J} b_I
          \bra I\prod_\mu B(y_\mu)\ket{v_0},\nonumber\\
 b_I&=\prod_{\alpha<\beta}(\zeta_\alpha-\zeta_\beta)^{1/2}
       \frac{\prod_{\alpha<\beta,\ \alpha,\beta\in I}(\zeta_\alpha-\zeta_\beta)^2}
       {\prod_{\alpha\in I}\prod_{\beta\ne\alpha}(\zeta_\alpha-\zeta_\beta)} .
\end{align}
Iterated partial fractions prove the identity. Repeated assignments have zero residue by the squared Vandermonde. Distinct assignments occur exactly once. Both sides vanish at infinity in each variable.

Set \(\eta_g=g-1\). For a transported compact loaded cycle \(\Gamma\), the scalar period equals
\[
 \lim D_\mathrm{in}^{-g} b^{\mathsf T}Y_\Gamma,\qquad
 Y_\Gamma=\int_\Gamma \mathcal{M}_1^{\eta_g}\prod_\mu B(y_\mu)v_0\,\dd^Jy .
\]
The transpose is bilinear. With \(\mathbf J_\alpha\) the spin matrices of a doublet, the moments obey
\begin{equation}\label{eq:positions}
 \dd Y_\Gamma=\eta_g \sum_{\alpha<\beta}
       2\mathbf J_\alpha\cdot\mathbf J_\beta\,\dd\log(\zeta_\alpha-\zeta_\beta)\,Y_\Gamma .
\end{equation}
For a direct check, differentiate at \(\zeta_\alpha\), move the derivative of each \(B(y_\mu)\) to a total \(y_\mu\)-derivative of its \(\alpha\) term, and use
\(2\mathbf J_\alpha\cdot\mathbf J_\beta=P_{\alpha\beta}-1/2\) on doublets. The terms with two distinct \(y\)'s pair by partial fractions. The remaining logarithmic derivative of the exterior square roots supplies the scalar \(1/2\) on the highest tensor. Total derivatives integrate to zero on the transported chain. The endpoint contraction \(b^{\mathsf T}\), the outer square roots and the splitting limit are indispensable even though only \(\eta_g=1/p\) enters the transport equation.

This extraction and the real return in \eqref{eq:kin} use different variables. They agree on a large inverse residual phase. Neither integrates a local graviton loop to obtain a new coefficient of \(R\).

What remains of the integral is still quite large. There are \(J\) pole positions on each real list. The phases in \eqref{eq:real}, however, depend only on the relative order of these positions. We next sum over this ordering information and identify the much smaller space on which the two preparations still differ.

\section{From real positions to a finite quantum system}\label{sec:cut}
The number of ordinary positions grows with \(p\). We first sum over which position on one list is matched to which position on the other. At the root of unity whole classes of matchings cancel. The result can be described by matrices with rows indexed by a single spin \(n\). For the finite model alone one can begin with Section~4.2.
\subsection{Counting matchings and bounding the spin}
For even external orders, an inversion of charges \(a_i=m_i^\mathrm{ind}/2\) and \(a_j\) contributes \(Q^{a_i a_j}\) with \(Q=q^2=e^{2\pi\ii g}\). This statement is exact on the real plane. Use \(Q\) as a scalar only in the count algebra below. The reference state will be written \(\ket Q\). Sort the first list, cancel \(J!\), and let \(n_{ik}\) count the ordinary points with \(i\) preceding marks in the first list and \(k\) in the second. Denote row and column sums by \(a_i',b_k'\). If \(\pi_0\) is the permutation of the marks, put
\[
 E_0=\sum_{a<b,\ \pi_0(a)>\pi_0(b)}j_a j_b,\qquad
 L_{ik}=\sum_a j_a|\one_{a\le i}-\one_{\pi_0(a)\le k}|,\qquad
 I(n)=\sum_{i<i',\ k>k'} n_{ik}n_{i'k'} .
\]
Writing \([s]_Q=(1-Q^s)/(1-Q)\), the entire matching weight of this table is
\begin{equation}\label{eq:table}
 Q^{E_0-\sum L_{ik}n_{ik}+I(n)}
       \frac{\prod_i[a_i']_Q!\prod_k[b_k']_Q!}{\prod_{i,k}[n_{ik}]_Q!}.
\end{equation}
In a row, sort its word of destination columns. Its inversion enumerator is the multinomial. The incoming positions of each column can then be permuted independently. This proves \eqref{eq:table} as a polynomial identity before specialization. A column of size at least \(p\) kills the table. Sorting in the opposite order shows the same for a row. In particular there is no division by zero on a surviving table. This step needs the two separately symmetric tests in \eqref{eq:shift}.

At the leading cluster power each pair contains \(2j\) ordinary points and each triple \(3j\). In either case the number is below \(p\). Closing a deleted ordinary coordinate on either side of the real axis gives two equations. Their neutrality, norms and exchanges are worked out in Appendix \ref{app:count}. The compact form of the result is particularly simple. For orders \(A,B\) with \(n\) ordinary positions at the join, an output \(C=A+B-2n\) occurs once when
\begin{equation}\label{eq:admissible}
 0\le n\le\min(A,B),\qquad A+B-n\le p-2 .
\end{equation}
These labels count positions, with weights defined by the compact pairing. Appendix \ref{app:rank} explains the root-of-unity issue in deriving the bound. Applying \eqref{eq:admissible} to two \(d\)'s gives \(C=2l,\ 0\le l\le N\). The measured angular eigenvalues are \(x_l=2\cos t_l\). The vanishing of a single return at \(r=p\) would not suffice to determine the upper bound.

\smallskip
\noindent\textit{What is left after closing the common pairs?}
Follow the legs of Figure~\ref{fig:incidences} after the turns in Appendix~\ref{app:count}. The middle six are \(BA,BD,BC,CB,CD,CA\). Closing \(BC,CB\) here and \(DA,AD\) on the other side leaves the four holes
\[
      (1,2,3,4)=(BA,BD,CD,CA).
\]
One tree pairs \(1,2\) at \(B\) and \(3,4\) at \(C\). The other pairs \(2,3\) at \(D\) and \(4,1\) at \(A\). The closed pairs still contribute to the normalization. Their removal from the picture does not discard the exchange phases.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}[shift={(-4.98,0)}]
  \coordinate (A) at (0,1.61);
  \coordinate (B) at (-1.86,-1.10);
  \coordinate (C) at (1.86,-1.10);
  \coordinate (D) at (0,.36);
  \foreach \v/\w in {A/B,A/C,A/D,B/C,B/D,C/D}{
   \draw (\v)--(\w);
   \fill ($(\v)!.41cm!(\w)$) circle (1.26pt);
   \fill ($(\w)!.41cm!(\v)$) circle (1.26pt);
  }
  \node[above,inner sep=1.5pt] at (A) {\(A\)};
  \node[below left,inner sep=1pt] at (B) {\(B\)};
  \node[below right,inner sep=1pt] at (C) {\(C\)};
  \node[right,inner sep=2pt,yshift=2.5pt] at (D) {\(D\)};
  \draw[dashed,thin] (-2.05,-.16)--(2.05,-.16);
  \foreach \x/\lab in {-1.215/1,-.663/2,.663/3,1.215/4}{
   \node[fill=white,inner sep=.85pt,font=\footnotesize] at (\x,-.16) {\lab};
  }
 \end{scope}
 \foreach \dx in {0,4.94}{
  \begin{scope}[xshift=\dx cm]
   \draw (0,.12) ellipse [x radius=2.06,y radius=1.40];
   \node[inner sep=1pt] at (1.80,-.85) {\(4\)};
   \foreach \x/\lab in {-1.13/1,0/2,1.13/3}{
    \draw (\x,0) circle (.215);
    \node[inner sep=0pt,font=\footnotesize] at (\x,0) {\lab};
   }
  \end{scope}
 }
 \draw (-.565,0) ellipse [x radius=1.12,y radius=.61];
 \draw[dashed] (.565,0) ellipse [x radius=1.12,y radius=.61];
 \node[above,inner sep=2pt] at (-.63,.61) {\(X\)};
 \node[below,inner sep=2pt] at (.63,-.61) {\(Y\)};
 \begin{scope}[xshift=4.94cm]
  \draw (-1.65,0)
   .. controls (-1.65,1.32) and (1.65,1.32) .. (1.65,0)
   .. controls (1.65,-.68) and (.86,-.75) .. (.56,-.15)
   .. controls (.38,.61) and (-.38,.61) .. (-.56,-.15)
   .. controls (-.86,-.75) and (-1.65,-.68) .. cycle;
  \node[below,inner sep=2pt] at (1.12,-.575) {\(Z\)};
 \end{scope}
\end{tikzpicture}
\caption{The twelve incidences and the four legs cut by the dashed line. In the disk view of the sphere the outer boundary is hole \(4\). The curves \(X\) (solid) and \(Y\) (dashed) intersect twice. The last panel shows the image \(Z\) of \(Y\) under the positive exchange at \(X\).}
\label{fig:cuts}
\end{figure}

Take the three inner paths in Figure~\ref{fig:cuts} from a base point above the holes. With peripheral words \(U,V,W,J_0\) of product one (Section~\ref{sec:geometry}), the first cuts read \(UV,VW\). Under the positive exchange the old second meridian becomes the new first, so \(VW\) goes to \(UW\). The opposite route around hole \(2\) gives \(UVWV^{-1}\) up to conjugacy. The operator \(Z\) keeps this distinction.

\subsection{The exact input for the asymptotic theorem}
Assign \(2\cos t_n\) to channel \(n\) of a separating loop. This trace in the compact geometry of Appendix~\ref{app:vertex} resolves degrees \(2n+1\) whose original complete conic germs all have the same central spin return. Write \(X,Y\) for the first two trace operators in Figure~\ref{fig:cuts} and \(U_{nl}=\langle x_n|y_l\rangle\) for their change of basis. In the positive-link frame the empty row and column are positive. Multiplying row \(n\) and column \(l\) by \((-1)^n\) and \((-1)^l\) gives negative links and preserves \(U_{jj}\). Set
\[
 B(t)=1-c^2\sec^2(t/2),\qquad T=(N+1)\ee=2\pi-2a .
\]
The finite data in the positive-link frame are
\begin{equation}\label{eq:input}
 \begin{gathered}
 X=\diag(2\cos t_n),\quad Y=UXU^{\mathsf T},\quad U=U^{\mathsf T}=U^{-1},
 \qquad U_{0l}=U_{l0}=\sqrt{D_l}/D_j,\\
 Y_{nn}=d_n^Y=\frac{4c^2}{\cos\theta+\cos t_n},\qquad
 Y_{k-1,k}=Y_{k,k-1}=b_k=
 \frac{B(k\ee)\sin(k\ee)}{\sqrt{\sin(k\ee-\theta)\sin(k\ee+\theta)}},\\
 1\le k\le N,\qquad b_0=b_{N+1}=0,\qquad Y_{mn}=0\quad (|m-n|>1).
 \end{gathered}
\end{equation}
\begin{theorem}[Finite transition]\label{th:finite}
Take \eqref{eq:scales} and real matrices satisfying \eqref{eq:input}. Let \(V(a)\) be the volume of the regular hyperbolic tetrahedron of dihedral angle \(\pi-a\) at curvature \(-1\). With \(\Delta=\sqrt{(1+c)^3(3c-1)}\),
\[
 U_{jj}=(-1)^M\,\frac{\sin a}{\sqrt{p\Delta}}\,
                e^{-pV(a)/\pi}\,[1+O(p^{-1})].
\]
The positive-angle integral \eqref{eq:tor} for \(U_{jj}/D_j\) has one leading neighborhood of oriented coefficient \(+1\). For \(B_X=\sum_n H_nP_n^X,\ B_Y=\sum_n H_nP_n^Y\) oriented as in Section~\ref{sec:winding}, the ordered contour for \(A_j=H_j^2U_{jj}\) also has coefficient \(+1\) after extraction of the phase in \eqref{eq:second}. Both statements are independent of a metric measure.
\end{theorem}
Here \(a=16\pi/25+\pi/p\) stays in a compact part of the regime \(1/3<c<1/2\) for large \(M\). The evenness of \(j\) fixes the empty-row sign in \eqref{eq:initial}. The distance \(N-j=M-2\) fixes the end of the finite sum and the parity in \eqref{eq:tor}. Neither \(\delta\) nor its rate of decrease enters this theorem.

For existence and normalization of \eqref{eq:input}, Appendix \ref{app:sum} constructs every column by finite differences, including the terminal equation. Appendix \ref{app:count} identifies the scalar needed for the preparation by the same initial-value problem. This avoids deducing a complete spectral resolution from a single overlap. As a direct verification of the exchange law, set \(B_X=\diag(H_n)\) and \(Z=B_XYB_X^{-1}\). Then
\begin{equation}\label{eq:relations}
 qXY-q^{-1}YX=-(q^2-q^{-2})Z+8c^2(q-q^{-1})\one
\end{equation}
and cyclically. In fact the diagonal equality reads \((2\cos t_n+2\cos\theta)d_n^Y=8c^2\). Writing \(\lambda_n=2\cos t_n\), on link \(n,n+1\) we have \(q\lambda_n-q^{-1}\lambda_{n+1}=(q^2-q^{-2})e^{-\ii(t_n+\theta)}\), and \(H_n/H_{n+1}=-e^{-\ii(t_n+\theta)}\). The reverse entry follows by adjunction. Conjugating by the real involution \(U\) exchanges \(X,Y\), so the same relation gives \(UZU=Z^{\mathsf T}\). Consequently \(Z=B_Y^{-1}XB_Y\) with \(B_Y=UB_XU\), the identity needed in Section \ref{sec:winding}. For the cyclic check with \(Z,X\) use the same diagonal and link identities. For \(Y,Z\), conjugate the relation for \(Z,X\) by \(U\) and transpose. Eliminating \(Z\) off the diagonal gives the neighbor equation
\(\lambda^2+\nu^2-2\cos(2\theta)\lambda\nu=4\sin^2(2\theta)\).
Inserting \(\lambda=2\cos t_n\) allows only \(2\cos(t_n\pm2\theta)\). At \(n>0\) the two diagonal equations give \(Y_{nn}=Z_{nn}=d_n^Y\). At zero they are dependent, so one uses the empty eigenvector. For \(n\ge1\) the middle relation gives
\[
 \sin(t_n+2\theta)b_{n+1}^2-\sin(t_n-2\theta)b_n^2
   =\sin\theta\,[(d_n^Y)^2+4\cos\theta\cos t_n-8c^2].
\]
Starting at the upper wall the latter equations determine the link squares uniquely. Substitution reduces to the difference of
\((1-z)(1+z-2c^2)^2/(1+z)\) at \(z=\cos(t_n\pm\theta)\). In particular \(B(T)=0\) and every interior link is positive. Reflection of the two trees and the empty row fix a real symmetric change of basis.

\subsection{The phase attached to the original twelve ends}
For equal inputs the resolved exchange in channel \(l\) is \(H_l/H_j^2\). The extra exchanges needed to flatten \eqref{eq:braid} are \(2,1,2,3\) turns inside the triples, each with scalar \(H_j^{-1}\) against that triple. Two further bends give reciprocal factors. The six normalized cups contribute \(D_j^{-3}\). Cutting the remaining planar trivalent contraction on a line and closing the unit intertwiners gives \(T_j^\mathrm{pl}=U_{jj}/D_j\). Appendix \ref{app:count} derives this contraction from the leading chamber coefficients. Appendix \ref{app:rank} is used separately for the reference norms and for the tails at nonzero displacement. Consequently
\begin{equation}\label{eq:vacuum}
 \lambda_p=\langle P|\calB|Q\rangle=H_j^8D_j^{-3}T_j^\mathrm{pl}
                                      =H_j^8D_j^{-4}U_{jj}.
\end{equation}
The signs in this computation refer to translated identical vertex offsets. Individual line phases cancel in the ordered observable
\begin{equation}\label{eq:barg}
 \Tr(P_0^XP_0^YP_m^XP_s^Y)
       =U_{00}\overline{U_{m0}}U_{ms}\overline{U_{0s}}.
\end{equation}
At \(m=s=j\) its magnitude is \(D_j^{-2}|U_{jj}|\), and its phase will be \((-1)^M\). A frame return at one trivalent vertex is a different experiment. Appendix \ref{app:vertex} computes its action phase \(-1\) twice and the compensating half-form phase once.

\subsection{Returning to distinct positions}
Let \(I_S\) be the vector of compact periods in an intersection-orthonormal frame for reference \(S=P,Q\). Put \(H_\mathrm{ext}=\sum_i h(j_i)\) and let \(b_S\) be the product of the isolated vacuum periods at unit offsets. In the branch \(\delta=w^p\) one has
\[
 f_S=\delta^{H_\mathrm{ext}} I_S/b_S
      =\ket S+\sum_{n\ge2p} a_{S,n} w^n .
\]
Indeed a cluster of outgoing spin \(L\) has power \(h(L)-\sum h(j_i)\) by counting the factors in \(\mathcal{M}^g\) including the ordinary position differentials. Two vacuum clusters have zero first variation of every cross product because the first moment of either is multiplied by the total charge of the other. A nonempty output needs at least two positive spins to close, each of weight at least \(1+2/p\).

To justify this series, represent each tree adapted to the grouping by separated compact cycles from Appendix \ref{app:rank}. At fixed \(p\) rescale the internal variables with their cluster. Internal powers are exact and the remaining cross factors are analytic units at zero on these compact supports. Factoring a cluster of total incoming spin \(l\) with \(k\) internal variables leaves exponent \(h(l-k)\) after subtraction. Allowed outgoing labels are even in order, hence integral in spin. A vacuum output is unique for a pair or a triple with these labels, and all exterior variables are then exhausted. Thus each component has a convergent power series in \(w\). The continued periods are holomorphic on the punctured root disk up to the first collision of marked positions. The local expansion removes the singularity at zero and trivializes the monodromy on the cover. No fixed-\(p\) bound on its initial convergence radius is used in place of the circle estimate.

For \(r_0=1/16\), let \(M_S^2\) be the circular mean of \(\|f_S\|^2\) at \(|\delta|=r_0\). The norm is single valued. Parseval's identity on the root cover gives
\begin{equation}\label{eq:parseval}
 \|f_S-\ket S\|\le\frac{M_S(\delta/r_0)^2}{\sqrt{1-(\delta/r_0)^{2/p}}},
 \qquad M_P+M_Q\le p^{C p^2}.
\end{equation}
The second estimate is detailed in Appendix \ref{app:rank}. Divide each vector by its norm. By the triangle inequality normalization costs at most twice its error from the unit vector. Unitarity then bounds the additive error in the overlap by twice the sum of the two tails. In particular, with \(x=\delta/r_0\in(0,1)\), a sufficient condition for retaining the relative \(O(p^{-1})\) remainder in \eqref{eq:law} is
\[
 (M_P+M_Q)\frac{x^2}{\sqrt{1-x^{2/p}}}
       =O\!\left(p^{-11/2}e^{-pV(a)/\pi}\right).
\]
Indeed \eqref{eq:vacuum} and Theorem \ref{th:finite} give
\(\lvert\lambda_p\rvert\asymp p^{-9/2}e^{-pV(a)/\pi}\) independently of this tail estimate. Thus \(\log(1/\delta)/(p^2\log p)\to\infty\) suffices even for relative error \(O(e^{-p})\), in particular for \(\delta=e^{-p^3}\). This bound on the separation within each cluster is sufficient only. It gives no optimal width.

We can now ask the question on the first page without referring to a pole integral. Prepare the unit eigenstate of \(Y\) with label \(j\) and test for the same label of \(X\). Its amplitude \(U_{jj}=\langle x_j|y_j\rangle\) is one entry of one column. Since \(Y\) is tridiagonal in the \(X\) basis, a single difference equation determines the entire column.

\section{Why the decay momentum is an edge length}\label{sec:barrier}
The local equation admits both a growing and a decreasing solution. To decide which one reaches the target, start at the largest allowed spin and propagate backwards. This also tests whether the normalization on the oscillatory side could itself be exponentially small.
Let \(u_n\) be column \(j\) in the negative-link frame with a common sign making \(u_N>0\). This last entry cannot vanish, since all interior links are nonzero. We have
\begin{equation}\label{eq:rows}
 b_{n+1}u_{n+1}+b_n u_{n-1}=d_n u_n,\qquad d_n=d_n^Y-2\cos a .
\end{equation}
Set
\begin{equation}\label{eq:dispersion}
 h_*(t)=\frac{1+c}{B(t)}-1,\qquad
 \cos(t_c/2)\cos(a/2)=c,\qquad
 k(t)=\arccos h_*(t),\quad Q_0(t)=\int_0^t k(v)\,\dd v .
\end{equation}
The quasimomentum \(k(t)\) is the phase advance per site. Choose it positive for \(0\le t<t_c\). For \(t_c<t<T\) put \(L(t)=\arcosh h_*(t)>0\). Continuation through the lower half-plane gives \(k(t)=\ii L(t)\). Here \(0<t_c<a<T<\pi\). All estimates below are uniform on compact subintervals of the strict angular range.

\begin{proposition}[Selection by the upper wall]\label{prop:wall}
The unit column of \eqref{eq:rows} satisfies
\[
 -\log|u_j|=\frac1{\ee}\int_{t_c}^a L(t)\,\dd t+O(\log p).
\]
The estimates also hold with the target varying in a fixed compact portion of the forbidden interval, with the upper limit replaced by that target.
\end{proposition}
\begin{proof}
For \(t_n\ge t_c+\ee^{2/3}\) the diagonal \(d_n\) exceeds \(b_n+b_{n+1}\). The continuous gap has a simple zero at \(t_c\) and stays positive through \(T\). The diagonal and the midpoint sum make \(O(\ee^2)\) errors there. Backwards from \(b_{N+1}=0\),
\[
 0<r_n=\frac{u_n}{u_{n-1}}=\frac{b_n}{d_n-b_{n+1}r_{n+1}}\le1 .
\]
Write \(z=t_n-t_c\) and \(r_*(t)=e^{-L(t)}\). On an interval extending a fixed distance past the target but short of \(T\), substituting \(r_*(t_n+\ee)\) gives an error \(O(\ee/\sqrt z)\). Indeed \(r_*\) solves the constant-coefficient equation and \(L'=O(z^{-1/2})\). The exact divided difference of the recursion is the product of the two output ratios times \(b_{n+1}/b_n\). With one input the trial root this is at most \(1-C\sqrt z\). Iteration gives
\[
 r_n=e^{-L(t_n)}+O(\ee/z)
\]
up to the target. The fixed extra interval damps the error at the starting end. The ratios on this compact part are bounded below by \(b_n/d_n\). Summing logarithms therefore costs \(O(\log p)\).

For the scale of the initial pair one needs both directions of transfer. On the allowed side diagonalize the two-row transfer in conjugate roots. Away from the lower endpoint the change of successive bases is \(I+O(\ee/|t_n-t_c|)\), including the inverse change. This follows from \(k'=O(|t_n-t_c|^{-1/2})\) and the inverse eigenvector separation \(O(1/\sin k)\). The link ratio is \(1+O(\ee)\) there. Near zero the additional link error is \(O((n+1)^{-2})\) away from the finite first cells, with a separated limiting root pair. Both products cost at most a power of \(p\). For \(|t_n-t_c|\le C_0\ee^{2/3}\), use the vector
\((u_n,\ee^{-1/3}(u_n-u_{n-1}))\). Each step and its inverse is \(I+O_{C_0}(\ee^{1/3})\), over \(O_{C_0}(\ee^{-1/3})\) steps. Conversion to and from this vector again costs only a power. The right tail is monotone. Hence the first forbidden pair controls the whole unit vector within polynomial factors. Its logarithmic size is \(O(\log p)\). The omitted initial integral has size \(O(\ee)\) since \(L=O(\sqrt z)\). A Riemann sum for the remaining monotone integrand proves the assertion.
\end{proof}

\subsection{Recovering the tetrahedron}
In the space of four outward unit normals replace the first off-diagonal pair of \(G\) by \(\cos t\). On the two antisymmetric directions the eigenvalues are \(1-\cos t\) and \(1+c\). The symmetric two by two block is
\[
 \begin{pmatrix}1+\cos t&-2c\\-2c&1-c\end{pmatrix}.
\]
Its determinant vanishes at \(t_c\) and is negative thereafter. The principal triples have determinants \((1+c)^2(1-2c)\) or
\((1-\cos t)(1+\cos t-2c^2)\), positive on \((t_c,a]\). The normalized dual vectors are timelike on one sheet. Inverting the block gives the hyperbolic cosine of the length between the vertices dual to the last two faces,
\[
 \frac{c+2c^2/(1+\cos t)}{1-2c^2/(1+\cos t)}
      =h_*(t).
\]
Thus the logarithm picked by the recursion is the length of the edge whose interior angle is \(\pi-t\). All normalized dual vertices coalesce at the initial rank loss. With sectional curvature \(-1\), the Schl\"afli differential \cite{Ushijima,Rivin} gives
\begin{equation}\label{eq:sch}
 2\,\dd V=-\sum_e L_e\,\dd\alpha_e=\sum_e L_e\,\dd\tau_e,
 \qquad \alpha_e=\pi-\tau_e,\qquad \int_{t_c}^a L(t)\,\dd t=2V(a).
\end{equation}
At the regular endpoint
\(
 \cosh L(a)=c/(1-2c),\quad
 \Delta=\sqrt{(1+c)^3(3c-1)}
\).
Changing all six angles together instead gives \(V'(a)=3L(a)\). These two derivatives will check the same action along different paths. The factor \(1/\ee\) in the transport yields \(pV/\pi\) for the amplitude. No classical radial length in \eqref{eq:mass} was identified with this logarithm.

\section{The phase and prefactor from three circles}\label{sec:torus}
The estimate of Section~\ref{sec:barrier} would allow an unknown power of \(p\) and either sign. We now keep the normalization at the empty channel exactly. A finite sum implements the terminal condition, and three contour integrals enforce equality of four summation indices.
\subsection{From the recurrence to equality of four counts}
Write \(t_n^\mathrm{pl}=U_{nj}^{(-)}/\sqrt{D_nD_j}\), where the superscript denotes the negative-link frame with \(U_{0j}^{(-)}>0\) for even \(j\). Then \eqref{eq:rows} gives
\begin{equation}\label{eq:initial}
 \begin{gathered}
 a_n^+(t_{n+1}^\mathrm{pl}+t_n^\mathrm{pl})+
 a_n^-(t_{n-1}^\mathrm{pl}+t_n^\mathrm{pl})=[j][j+1]\,t_n^\mathrm{pl},\qquad t_0^\mathrm{pl}=1/D_j,\\
 a_n^+=\frac{[n+1]^2[d-n][d+n+2]}{[2n+2][2n+1]},\qquad
 a_n^-=\frac{[n]^2[d+1-n][d+1+n]}{[2n][2n+1]},\qquad a_0^-=0 .
 \end{gathered}
\end{equation}
For example the diagonal follows by applying the empty eigenvector at \(2\cos\theta\) and using \(2\cos\theta-2\cos t_j=4\sin^2\theta[j][j+1]\). The forward coefficient is positive for \(n<N\). The scalar \(T_j^\mathrm{pl}\) is \(t_j^\mathrm{pl}\). Appendix \ref{app:sum} solves this initial-value problem by a finite difference, with no factorial at a negative argument. For \(m=N-j=M-2\) it gives
\begin{equation}\label{eq:short}
 T_j^\mathrm{pl}=\frac{[j]!^3[m]!}{[p-1]!}
     \sum_{k=0}^m(-1)^k\binom{m}{k}_{\sin}\binom{j}{k}_{\sin}^{3},\qquad
 \binom{n}{k}_{\sin}=\frac{[n]!}{[k]![n-k]!}.
\end{equation}
The upper limit is determined by the first zero \([p]\) in the telescoping boundary. Extending the sum to \(j\) with a new value of \(m\) would implement a different boundary condition.

Set \(G_n(z)=\prod_{k=0}^{n-1}(1+q^{n-1-2k}z)\). Multiplication of the factors gives the sine binomial coefficients in increasing powers of \(z\). With \(Z=z_1z_2z_3\), the constant term of \(G_m(-1/Z)\prod_\nu G_j(z_\nu)\) enforces equality of four integers. Reciprocity gives the oriented integral
\begin{equation}\label{eq:tor}
 T_j^\mathrm{pl}=(-1)^m\frac{[j]!^3[m]!}{[p-1]!}
      \oint_{\mathbb T^3} Z^{-m}G_m(-Z)
       \prod_{\nu=1}^3\left(G_j(z_\nu)\frac{\dd z_\nu}{2\pi\ii z_\nu}\right).
\end{equation}
The unit circles in increasing angle are prescribed by the equalities. All positive radii give precisely the same finite Laurent coefficient.

\subsection{Action and density before stationarity}
Put \(\alpha=(j+1/2)/p=a/(2\pi)\), \(\beta=(m+1/2)/p=1-3\alpha\), \(A=\pi\alpha,\ B_0=\pi\beta,\ C=\cos A\). Define
\[
 J_0(v)=\int_0^v\log(2\sin\pi w)\,\dd w,\qquad
 g_0(v,z)=\frac1{2\pi}\int_{-\pi v}^{\pi v}\log(1+ze^{\ii u})\,\dd u .
\]
Set \(\mathsf{F}_0(v,z)=1+2z\cos\pi v+z^2\).
Use the logarithmic cover with \(\log Z=\sum_\nu\log z_\nu\). On tori of radii in a compact subset of \((0,1)\), the density after stripping \((-1)^m\) is \(2p\sin\theta\,\mathcal{A}e^{p\mathcal{F}}[1+O(p^{-1})]\) against the three angular probability measures, with
\begin{equation}\label{eq:toract}
 \begin{aligned}
 \cF&=3J_0(\alpha)+J_0(\beta)+\sum_{\nu=1}^3 g_0(\alpha,z_\nu)
                             +g_0(\beta,-Z)-\beta\log Z,\\
 \cA&=Z^{1/2}\left[\mathsf{F}_0(\beta,-Z)\prod_{\nu=1}^3\mathsf{F}_0(\alpha,z_\nu)\right]^{-1/4}.
 \end{aligned}
\end{equation}
To see every half shift, split \(\log(2\sin\pi w)\) at zero into
\(\log(2\pi w)\) and a smooth function vanishing there. Stirling's formula and the midpoint integral give
\(\prod_{k=1}^l2\sin(k\theta)=\sqrt p\,e^{pJ_0((l+1/2)/p)}[1+O(p^{-1})]\).
The product through \(p-1\) is \(p\) by differentiating the cyclotomic product for \(x^p-1\) at one. The unmatched power of \(2\sin\theta\) supplies the remaining factor. For \(G_l\) the midpoint formula first gives the arc of half-angle \(l\theta\). Enlarging it to \((l+1/2)\theta\) subtracts \(\tfrac14\log \mathsf{F}_0\) from the logarithm of its approximation. The \(Z^{1/2}\) comes from \(m=p\beta-1/2\). The combined density is single valued.

\subsection{One contributing neighborhood}
At a common radius \(R>0\) the logarithmic stationarity equation is
\[
 \arg(1+R e^{\ii A})+\arg(1-R^3e^{\ii B_0})=B_0 .
\]
After rotation by \(-B_0\) the imaginary part of the product is
\(-\sin A(1+2CR+R^2)(R^2-2CR+4C^2-1)\).
Both candidates
\[
 R_\pm=C\pm\sqrt{1-3C^2}
\]
lie in \((0,1)\). The rotated real part at either is
\((2C-R)(1+2CR+R^2)>0\), so both solve the unsquared equation. Put \(R=R_-\) and
\[
 \mathsf{F}_-=1+2CR+R^2,\quad \mathsf{F}_b=\mathsf{F}_0(\beta,-R^3)=\mathsf{F}_- R_+^2,\quad
 u=\frac{R\sin A}{\pi \mathsf{F}_-},\qquad v=\frac{R^3\sin B_0}{\pi \mathsf{F}_b}.
\]
The Hessian in log radii is \(\cH=uI-v\one\one^{\mathsf T}\), with
\(1-3v/u=1-3R^3/R_+=2(C-R)\mathsf{F}_-/R_+>0\). At the larger root the last sign reverses.

\begin{lemma}[Global angular bound]\label{lem:tor}
On \(z_\nu=R e^{\ii\varphi_\nu}\),
\[
 \Re\cF(z)-\cF(R\one)\le
             -(u-3v)\sum_\nu(1-\cos\varphi_\nu).
\]
\end{lemma}
\begin{proof}
For \(0<\varphi<\pi\) the derivative of \(\Re g_0(\alpha,Re^{\ii\varphi})\) is
\[
 -\frac1{2\pi}\artanh
 \frac{2R\sin A\sin\varphi}{1+2RC\cos\varphi+R^2}\le -u\sin\varphi .
\]
For the negative factor write \(w=R^3\). The derivative has the opposite sign and denominator \(1-2w\cos B_0\cos\varphi+w^2\). It is at most \(v\sin\varphi\) by \(\artanh x\le x/\sqrt{1-x^2}\). Indeed the squared denominator less the squared numerator and \(\mathsf{F}_b^2\) is
\[
 4w(1-\cos\varphi)\big[(1+w^2)\cos B_0-w(1+\cos\varphi)\big]\ge0 ,
\]
since \(w<1/(3\sqrt3)\) and \(0<B_0<\pi/10\). Integrate and use evenness, periodicity and \(1-\cos(\sum\varphi_\nu)\le3\sum(1-\cos\varphi_\nu)\).
\end{proof}
Thus the contour has a single leading neighborhood, with tangent \(+\ii\mathbb R^3\) in increasing log angles. The real Gaussian has oriented coefficient \(+1\). This statement controls the full angular torus without classifying any other critical points in the complexified count space.

\subsection{An absolute constant independent of the transition}
Differentiating \(\cF_*=\cF(R\one)\) at stationarity and using
\(\sin B_0/\sin A=4C^2-1=R_-R_+\) yields
\[
 \frac{\dd\cF_*}{\dd\alpha}
   =3\log\frac{\sin A}{\sin B_0}+\frac32\log\frac{\mathsf{F}_-}{\mathsf{F}_b}+9\log R
   =6\log(R_-/R_+).
\]
The length \(\log(R_+/R_-)\) has hyperbolic cosine \(c/(1-2c)\). Thus \(\cF_*+V/\pi\) is constant by \eqref{eq:sch}. As \(\alpha\uparrow1/3\), \(R_-=O(\beta)\) and \(\cF_*\to3J_0(1/3)\). The regular tetrahedra fill the ideal regular tetrahedron monotonically in the centered Klein ball. Its volume is \(3\operatorname{Lob}(\pi/3)\), where \(\operatorname{Lob}(\xi)=-\int_0^\xi\log|2\sin w|\dd w\). This standard ideal formula follows, for example, by slicing an ideal tetrahedron with one vertex at infinity \cite{Milnor}. Hence \(3J_0(1/3)=-V_\mathrm{ideal}/\pi\), fixing the constant. The endpoint is used for the action alone.

Using \(\Delta=4\sin^3 A\sqrt{1-3C^2}\) gives
\[
 \frac{\cA_*}{\sqrt{\det\cH}}=
 \frac{R^{3/2}\mathsf{F}_-^{-3/4}\mathsf{F}_b^{-1/4}}{u\sqrt{u-3v}}
             =\frac{\sqrt2\,\pi^{3/2}}{\sqrt{\Delta}} .
\]
The normalized Gaussian measure supplies \((2\pi p)^{-3/2}\). The odd terms vanish in a symmetric neighborhood, the derivatives on a fixed smaller complex neighborhood are bounded, and Lemma \ref{lem:tor} controls the rest. We obtain
\begin{equation}\label{eq:T}
 T_j^\mathrm{pl}=(-1)^M\frac{\sin\theta}{\sqrt{p\Delta}}\,
       e^{-pV/\pi}[1+O(p^{-1})].
\end{equation}
Multiplication by \(D_j\) proves the matrix estimate of Theorem \ref{th:finite}. The parity \((-1)^M=(-1)^m\) comes from reciprocity in \eqref{eq:tor}. The positive Gaussian fixes the sign left after this extraction. The same parity appears in \eqref{eq:barg}, independently of the scalar half-form cancellation in Appendix \ref{app:vertex}. Equations \eqref{eq:vacuum} and \eqref{eq:parseval} now give \eqref{eq:law}. This finishes the calculation of the absolute prefactor and phase. In enforcing equality of the four counts we lost sight of the label an observer could record. Can we keep that label and still recover the same constant?

\section{Keeping the measured winding until the last integral}\label{sec:winding}
Resolve the identity on the third curve in Figure~\ref{fig:cuts}. We will sum over its winding, the variable accessible to a meter in the companion experiment~\cite{II}. This gives an independent check of the coefficient in \eqref{eq:T}. The two representations evaluate the same transition and their contributions must never be added. Keeping the winding until the last step will also tell us how to integrate over a length.

\subsection{A third cut and its winding probabilities}
On the \((n,n+1)\) link, \eqref{eq:relations} gives
\(Z_{n,n+1}/Y_{n,n+1}=-e^{-\ii(2n+2)\theta}=H_n/H_{n+1}\).
With the transverse relation this gives
\[
 Z=B_XYB_X^{-1}=B_Y^{-1}XB_Y,\qquad
 Z'=B_X^{-1}YB_X=B_YXB_Y^{-1}.
\]
The two exchange directions cannot be interchanged at fixed time orientation. Since \(Z'\) has simple spectrum,
\(B_X^{-1}\ket{y_m}=\xi_m B_Y\ket{x_m}\) for a phase \(\xi_m\). Evaluating entries \(0,m\) and \(m,0\) of the symmetric matrix \(B_Y\) gives
\[
 \xi_m^{-1}=\xi_0^{-1}H_m^{-1},\qquad
 \xi_0^{-1}=D_j^{-1}\sum_{l=0}^N(-1)^l q^{l(l+1)}[2l+1]
         =\frac{(-1)^Nq^{N(N+2)}[N+1]}{D_j}=H_j^4 .
\]
For the telescoping sum subtract the expression at \(N-1\) from the one at \(N\) using \([2N+1]=q^N[N+1]+q^{-N-1}[N]\). Use \(N+2=p-2j\) for the last equality. Hence
\begin{equation}\label{eq:phaseaverage}
 \begin{gathered}
 \mu_l=U_{lj}^2,\quad \sum_l\mu_l=1,\qquad
 \langle x_j|P_l^Z|y_j\rangle=H_j^{-2}\mu_lH_l,\\
 A_j=\sum_l\mu_l H_l=H_j^2 U_{jj},\qquad
 \lambda_p=H_j^6D_j^{-4} A_j .
 \end{gathered}
\end{equation}
Both preparations give the marginal \(\mu_l\) on \(Z\). The sum of the absolute weights in \(A_j\) is one. Thus its full exponential is a phase cancellation in this representation, even though an individual measured probability need not be small.

\subsection{An exact interpolation determined by the wall}
Let \(L_r(X)\), \(R_r(X)\) denote the two polynomials
\[
 L_r(X)=\frac{\det(X-Y_{[0,r-1]})}{\prod_{i=1}^r b_i},\qquad
 R_r(X)=\frac{\det(X-Y_{[r+1,N]})}{\prod_{i=r+1}^N b_i}.
\]
Empty products and determinants are one. In this section \(X=2\cos t\) as a scalar argument. Define
\begin{equation}\label{eq:extension}
 \begin{aligned}
 S_p(t)&=\prod_{r=N+2}^{p-N-1}
        \sin\frac{t+(r-1/2)\ee}{2},\qquad
 V_p(t)=\frac{\sqrt{D_N}}{D_j}\frac{S_p(t)}{S_p(\theta)},\\
 m_p(t)&=\frac{\sin t}{\sin\theta}\,V_p(t)^2 R_j(2\cos t)^2 .
 \end{aligned}
\end{equation}
The ratio \(S_p(t)/S_p(t-\ee)\) is
\(\sin[(T-t+\theta)/2]/\sin[(T+t-\theta)/2]\).
For the eigenvector at \(x_N\), after division by \((-1)^l\sqrt{D_l}\), the two neighbor coefficients are \(-B((l+1)\ee)\sin((l+1)\ee)/\sin t_l\) and \(-B(l\ee)\sin(l\ee)/\sin t_l\). Use
\(B(v)=\sin((T+v)/2)\sin((T-v)/2)/\cos^2(v/2)\).
The forward and backward products with the sine ratios thus have numerators \(-2\tan(v/2)\sin^2((T-v)/2)\) and \(-2\tan(v/2)\sin^2((T+v)/2)\), respectively, at the two link arguments, over \(\sin t_l\). Adding \(d_l^Y\) gives \(2\cos(T-\theta)\), including the vanishing end links. Hence
\(U_{lN}=(-1)^l\sqrt{D_l}\,V_p(t_l)\). Its initial value is the empty row. Solving backwards for the other entries gives \(U_{lr}=U_{lN}R_r(x_l)\). Thus \(m_p(t_l)=\mu_l\). At \(N+1\le l<p-N-1\) the factor with \(r=p-l\) kills the entry. The rest of the full period is the odd reflection. This polynomial has integer frequencies and degree at most \(1+p-2(N+1)+2(N-j)=N+1<p/2\). Consequently
\[
 m_p(t)=\frac4p\sum_{s=1}^{N+1}\sin(st)\sum_{l=0}^N\mu_l\sin(st_l).
\]
Sampling uniqueness has only been used within the bandwidth fixed by \eqref{eq:extension}. A general analytic interpolation of finitely many data would be ambiguous.

\subsection{A compact contour with both ordered terms}
Use \(k,Q_0\) from \eqref{eq:dispersion} and set
\begin{equation}\label{eq:phi}
 \phi(t)=\tfrac12t^2-\pi t+2Q_0(t),\qquad
 W_p(t)=\frac{\ii\,m_p(t)e^{-2\ii Q_0(t)/\ee}}
                         {\ee(1+e^{-2\pi\ii t/\ee})}.
\end{equation}
Continue from the allowed interval into \(0<\Re t<\pi,\ \Im t<0\). For a path \(\Gamma\) from \(-\ii Y_0\), \(Y_0>0\), to \(T\) in this open strip except at the ends, approaching \(T\) vertically, one has
\begin{equation}\label{eq:cycle}
 e^{\ii\ee/8} A_j=\int_\Gamma\left[
 W_p(t)e^{\ii\phi(t)/\ee}\dd t+
 \overline{W_p(t)}e^{\ii(\bar t^{\,2}-\overline{\phi(t)})/\ee}\dd\bar t\right].
\end{equation}
Indeed the residue of \(\ii/[2\ee\cos(\pi t/\ee)]\) at \(t_l\) is \((-1)^l/(2\pi\ii)\). Multiply by \(m_p(t)e^{\ii t^2/(2\ee)}\). Enclose the half steps between \(-T\) and \(T\) by a lower arc and its central inversion. Oddness doubles both the residue sum and the lower integral. Choose the negative portion of the lower arc to be the reversed reflection \(t\mapsto-\bar t\) of \(\Gamma\). This gives \eqref{eq:cycle}. The factor \(e^{\ii\ee/8}\) is forced by \(t_l^2/(2\ee)=\ee l(l+1)/2+\ee/8\). Figure~\ref{fig:residue} shows the orientation of this finite contour.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=latex]
 \draw[thin,->] (-5.87,0)--(5.87,0) node[right] {\(\Re t\)};
 \draw[thin,->] (0,-2.43)--(0,2.43) node[above] {\(\Im t\)};
 \foreach \x in {.32,.96,1.60,2.24,2.88,3.52,4.16,4.8}
   \fill (\x,0) circle (1.25pt) (-\x,0) circle (1.25pt);
 \foreach \a in {0,180}{
  \begin{scope}[rotate=\a]
   \draw[dashed,directed] (-5.12,0) -- (-5.12,-.46)
     .. controls (-5.12,-1.15) and (-4.46,-1.32) .. (-3.33,-1.32)
     .. controls (-2.03,-1.32) and (-1.62,-1.92) .. (0,-1.92);
   \draw[semithick,directed] (0,-1.92)
     .. controls (1.62,-1.92) and (2.03,-1.32) .. (3.33,-1.32)
     .. controls (4.46,-1.32) and (5.12,-1.15) .. (5.12,-.46)
     -- (5.12,0);
  \end{scope}
 }
 \foreach \s/\v in {1/T,-1/-T}
   \draw[fill=white] (\s*5.12,0) circle (1.75pt) node[above right=2pt] {\(\v\)};
 \node[below left] at (0,-1.92) {\(-\ii Y_0\)};
 \node[above right] at (0,1.92) {\(\ii Y_0\)};
 \node[above] at (1.35,-1.68) {\(\Gamma\)};
 \fill (3.33,-1.32) circle (1.8pt) node[below=2pt] {\(t_0\)};
\end{tikzpicture}
\caption{The residue contour. The dots on the real axis are the half steps.
The lower arc follows the reversed reflection of \(\Gamma\) (dashed), then
\(\Gamma\) itself (solid). Central inversion closes the contour.
The horizontal tangent at \(t_0\) fixes the local orientation.}
\label{fig:residue}
\end{figure}

We will use the following estimate. The proof in Appendix \ref{app:rows} uses only adjacent positive spectral responses. In particular \eqref{eq:T} is not an input to this estimate.
\begin{lemma}[Two-row density]\label{lem:density}
On each compact part of the open strip and along finite parts of \(t=-\ii y,\ y>0\), the branches fixed at \(X>2\) give
\begin{equation}\label{eq:density}
 W_p(t)=\frac{\sin a}{2\pi B(t)\sin k(t)}\,[1+O(\ee)] .
\end{equation}
The estimate is locally analytic. On a short final vertical segment at \(T\), including its real endpoint, one has the upper bound
\(\ee\log|m_p(t)|\le-2\Im Q_0(t)+o(1)\).
\end{lemma}

\subsection{Critical action from the two real columns}
Writing \(t=x-\ii y\), the variable \(\cos^2(t/2)\) is in the upper half-plane and \(h_*(t)\) is in the lower one. Thus \(0<\Re k<\pi\) and \(\Im k>0\). With \(w=\sin(t/2)\), clearing the denominator of \(w=h_*(t)\) gives
\[
 (1+w)(w^2-(1+c)w+c+c^2)=0 .
\]
Checking the original branch \(k(t_0)=(\pi-t_0)/2\) leaves exactly one stationary point,
\begin{equation}\label{eq:t0}
 t_0=x_0-\ii y_0=2\arcsin\frac{1+c-\ii\sqrt{4c^2-(1-c)^2}}2,\qquad
 \cos t_0=c^2+\ii\Delta .
\end{equation}
Differentiate before cancellation, or use the derivative of the quadratic at its root, to obtain
\begin{equation}\label{eq:Hess}
 [B(t_0)\sin k(t_0)]^2(-\ii\phi''(t_0))=\Delta .
\end{equation}

To determine the absolute value of the primitive at this point, change the two opposite angles together to \(\sigma\), keeping the four side angles \(a\) fixed. This is a differentiation of an analytic integral. Write \(h=-\cos\sigma\), replace the numerator \(1+c\) of \eqref{eq:dispersion} by \(1+h\), and put
\[
 w_c^2=1-\frac{2c^2}{1-h},\qquad w_0=(1+h-\ii\sqrt{4c^2-(1-h)^2})/2.
\]
Using \(B^2\sin^2k=(1-h^2)(1-2c^2/[(1-h)\cos^2(t/2)])\), integrate at fixed \(t\) to get \(\partial_\sigma Q_0=-2\arcsin(w/w_c)\). Stationarity removes the derivative of \(t_0\). Set \(\arcsin(w_0/w_c)=\alpha_0-\ii\beta_0\). The two identities
\(\lvert w_0\rvert^2=h+c^2\) and \(\lvert w_c^2-w_0^2\rvert=c^2(1+h)/(1-h)\) give
\[
 \cos(2\alpha_0)=-h,\qquad
 \cosh(2\beta_0)=\frac{h(1-h)+2c^2}{1-h-2c^2}=\cosh L_\sigma .
\]
The last equality is the inverse Gram formula for either of the two changing edges. It follows that
\(\partial_\sigma\phi(t_0)=-2\sigma+2\ii L_\sigma\).
On the flat curve \(h=1-2c\), the imaginary part vanishes. Differentiation at fixed \(\sigma\) gives
\[
 \partial_a Q_0=-4\arctan\left(
  \frac c{\sqrt{1-c^2}}\sqrt{\frac{1+h}{1-h}}\frac{w}{\sqrt{w_c^2-w^2}}
                       \right).
\]
At the flat critical point \(w_0=1-c\) the arctangent is \((\pi-a)/2\). The differential along this curve is therefore
\(-4(\pi-a)\dd a-2\sigma\dd\sigma\). As \(c\downarrow0\), \(t_0,\sigma\to\pi\), \(k(0)\to0\), and \(\phi(t_0)\to-\pi^2/2\). With \eqref{eq:sch} this fixes both constants. At \(\sigma=a\) the answer is
\begin{equation}\label{eq:value}
 \phi(t_0)=2(\pi-a)^2-a^2+2\ii V(a).
\end{equation}

\subsection{A finite descent and the sign of its Gaussian}\label{sec:descent}
Set \(\mathcal L(x,y)=\Im\phi(x-\ii y)\). The two terms of \eqref{eq:cycle} have losses \(\mathcal L\) and \(\mathcal L+2xy\) in units \(1/\ee\). In the open strip \(\mathcal L\) is harmonic and
\begin{equation}\label{eq:gradient}
 \mathcal L_x=2\Im k-y,\qquad \mathcal L_y=\pi-x-2\Re k .
\end{equation}
Its singularities on the real rim are integrable, including the logarithm at \(T\). We give an orientation argument for the equal preparation that requires no continuation of saddle labels.

First \(0<x_0<\pi/2\) by \eqref{eq:t0}. For \(0<x<\pi/2,\ y>0\) the identity
\[
 -\ii k'=\frac{\sqrt{1-c^2}}{c(1+c)}
  (h_*-c)\sqrt{\frac{h_*-c/(1-c)}{h_*-1}}
\]
uses the root continued from the right of the turn below the real axis. The first nonconstant factor lies in the fourth quadrant, since \(h_*-c=2c^2(1+c)/(1-2c^2+\cos t)\). The square root is in the first quadrant, since its square is \(1+(1-c/(1-c))/(h_*-1)\). Their product has positive real part. Thus \(\mathcal L_{yy}=-2\Im k'<0\) all along \(x=x_0\). The vertical line attains its strict maximum at \(y_0\). The two local sectors with \(\mathcal L>2V\) lie on opposite sides of that line. In particular \(\Re(-\ii\phi''(t_0))>0\).

Take a closed rectangle \(0\le x\le\pi,\ 0\le y\le Y\) with \(Y\) large and fixed. The strict high set on its boundary has at most two arcs.
\begin{itemize}
 \item On the bottom the loss is zero through the turn and increases beyond it, with
 \(\mathcal L(T,0)=2\int_{t_c}^T L(v)\dd v>2V\). Beyond \(T\) the limiting angle has real part \(\pi\) and positive imaginary part.
 \item At \(x=\pi\) the height derivative is strictly negative. On top \(\Im k=O(e^{-Y})\) uniformly, hence \(\mathcal L_x<0\). For large \(Y\) the top right value is below the saddle.
 \item At \(x=0\), \(k(-\ii y)\) increases to \(\pi-a\). The height derivative is positive with limit \(2a-\pi>0\). There is a strict high interval on the left.
\end{itemize}
Each interior component of the strict high set must meet a strict high boundary arc by the maximum principle. Two distinct components cannot attach to the same arc, since every compact subarc has a strict interior collar. The separating vertical line therefore connects the left saddle sector to the high interval on the left and the right sector to the arc containing \(T\), in the sense that each lies in the corresponding connected component. Choose paths inside these components, using horizontal directions close to \(t_0\) and a short vertical at \(T\). This gives a finite \(\Gamma\) with a strict excess of loss outside each fixed neighborhood of \(t_0\). The reflected term has a strict excess everywhere, including the endpoints where \(2xy\) vanishes. The gaps can be chosen uniformly in the running angle. First construct the arcs at the limiting angle, keep compact portions of their interiors, translate the central straight segment with \(t_0\) and the terminal vertical with \(T\), and interpolate inside the strict high sets. Continuity up to the integrable logarithm preserves every fixed exterior gap.

The local tangent in increasing \(x\) can be rotated to \(1/\sqrt{-\ii\phi''(t_0)}\) with positive real part. Also \(B^2\sin^2k=\sin^2a\,[1-2c^2/((1-c)\cos^2(t/2))]\) lies in the upper half-plane at the saddle. The positive continuation of \(B\sin k\) and \eqref{eq:Hess} thus give
\[
 B(t_0)\sin k(t_0)\sqrt{-\ii\phi''(t_0)}=\sqrt\Delta .
\]
With Lemma \ref{lem:density} this proves the absolutely normalized formula
\begin{equation}\label{eq:second}
 A_j=e^{-\ii\ee/8}\frac{\sin a}{\sqrt{p\Delta}}\,
               e^{\ii\phi(t_0)/\ee}[1+O(\ee)] .
\end{equation}
The exact real identity \(H_j^{-2}A_j=U_{jj}\) fixes the residual phase at order \(\ee\). Indeed the phase displayed in \eqref{eq:second} is
\((-1)^M H_j^2 e^{\ii\ee/8}\). The real part after removing \(H_j^2\) has the sign and normalization in \eqref{eq:T}. The two coefficient cycles compute the same number, so their unit local coefficients are never added. This completes the contour assertions of Theorems \ref{th:finite} and \ref{th:main}.

\section{A collective Einstein action and its length contour}\label{sec:geometry}
The oriented coefficients just computed belong to two representations of a single transition. We now form its squared modulus and keep the two spectral orders independent. Their difference gives a real core length at stationarity and an imaginary fluctuation along the inherited contour. Equation \eqref{eq:measure} is local in that length. Its orientation comes from the ordered pair of spectral contours.

\subsection{One tetrahedron and its double}
Glue a second copy of the tetrahedron of Section \ref{sec:barrier} to the first along corresponding faces, with opposite boundary orientations. There are six singular edges, four spherical cone links and regular volume \(2V\). For a variable set of half deficits \(\tau_e\) and prescribed source values \(\tau_e^0\), the dimensionless Euclidean action evaluated on this family is
\begin{equation}\label{eq:double}
 I_\mathrm{dbl}(\boldsymbol\tau\mid\boldsymbol\tau^0)=
 \frac{\ke}{\pi}\left[2V(\boldsymbol\tau)
       +\sum_e(\tau_e^0-\tau_e)L_e(\boldsymbol\tau)\right].
\end{equation}
Indeed a line of deficit \(2\tau_e\) contributes \(4\tau_e L_e\) to the integrated scalar curvature. Its particle term has the opposite sign and the prescribed mass. On the regular region \(R_3+2=-4\). Thus \eqref{eq:double} follows from the Euclidean version of \eqref{eq:metric} with coefficient \(\ke\). Equation \eqref{eq:sch} gives \(\dd I_\mathrm{dbl}=(\ke/\pi)\sum_e(\tau_e^0-\tau_e)\dd L_e\). The on-shell action \(2pV/\pi\) is the suppression of a reflected probability. The order and phase of a single amplitude still have to be recovered.

\subsection{Opening the measured tube}
Let \(2t=\Omega-\ii\Lambda\) and \(\omega=\Omega-2\pi\). The measured zero-linking longitude and the meridian of the drilled exterior have logarithms
\begin{equation}\label{eq:period}
 l_S=\omega-\ii\Lambda=2t-2\pi,\qquad
 m=\beta-\ii X_{\parallel}=3\pi-t-2k(t).
\end{equation}
Here \(X_{\parallel}\) is the meridional translation along the axis. It is independent of the spectral notation used earlier. We describe the marking since a change of slope can change the proposed black hole.

On the four-holed section choose peripheral generators \(U,V,W,J_0\) with product one and trace \(-2c\). Route the third curve with the changed system of stems and choose its eigenframe,
\[
 (U,W,W^{-1}VW,J_0),\qquad P=UW=\diag(e^{\ii t},e^{-\ii t}).
\] The two tree traces are those of \(W(W^{-1}VW)\) and \(W^{-1}P(W^{-1}VW)\). The equality of the peripheral traces gives \(W_{11}=e^{\ii t}W_{22}\). Replacing \(W\) by \(W^{-1}P\) preserves the diagonal entries and multiplies the upper off-diagonal by \(-e^{-\ii t}\). Thus the two half traces as functions of a relative bend \(\gamma\) are
\[
 1-B-B\cos\gamma,\qquad
 1-B-B\cos(\gamma+\pi-t).
\]
Here is the gluing argument. Each side of the section contains a planar tree with two vertices. With the tree removed, its exterior retracts to the punctured section. To see this, take a regular neighborhood of the tree. Its two vertex spheres punctured at the legs are joined by the annulus of the internal edge. The region out to the section is a product, as one sees by thickening the two planar tripods. Drilling the separating curve in a product collar of the section leaves the two sides identified across two pairs of pants. Fix the comparison on the first pair. By van Kampen there is one further gluing element on the second pair. It must agree on the common cuff, so the relative conjugation centralizes \(P\). Conversely this is sufficient, since the two restrictions then agree on that cuff and the individual tree conditions are precisely the two trace constraints.

Locally \(P\) has distinct eigenvalues. Its centralizer acts by multiplying the upper off-diagonal by a nonzero scalar, which we parametrize by a complex angle. A path over one transverse stem and back over the other goes round the new meridian once. Each tree requires half trace \(-c\), or cosine \((1+c)/B-1=\cos k\). At smooth closure \(\pi-t_0=2k(t_0)\). Of the two signs the incoming bend must be \(-k\) to give outgoing bend \(k\) at zero extra twist, since \(k(t_0)\) has nonzero imaginary part. The roots are simple and the signs persist locally. With this orientation the bends are \(-k,k\), so the extra angle \(b\) satisfies \(-k+\pi-t-b=k\). The regular meridian has lift \(2\pi\). Hence \(m=2\pi+b\), as in \eqref{eq:period}. The longitude has the section lift \(2t-2\pi\). In particular the smooth closing condition is \(m=2\pi\), with zero translation, precisely \(\phi'=0\).

One can see the actual core in the regular double without trusting a representation identity to imply existence of a metric. Appendix \ref{app:geometry} gives the four developed chords and their section marking. Near this solution the local torus has period coordinates \(x,y\) of period one,
\begin{equation}\label{eq:collar}
 \dd s^2=\dd R^2+\sinh^2 R(\beta\,\dd x+\omega\,\dd y)^2
                   +\cosh^2 R(X_{\parallel}\,\dd x+\Lambda\,\dd y)^2 .
\end{equation}
Keep \(D_\mathrm{tor}=\beta\Lambda-\omega X_{\parallel}>0\). Real changes of both components of \(t\) give real hyperbolic exteriors locally. To see this, cut off the core and the old vertex and edge collars. The nearby complex spin matrices act by real hyperbolic isometries on the future Hermitian model. The three traces of each vertex determine its nearby link up to conjugation. Indeed, diagonalize one noncentral meridian. The other two traces fix the diagonal entries of the second meridian and its determinant fixes the product of the off-diagonals. The link is irreducible at the regular double, so a diagonal conjugation fixes the remaining freedom. Along an old edge the two frames thus differ by an axial translation and rotation, which can be interpolated in its collar. Keep these rigid links and use \eqref{eq:collar} at the new boundary. Extend changes on the remaining compact regular charts by an equivariant partition of unity in the ambient future cone, and normalize the average to the hyperboloid. For a small change the developing maps stay close in first derivatives and hence remain local diffeomorphisms. The global contour constructed in Section~\ref{sec:winding} lives in the spectral variable. The local exterior argument does not require that every point of a spectral deformation be a smooth real filling.

\subsection{Metric momentum and the imaginary part}
Let \(\cV_\mathrm{ext}\) be the volume outside the cut plus \(D_\mathrm{tor}\sinh^2R/2\). The normal toward the excised core has principal curvatures \(-\coth R,-\tanh R\). The two diagonal strains in the coframe of \eqref{eq:collar} are
\((\Lambda\dd\beta-X_{\parallel}\dd\omega)/D_\mathrm{tor}\) and
\((\beta\dd\Lambda-\omega\dd X_{\parallel})/D_\mathrm{tor}\).
Contraction with the metric momentum gives the following expression. In the principal frame the two components of \(\mathcal K^{ab}-\mathcal K q^{ab}\) are \(\tanh R,\coth R\). Multiply their contractions with twice the strains by \(D_\mathrm{tor}\sinh R\cosh R/2\) to obtain
\[
 \ee\Theta_E=\sinh^2R(\Lambda\dd\beta-X_{\parallel}\dd\omega)
          +\cosh^2R(\beta\dd\Lambda-\omega\dd X_{\parallel}).
\]
The on-shell exterior action, including the inward tube face, in the same units is \(2\cV_\mathrm{ext}+D_\mathrm{tor}\cosh^2 R\). Subtracting the variation of its last term gives
\begin{equation}\label{eq:dvol}
 2\dd\cV_\mathrm{ext}=-\Lambda\dd\beta+X_{\parallel}\dd\Omega,\qquad
 \Im\phi=\cV_\mathrm{ext}+\tfrac12\Lambda(\beta-2\pi) .
\end{equation}
The second equality follows by differentiating \eqref{eq:phi} with \eqref{eq:period} and evaluating at the smooth core, where \(\cV_\mathrm{ext}=2V\). The term linear in \(\beta-2\pi\) is required away from the core.

\subsection{Why the length fluctuation is imaginary}
On the original product of sums the two orders fluctuate independently. A common shift changes an angle. Opposite shifts change the variable that becomes the length of the core. The factor of \(\ii\) in that change of variables fixes the direction of integration before we compute the second derivative.
Take independent real spectra in the amplitude and its conjugate. On their central deformations write
\[
 \Omega=t+u,\qquad \Lambda=\ii(t-u),\qquad
 I=-\ii[\phi(t)-\overline{\phi(\bar u)}].
\]
The original difference coordinate is purely imaginary. The Euclidean slice \(u=\bar t\) gives \(I=2\cV_\mathrm{ext}+\Lambda(\beta-2\pi)\). By \eqref{eq:dvol},
\[
 \dd I=X_{\parallel}\dd\Omega+(\beta-2\pi)\dd\Lambda,\qquad
 I''_*=\frac12\begin{pmatrix} A_0&B_0\\B_0&-A_0\end{pmatrix},
 \qquad A_0+\ii B_0=-\ii\phi''(t_0).
\]
Here \(A_0>0\) by Section \ref{sec:descent}. Integrating the angle by stationarity enforces \(X_{\parallel}=0\). This removes exactly the obstruction to shrinking the meridian. A thin smooth cap of a cone of angle \(\beta\) contributes \(2(2\pi-\beta)\Lambda\) to the scalar curvature integral. With the other apertures fixed, the resulting dimensionless Einstein action \(J_\mathrm{ax}\), to be divided by \(\ee\), satisfies
\begin{equation}\label{eq:length}
 \begin{gathered}
 J_\mathrm{ax}=2\cV_\mathrm{ext}+\Lambda(\beta-2\pi),\qquad
 J_\mathrm{ax}'=\beta-2\pi,\qquad J_\mathrm{ax}(\Lambda_0)=4V,\quad \Lambda_0=2y_0,\\
 J_\mathrm{ax}''(\Lambda_0)=-\frac{|\,\phi''(t_0)\,|^2}{2A_0}<0 .
 \end{gathered}
\end{equation}
The last derivative is the Schur complement of the angular curvature. Put \(\Lambda=\Lambda_0+\ii s\) for real \(s\). Then
\[
 \Re J_\mathrm{ax}(\Lambda_0+\ii s)=4V+
             \frac{|\phi''(t_0)|^2}{4A_0}s^2+O(s^4).
\]
Reality on the real axis removes odd real parts. The negative length mode therefore gives Gaussian decay along the image of the real order difference. Its sign alone would allow either orientation. The ordered measure fixes which one occurs. Figure~\ref{fig:length} gives the change of variables near the stationary point.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=latex]
 \draw[thin,->] (-1.72,0)--(1.72,0) node[right] {\(s_1\)};
 \draw[thin,->] (0,-1.62)--(0,1.7) node[above] {\(s_2\)};
 \draw[dashed] (-1.23,-1.23)--(1.23,1.23) node[right] {\(\delta\Omega\)};
 \draw[semithick,->] (-1.22,1.22)--(1.22,-1.22) node[right] {\(s_1-s_2\)};
 \fill (0,0) circle (1.25pt);
 \draw[->] (3.03,0)--(5.77,0) node[midway,above=3pt] {\(\delta\Lambda=\ii(s_1-s_2)\)};
 \begin{scope}[xshift=8.33cm]
  \draw[thin,->] (-1.8,0)--(1.8,0) node[right] {\(\Re\Lambda\)};
  \draw[semithick,->] (0,-1.58)--(0,1.65) node[above] {\(\Im\Lambda\)};
  \fill (0,0) circle (1.6pt) node[below right] {\(\Lambda_0\)};
  \node[left] at (0,.93) {\(\mathcal C_\Lambda\)};
 \end{scope}
\end{tikzpicture}
\caption{Local directions for the squared amplitude. The sum of the real spectral displacements \(s_1,s_2\) changes the angle (dashed). Their difference parametrizes the upward length contour \(\mathcal C_\Lambda\). The integrand decays in both directions away from \(\Lambda_0\).}
\label{fig:length}
\end{figure}

Choose horizontal increasing central arcs of the two spectral contours. The oriented form is \(\dd t\wedge\dd u=\dd\Lambda\wedge\dd\Omega/(2\ii)\). In real increasing arc parameters \(s_1,s_2\), write \(r=s_1-s_2,\ h=s_1+s_2\). The map \((s_1,s_2)\mapsto(r,h)\) has determinant \(+2\), with \(\dd\Lambda=\ii\dd r\) and \(\dd\Omega=\dd h\). Integrating in \(h\) first in the iterated integral gives the positive density \(\dd\Omega\,\dd\Lambda/(2\ii)\) for increasing real angle and upward length. In a fixed neighborhood use the analytic coordinate \(I=J_\mathrm{ax}+z^2/2\) with \(\partial_\Omega z>0\) at the center. Then for some fixed \(b,d_0,\kappa>0\),
\begin{equation}\label{eq:measure}
 \begin{aligned}
 \cD_p(\Lambda)&=\frac12\int_{-b}^b e^{-z^2/(2\ee)}
             W_p(t)\overline{W_p(\bar u)}\,\partial_z\Omega\,\dd z,\\
 |A_j|^2&=\int_{\Lambda_0-\ii d_0}^{\Lambda_0+\ii d_0}
       \cD_p(\Lambda)e^{-J_\mathrm{ax}(\Lambda)/\ee}
          \frac{\dd\Lambda}{\ii}+O(e^{-(4V+\kappa)/\ee}).
 \end{aligned}
\end{equation}
For this reduction first restrict the two central arcs to a small square. The strict gaps control its exterior. In the variables \((\Omega,\Lambda)\) the real part of the quadratic form is positive on the original real angle and imaginary length directions. Shift the angle to its critical value at fixed imaginary length. The mixed term is purely imaginary on the starting plane. Completing the square increases the real length loss continuously during the shift. For a sufficiently small fixed central box its side faces retain a positive gap. One may now replace the transverse contour by its local Gaussian segment. This proves \eqref{eq:measure} with its Jacobian, rather than assigning a length measure by inspection.

What could the length integral measure? A calibrated insertion \(e^{s\Lambda/\ee}\) on this contour changes the target opening to \(2\pi+s\). For small \(s\) the second derivative of the logarithmic response is \(1/(\ee J_\mathrm{ax}'')+O(1)<0\). A fixed probability law of real lengths would give a nonnegative variance here. The insertion therefore has to be defined on the ordered contours, with their exterior gaps preserved.

A function specified only at the real orders need not have this property. In particular, multiplying the individual positive mesh entries by an arbitrary exponential and then reflecting the contour would miss a condition. The residue construction reflected an odd interpolation. An insertion must continue on both halves with the corresponding parity, or the additional boundary contribution must be evaluated.

\subsection{A check before taking the modulus}
One can recover the real part of the ordered phase on the same family. This also checks that squaring has not hidden a change of orientation. Use the orthonormal bundle of a reference exterior with the same old angles. Identify the bundles continuously and use polar frames at the collars. At each old edge distribute a rotation \(\vartheta_e\) and a translation in the interior of the interval. Variations can be made zero near its two ends because the links are fixed. Write \(\Gamma\) for the Levi-Civita connection, \(\Gamma_v=\Gamma_0+v\alpha\), \(\alpha=\Gamma-\Gamma_0\), and \(\mathcal{R}_v\) for its curvature. Using the trace in the real three-dimensional representation, define the relative integral by
\[
 C_\mathrm{ex}=2\int_M\!\int_0^1\tr(\alpha\wedge\mathcal{R}_v)\dd v
             -\int_{\partial M}\tr(\Gamma_0\wedge\alpha).
\]
Only the boundary term uses a specified frame. Vary and use \(\partial_v\mathcal{R}_v=D_v\alpha\). For a coframe \(e\), torsion freedom and \(\mathcal{R}^i{}_k=-e^i\wedge e^k\) give
\[
 \delta C_\mathrm{ex}=\int_{\partial M}
       \left(2\delta e^i\wedge e^i-\tr(\Gamma\wedge\delta\Gamma)\right).
\]
In fact \(\tr(\delta\Gamma\wedge\mathcal{R})=\dd(\delta e^i\wedge e^i)\).
Put \(b=\beta\dd x+\omega\dd y,\ l=X_{\parallel}\dd x+\Lambda\dd y\).
The independent connection entries on the collar are \(\cosh R\, b,\sinh R\,l\).
The integrand is \(2(b\wedge\delta b-l\wedge\delta l)\) with the inward boundary orientation. Including the old edges of fixed angles \(\beta_e\), this yields
\[
 \tfrac18\dd C_\mathrm{ex}=\tfrac14\left(
 \omega\dd\beta-\beta\dd\omega-\Lambda\dd X_{\parallel}
       +X_{\parallel}\dd\Lambda-\sum_e\beta_e\dd\vartheta_e\right).
\]
Use brackets for differences from the smooth reference and set
\begin{equation}\label{eq:twist}
 \begin{aligned}
 \mathcal{T}&=\tfrac18 C_\mathrm{ex}
 +\tfrac14\left[(4\pi-\beta)\omega+\Lambda X_{\parallel}
                          +\sum_e\beta_e\vartheta_e\right],\\
 \dd\mathcal{T}&=\tfrac12[(2\pi-\beta)\dd\Omega+X_{\parallel}\dd\Lambda].
 \end{aligned}
\end{equation}
The first line changes to the fixed-longitude polarization and centers the meridional momentum. The second line is a differential on the family of actual exteriors. Combined with \eqref{eq:dvol} it gives exactly \((2\pi-m)\dd t\) for the complex differential. No additional parity-odd term has been included in the microscopic dynamics.

On the analytic branch \(X_{\parallel}=0\) write \(\Omega=\Omega_*(\Lambda)\), \(t=(\Omega_*-\ii\Lambda)/2\), and \(C_0=2(\pi-a)^2-a^2\). The action for the ordered spectral insertion \(e^{\ii st/\ee}\) becomes
\[
 \mathcal{S}= C_0+\mathcal{T}+\tfrac12s\Omega_*+
          \tfrac{\ii}2(J_\mathrm{ax}-s\Lambda),\qquad
 \mathcal{S}'=-(\beta-2\pi-s)t' .
\]
Its additive constant uses \eqref{eq:value}. For \(h=A_0+\ii B_0\) one has \(\Omega_*'=-B_0/A_0\) at the smooth axis. Thus \(v=\ii t'_0=\bar h/(2A_0)\). Rotating a positive horizontal tangent to \(v\) moves the argument of its quadratic decay from \(\arg h\) to \(-\arg h\) inside the right half-plane. With short connectors of strictly greater loss one obtains
\begin{equation}\label{eq:single}
 e^{\ii\ee/8} A_j=\int_{\Lambda_0-\ii d_0}^{\Lambda_0+\ii d_0}
       W_p(t(\Lambda))\, t'(\Lambda)e^{\ii\mathcal{S}(\Lambda;0)/\ee}
       \dd\Lambda+O(e^{-(2V+\kappa)/\ee}).
\end{equation}
In particular \(v/\sqrt{hv^2}=1/\sqrt h\) in the continued roots. The ordered and reflected tests give the same orientation and no extra sign. An extension in \(s\) on the central arc follows by analyticity. Its interpretation as a real measurement requires a controller implementing that ordered insertion on the full cycle.

\subsection{The resulting effective theory}
Which variable is left after the angle has been integrated out? Put \(\ee=2\pi/p\) and write \(\Lambda=\Lambda_0+\ii r\). Equations \eqref{eq:length} and \eqref{eq:measure} give a local theory of one real integration variable,
\[
 |A_j|^2=\int_{-d_0}^{d_0}\cD_p(\Lambda_0+\ii r)
            e^{-J_{\rm ax}(\Lambda_0+\ii r)/\ee}\,\dd r
       +O(e^{-(4V+\kappa)/\ee}).
\]
The smooth axis satisfies \(J_{\rm ax}=4V\), \(J'_{\rm ax}=0\) and \(J''_{\rm ax}<0\). The real length is a negative mode. The spectral difference \(r=s_1-s_2\) orients the vertical contour. Integrating out the angle fixes the density \(\cD_p\), including its factor \(1/2\). The phase of the ordered amplitude requires the separate calculation \eqref{eq:single}.

This construction identifies the action and measure near one collective saddle with an exponentially smaller remainder on the reduced contours. To lift the result to a cycle of metrics one would have to follow the other variables through the entire deformation. In particular, the existence of a smooth closed axis in the double leaves open its Lorentzian interpretation.

\section{Three tests of the black hole interpretation}\label{sec:boundaries}
A BTZ interpretation requires a developing space, a discrete identification, a physical domain and boundary conditions \cite{BTZ,BHTZ}. We test three suggestions, keeping the corresponding cycles separate.

\subsection{The original conic end}
Suppose a regular real Lorentzian vacuum region contains a smooth two-sided spacelike closed curve of length \(l>0\) with zero expansion in one null normal \(k\). Write \(T\) for the unit tangent in this argument. Both \(T\cdot\nabla_T k\) and \(k\cdot\nabla_T k\) vanish, so \(\nabla_T k\) is proportional to \(k\). In the unit anti-de Sitter quadric the extra normal term is zero. The developed normal line \(D\) is fixed. Project the position to \(D^\perp/D\), of signature \((1,1)\), and call it \(Y\). Then
\[
 Y^2=-1,\qquad (Y')^2=1,\qquad Y''=Y.
\]
The last equation follows by taking scalar products with \(Y,Y'\). The two null combinations \(Y\pm Y'\) force the return to have eigenvalues \(e^{\pm l}\). No axisymmetry is needed.

A complete degree-\(\nu\) conic germ has central spin return at integral \(\nu\). For example the two functions \((f')^{-1/2}e^{\pm\ii\nu f/2}\), \(f(\varphi+2\pi)=f(\varphi)+2\pi\), give the full return including its Jordan structure. In the product complement of the common end all loops are generated by the peripheral loops, up to conjugation. The vector returns there cannot have \(e^l>1\). This excludes a regular marginal section of the indicated kind. A time-dependent horizon with new generators, another filling topology or a curve through sources is outside the argument.

\subsection{A response at fixed duration}
For comparison, compress \(Y\) in \eqref{eq:input} to consecutive rows \(n,\ldots,m\) on the forbidden side and conjugate by \(\diag((-1)^k)\) on those rows. Denote this negative-link block by \(Y_b\). Its determinant is unchanged and the endpoint cofactor of \(Y_b-z\one\) is the positive product \(b_{n+1}\cdots b_m\). Take \(b_n>0\) and put
\[
 \mathcal{R}(z)=\frac{\prod_{k=n}^m b_k}{\det(Y_b-2\cos z)},\qquad
 T_b=(m-n+1)\ee .
\]
Take \(\sigma\) larger than every eigenangle of the block but below \(\pi\). The even function \(\mathcal{R}(\pi+\ii v)\) is positive and decays as \(e^{-T_b |v|/\ee}\) at fixed order. A continuous-time response of \(\widehat\beta=\arccos(Y_b/2)\), with \(l=\tau/\ee\), has the representation
\[
 \frac{b_n}{2\ee\sin\pi l}
      \left[\frac{\sin(l\widehat\beta)}{\sin\widehat\beta}\right]_{mn}
 =\frac1{2\pi\ee}\int_{\mathbb R}e^{\tau v/\ee}\mathcal{R}(\pi+\ii v)\,\dd v,
 \qquad |\Re\tau|<T_b .
\]
First take \(|\Re l|<1\). Partial fractions in the spectral basis reduce the integral to that of \(e^{lv}/[2(\cosh v+\cos\beta)]\). Substitution of \(w=e^v\) and the beta integral at roots \(-e^{\pm\ii\beta}\) give \(\pi\sin(l\beta)/(\sin\beta\sin\pi l)\). The determinant bound continues the combined integral to the stated strip. For an integer \(l\) with \(0<|l|\le m-n\), the numerator matrix is a signed polynomial of degree \(|l|-1\) in \(Y_b\), so its endpoint entry vanishes. At zero all entries vanish. The removable value replaces \(\sin(l\widehat\beta)\) by \(\widehat\beta\cos(l\widehat\beta)\) and \(\sin\pi l\) by \(\pi(-1)^l\). The response thus involves a derivative at those times. This transform by itself specifies no positive operator-valued measure for a clock.

For a limiting block \([t_-,t_+]\) strictly inside \((0,T)\) the derivative of the leading negative logarithm times \(\ee\) of this density before tilting is
\[
 \mathcal{A}'(v)=\int_{t_-}^{t_+}
 \frac{2\sinh v\,\dd t}{\sqrt{[2(1-B(t))+2\cosh v]^2-4B(t)^2}} .
\]
This follows by differentiating the determinant and freezing a separated resolvent as in Appendix \ref{app:rows}. For \(d=2(1-B)>0,\ C=\cosh v\) the numerator of the differentiated integrand over the cubed denominator is \(2[C(d^2+4-4B^2)+2d(C^2+1)]>0\). The derivative \(\mathcal A'\) is odd and tends to \(t_+-t_-\) as \(v\to+\infty\). The tails are uniformly controlled as well. The exact logarithmic derivative for positive \(v\) is a sum of \(\ee\sinh v/(\cosh v+\cos\beta)\) over block eigenangles, hence at least \(T_b\tanh(v/2)\). Thus a fixed tilt \(0<\tau<t_+-t_-\) selects a unique \(v>0\). In the hyperbolic identification with translation \(2v\) this gives a real dimensionless radius \(v/\pi\).

Restoring the prescribed source gives instead the exact Fourier inversion
\[
 \mathcal{R}(\sigma)=\int_{\mathbb R}\dd s\,\frac1{2\pi\ee}
       \int_{\mathbb R}\dd v\,e^{(\pi-\sigma+\ii v)s/\ee}
                   \mathcal{R}(\pi+\ii v).
\]
The \(v\) integral is first. Its line can be moved to \(\Im v=\pi-\sigma\) without poles, after which ordinary Fourier inversion applies. Joint stationarity requires \(v=\ii(\pi-\sigma)\). The return with eigenvalues \(e^{\pm2v}\) is then elliptic. The real radius arose only in the tilted response. Neither calculation identifies \(v\) with \(\Lambda_0/2\) of the third curve.

\subsection{The marked tube in the double}
The regular core has contractible period \((2\pi,0)\) and noncontractible period \((2x_0-2\pi,2y_0)\). In local complex BTZ conventions these correspond to \(r_+=\Lambda_0/(2\pi),\ r_-=\ii\omega/(2\pi)\). The outer wall is glued back into a compact geometry, with no asymptotic thermal torus. Extending the collar to infinity or changing the contractible period imposes new boundary data.

Even locally the vector spectrum of the preserved longitude is
\(\{e^{\pm\Lambda_0},e^{\pm2\ii x_0}\}\). In a real space of signature \((2,2)\) the simple reciprocal pair of real eigenvalues must span a nondegenerate plane of signature \((1,1)\), since their two null lines have to pair with each other. Its orthogonal complement has the same signature. An isometry there either fixes each null line or interchanges them and has only real eigenvalues. Since \(0<x_0<\pi/2\), this rules out the real Lorentzian form with the measured marking. Other complex metrics and their integration criteria require separate tests \cite{BCR}.

\subsection{Scope of the derivation}
Return to the twelve dots on the first page. Matching the sources cancels the classical contribution to \(\log|\mathcal A_{12}|\) but leaves the relative phases of intermediate states. In the forbidden interval the momentum is imaginary. Its magnitude is the edge length \(L(t)\), whose integral is \(2V\). The endpoint selects decay with exponent \(2V/\ee=pV/\pi\). The two exact cycles independently fix the normalization. For the squared transition the marked double realizes a local Einstein action. This is collective tunneling in the specified theory.

An unrestricted Einstein integral still needs a common measure through degenerating frames and contacts, a derivation of the state and pairing, and a joint cycle that projects to the ordered and reference preparations with their full relative coefficients. Neither a centralizer volume, a local determinant nor a half-line proper-time rule suffices. The collective action leaves \(G_N\) in \eqref{eq:mass} unchanged. It cannot tell us whether a single complex filling or interference among many microscopic histories produces the transition.

Six independent labels require uniform control of the wall and contour gaps. Wider clusters or a different cap require stability at exponential precision. Matching the full Hessian for independent source variations would test the action beyond the length fluctuation computed here.

\clearpage
\appendix
\section{One trivalent return and its sewing}\label{app:vertex}
\subsection{Two metric computations}
Leave \(K\) and the three half deficits \(\tau_e\) variable. Put
\(d_v=2\pi-\sum_{e\ni v}\tau_e\), \(A=2d_v\), and \(\mu_e=K\tau_e/\pi\).
The sphere of unit curvature with the three corresponding cone points has area \(A\) by Gauss--Bonnet. Consider a nonsingular complex shell
\[
 \dd s^2=\dd z^2+\sinh^2z\,h,\qquad q_{ab}=\sinh^2z\,h_{ab},
 \qquad z=R+\ii t,\quad R>0,\quad 0\le t\le\pi .
\]
The induced metric and second fundamental form close, while the developed vector changes sign. Requiring that vector to close would double the period. On a shell of positive width one can use \(z=u+\ii\pi\chi(u)\) with \(\chi\) constant zero and one near the two ends. This realizes the return with the same actual end metrics and their derivatives. Use the continued oriented area element.

With the Euclidean weight \(e^{-I_E}\) and the increasing normal the metric momentum gives
\[
 \pi^{ab}=-\frac{K}{4\pi}\coth z\sqrt q\,q^{ab},\qquad
 \int\pi^{ab}\dd q_{ab}=-\frac{KA}{\pi}\cosh^2 z\,\dd z,\qquad
 \Delta I_E=-\ii KA/2 .
\]
For an independent calculation the singular scalar curvature cancels the three line actions. The regular volume and two Dirichlet faces give
\[
 I_E=\frac{KA}{\pi}\left[\frac{\sinh 2z}{4}-\frac z2\right]_\mathrm{in}^\mathrm{out}
       -\frac{KA}{\pi}[\sinh z\cosh z]_\mathrm{in}^\mathrm{out}.
\]
The two derivatives in units \(KA/\pi\) are \(\sinh^2z\) and
\(-(\cosh^2z+\sinh^2z)\), agreeing pointwise with the momentum. The face term has zero period. The oriented volume changes by \(-\ii\pi A/2\). Consequently
\begin{equation}\label{eq:minus}
 \chi_v=e^{-\Delta I_E}
 =e^{\ii Kd_v}=\exp[\ii\pi(2K-\sum_e\mu_e)].
\end{equation}
At \(K=p,\tau_e=a\) the last integer is \(2p-3r=2M-3\). The action character is \(-1\) for either orientation. This use of \(K\) refers to the collective cone.

A split into three axial disks and the intervening pair of pants tests a potential sign error. In \(u=-\ii z\), the continued action \(S=\ii I_E\) on a subregion \(D\) of the link is
\[
 S_D=\frac K{2\pi}
 \left\{A_D[u+\sin u\cos u]_\mathrm{in}^\mathrm{out}
       +\int_{\partial D}k_g\dd s_h\,[u]_\mathrm{in}^\mathrm{out}\right\}.
\]
Before substituting \(z=\ii u\), the lateral face has outward curvature \(k_g/\sinh z\) and area element \(\sinh z\,\dd z\,\dd s_h\). Its contribution to \(\ii I_E\) is thus \(K/(2\pi)\) times the boundary integral above. Orthogonal joints use zero angle relative to the right angle. The full period is now \(\pi(K\chi(D)-\sum_{e\in D}\mu_e)\). The three disks contribute \(3\pi K-\pi\sum\mu_e\), and the pair of pants supplies \(-\pi K\) even in the thin-tube limit.

There is a useful check on factors of two. At a single simple ideal vertex of one tetrahedron with the other principal minors nonzero, the inverse Gram formula gives \(L_{vw}=-\tfrac12\log d_v+\text{regular}\) on each incident edge. Indeed the corresponding diagonal cofactor has a simple zero, and the mixed cofactor does not vanish. Thus \eqref{eq:sch} gives
\(V=\tfrac14d_v\log d_v+\text{regular}\). Clockwise continuation once multiplies \(e^{-KV/\pi}\) by \(e^{\ii Kd_v/2}=\ii(-1)^M\) at the indicated labels. Its square is \eqref{eq:minus}. If two ideal divisors coincide in a restricted angular family, the loop meets the monodromy of both. These qualifications matter when comparing to a single frame turn.

\subsection{The relative frame and the disk it bounds}
On one compact cut use \(SU(2)\) matrices of eigenangle \(a\), product one, modulo common rotation. Four closed noncommuting triples form
\[
 P=SO(3)^4/SO(3)_\mathrm{diag},\qquad
 \pi_1(P)=(\mathbb Z/2)^4/\langle(1,1,1,1)\rangle .
\]
Write \(\gamma_A,\ldots,\gamma_D\) for the four frame turns. For the bend \(y\) of a product \(\exp(\ii t\sigma_3)\) the collar pairing in units \(2\pi/K\) has form \(\dd y\wedge\dd t\). Indeed pairing the step \(\ii\sigma_3/2\) with \(\ii\sigma_3\dd t\) by the defining trace gives \(-\dd t\) on one rim and \(+\dd t\) on the other. Conjugation has period \(2\pi\), also when its spin lift ends at \(-1\).

Let \(D_{\rm rot}(t)=\diag(e^{\ii t},e^{-\ii t})\). Use the first pair of the chosen triple with product \(D_{\rm rot}(t)\), then \(D_{\rm rot}(-a)\). In a spectator triple take \(D_{\rm rot}(-a)\) followed by a pair with product \(D_{\rm rot}(2a-t)\). Total product is fixed. Vary \(a\le t\le T\) and rotate the first pair through \(y\). Its first axis has component \(\cot a\tan(t/2)\) along the product, by taking the trace of its partner. The transverse radius vanishes as a nonzero smooth multiple of \(\sqrt{T-t}\). The spectator stays regular since \(0<4a-2\pi\le 2a-t\le a<T\). This is a disk with boundary \(\gamma_v\). Its integral is \(2\pi(T-a)\), giving exactly \(e^{\ii K(2\pi-3a)}\). A constant rephasing of the vertex cannot alter the return on this disk.

Only one rotating plane collapses at its center. The other triods keep the quotient regular. The circle action on the fixed tangent is trivial, and the transverse disk has weight one up to orientation. At the boundary \(t=a\) bending the pair conjugates the whole chosen triod, since its third matrix lies on the axis. It therefore preserves the cap tangent there. Trivialize the ambient symplectic bundle on the disk by radial transport for a circle-invariant compatible connection (average a metric and take the compatible polar structure). In this frame the boundary Lagrangians are the orbit of one plane under the center representation. The squared determinant winds twice, with sign set by the weight of the moving plane. The Maslov index is therefore \(\pm2\). In the half-form convention \(e^{-\ii\pi\mu/2}\) the phase is \(-1\). The choice can also be checked by lifting the polar pair \(x,p_x\) to the plane with \(\rho=\sqrt{2x},\ p_\rho=\rho p_x\). In oscillator units
\[
 H_0=\tfrac12(|P|^2+|X|^2)=x(1+p_x^2)+J^2/(4x).
\]
The regular plane quantization gives minus parity at time \(\pi\) by its two oscillator zero-point terms. On rotation-invariant functions the parity factor is one. This implements the same correction. The lift or an equivalent line on the cap is extra quantum data. A positive absolute half-density alone has no such character.

\subsection{Which two signs can be multiplied}
Take the cyclic middle six in the order \(BA,BD,BC,CB,CD,CA\). The complementary order is \(DC,DB,DA,AD,AB,AC\). Setting the middle product to one is a rank-three constraint. Its characteristic rotations remove the common frame of \(B,C\). The generator upstairs is \(\gamma_B+\gamma_C=\gamma_D+\gamma_A\). Both characters are trivial on it. Next impose opposite axes for \(BC,CB\) and for \(DA,AD\). Each rank-two constraint removes an axis sphere. These spheres are simply connected. A relative bend in the remaining four side matrices lifts to \(\gamma_B\) or \(-\gamma_C\). The difference is precisely the removed common turn.

For the square root, split off the vertical space and its dual along the loop. In a periodic oriented frame the removed Lagrangian is vertical for the contained cap, or a graph over the dual for the transverse cap. Contract the symmetric graph to zero. A change of oriented frame retracts to an orthogonal rotation acting on both factors and has complex determinant one. There is no further winding in the quotient. The result for one factor is
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
Return & Action & Half-form & Corrected scalar\\
\midrule
One triod in twelve holes & \(-1\)&\(-1\)&\(1\)\\
Common turn of the two sewn triods & \(1\)&\(1\)&\(1\)\\
Relative full bend in four holes & \(-1\)&\(-1\)&\(1\)\\
Diagonal turn of all four & \(1\)&\(1\)&\(1\)\\
\bottomrule
\end{tabular}
\end{center}
A line on the other side of a pairing has the inverse character. A simultaneous real rotation on two conjugate factors cancels already at the level of the action. After the odd half-mesh has implemented the corrected choice, applying another minus to \eqref{eq:vacuum} would count it twice. In particular the ordered invariant \eqref{eq:barg} is unaffected by this cancellation.

\section{The contact domain of the real integral}\label{app:contacts}
\subsection{Transfer and the cap}
Use local partitions smooth in the elementary symmetric coefficients of each separated group. The module of polynomials in its roots times smooth coefficient functions is stable under \(T_i\). Indeed the transposition fixes a coefficient function, and a polynomial difference is divisible by \(x_i-x_j\). Expanding \([T_i,T_j]\), the transpositions cancel and the three-cycle coefficients contain
\((x_i-x_k)-(x_i-x_j)-(x_j-x_k)=0\). Thus \(P\) is permutation invariant. On a symmetric test average the polynomial factors after applying \(P\) and express them again in the coefficients. No differentiated pair singularity is left.

First take large real \(a\). Sum the permutations of the unphased chamber with fixed left count, dividing by \(k!\). The transpose of \(T_i\) for \(\rho_a\) is \(-T_i-a/x_i\). On a product of \(r\) distinct coordinates containing \(x_i\), \(T_i+a/x_i\) erases it with coefficient \(1+a+(k-r)g\). Successive transpositions therefore give
\[
 \int_C\rho_a\Big(\prod_i x_i\Big)P f
       =(-1)^k\prod_{b=0}^{k-1}(a+1+bg)\int_C\rho_a f .
\]
This identity extends over \(\Re a>-1\). The product has sign \((-1)^L\). Repetition gives \eqref{eq:shift}. The extension agrees for different partitions by the same identity on overlaps and meromorphic continuation in \(a\).

For an equivariant vector of multipliers \(v_i\), the divergence of the tangent field \(x_i v_i\), divided by the density, acts on \(f\) by
\(\sum_i(T_ix_i+a)(v_if)\). Directly
\([T_i,x_i]=1+g\sum_{j\ne i}s_{ij}\) and \([T_j,x_i]=-g s_{ij}\) for \(i\ne j\). In the product commutator the transpositions cancel in pairs, giving \([P^d,T_ix_i]=dP^d\). Hence the transferred integral of the divergence is an ordinary divergence at \(a+d\) with tests \(P^d(v_i f)\). It vanishes since the field is tangent at zero and at each pair wall. Derivatives of shrinking cutoffs contracted with this field are uniformly bounded and supported on sets of vanishing shifted measure. This proves the cap identity including multiple contacts. It uses the indicated coefficient tests, with the two sets of roots separately symmetric. An arbitrary probe of a matched pair of labeled Cartesian positions lies outside this argument.

\subsection{Comparison with the continued preparation}
Here are details explaining why the real sum can be used with the compact pairing in Assumption \ref{ass:metric}. In an identity of integrals at fixed \(g\) let the material powers at ordinary positions vary as \(a_i\). Introduce enough auxiliary spacelike locations, of powers \(t_h\) only against the ordinary positions, to open a convergence domain. Keep all null locations separately distinct. Use
\[
 \Re a_i>-1-d_i,\quad \Re t_h>-1,\quad
 \Re a_\infty>-1,\qquad
 a_\infty=-2-\sum_i a_i-\sum_h t_h-2g(J-1).
\]
This convex region includes the physical point and an open set with all finite mark powers \(a_i,t_h\) strictly between \(-1\) and zero in real part. One may take more than \(2+4g(J-1)\) auxiliary locations and use \(-1/2\) for all the finite mark powers there. The shifted chamber integrals are meromorphic on this domain.

Continue from the conjugate plane by moving the marks independently on the two copies. Carry the ordinary variables by the same map in each copy, a translation on small disks at the marks and the identity near infinity. Such maps are obtained from moving translation fields with disjoint cutoffs. In the disks the interaction with the exterior is smooth in the two sets of coefficients. On the conjugate plane use the two transfers \(P^{d_i},\bar P^{d_i}\) with the squared denominator. They commute on coefficient tests since the first has holomorphic polynomial coefficients in the elementary symmetric variables and the second their conjugates. Free diagonals have positive powers. This defines a second meromorphic integral. Small independent translations with fixed cutoffs give its holomorphic position charts. In the open convergence region the charts agree on position homotopies by Stokes' theorem. Relative velocities are \(O(r)\) at a pair or fixed mark of distance \(r\). Contracting with a cutoff derivative then costs \(O(1)\) on a shrinking set. At infinity at most linear growth suffices. These arguments persist as identities of meromorphic functions.

At positive time tilt \(\chi\) replace the transport there by the linear graph
\(y=X-e^{-\ii\chi}T,\ w=X+e^{-\ii\chi}T\). For an inversion the pair product approaches the negative axis from above. The earlier incidence in the first list crosses above the later one, as its time is larger for every inverted pair. One can interpolate to the height ordering in \eqref{eq:places} at the crossings. Keep the second list in its real order, and deform the first along straight real paths with strictly ordered imaginary separations whenever a real gap vanishes. Noninverted pairs need no crossing. This fixes the permutation lift, including the direction of exchange. The graph Jacobian in the form \(-\ii\dd y\wedge\dd w\) is \(-2\ii e^{-\ii\chi}\). In the initial convergence region bound the positive pair factors by a product of weights of order \(2g(J-1)\) in each of \(y,w\). The remaining large-coordinate weight has exponent \(-2-\Re a_\infty<-1\). On approach to a mark, \(|y-y_i|\ge|u-u_i|/\sqrt2\), and similarly for \(w\) on the other list. This gives an integrable bound uniformly as \(\chi\downarrow0\) by the product of two one-dimensional weights in each pair of null coordinates. The limiting arguments are exactly those in \eqref{eq:real}. Equality there proves equality by continuation at \(a_i=-gd_i,t_h=0\), a regular point. This compares the summed values and does not prescribe a singular graph pullback on a larger test space.

\subsection{A regulator that loses the state}
To illustrate the role of this domain replace each pair of bare logarithms by the sum of \(H_\sigma(s)=\log(\sigma+\ii s)\) at \(s=|T_i-T_k|\pm(X_i-X_k)\), with the same powers \(b_{ik}\) as in \eqref{eq:real}. Use real positions without the cap extension. At fixed \(p\), absolute values are bounded by the product of two real-list densities with gaps replaced by \(\sigma+|\text{gap}|\). At a mark sort the distances \(r_1\le\cdots\le r_k\). Bounding a positive pair power by the larger radius gives the majorant
\(\prod_{l=1}^k C(\sigma+r_l)^{-2g(j+1-l)}\).
The first \(j\) integrated powers give \(-h(j)\) in total. A deficit costs at least \(2g-1\) powers and a surplus cannot compensate it. Exterior variables have the integrable tail of order \(-2g\). The leading assignments therefore have \(j\) coordinates per mark on each list. On rescaling by \(\sigma\), these same bounds give dominated convergence.

Arrange an assignment in cells \((a,b)\) of the two physical identities. If a row uses more than one column including its material point, take an extreme occupied cell other than that material cell. Translate all its \(h\) ordinary first coordinates together in their scaled variables. All surviving factors depending on this translation involve the same row and a different column. Their time signs agree by extremality, so the dependence is holomorphic on one half-plane. The total degree at infinity is \(-2gh^2<-1\). Closing the translation integral gives zero. Thus only physical diagonal cells remain. Their neutral charges remove all cross interactions.

In one diagonal cell rotate the scaled times by \(e^{-\ii\chi}\) from \(1\) to \(-\ii\), carrying the Jacobian. The derivative is a time divergence on each order cone, tangent to its walls. For a uniform bound write \(B_\pm=1+\big|e^{-\ii\chi}|T|\pm X\big|\). The two factors at a pair are bounded in product by a constant times the product of the corresponding individual \(B_+B_-\) at its endpoints. Indeed using signed \(T\) only permutes the two factors, and the triangle inequality applies for each sign. Also \(B_+B_-\ge C(1+|T|+|X|)\). The remaining product is bounded by \(\prod_i C(1+|T_i|+|X_i|)^{-2g}\), integrable for \(g>1\). This justifies removal of a large cutoff in the divergence. At the rotated end the phase apart from the Jacobian vanishes. Write \(\mathcal{E}>0\) for the resulting integral of the products of
\(((1+|T_i-T_k|)^2+(X_i-X_k)^2)^{b_{ik}}\) with the mark at the origin. Counting labelings gives the same leading term
\(\sigma^{-24h(j)}[(-2)^j\mathcal{E}/j!]^{12}\)
for the three placements. Their normalized modulus tends to one. This example changes the state at contacts and so supplies no alternative evaluation of the projected observable.

\section{Rank, positivity and the reference estimates}\label{app:rank}
The finite upper wall matters exponentially in Section \ref{sec:barrier}. We justify the cut here to avoid assuming that removal of a single null loop bounds all later labels.

\subsection{A compact upper bound without a field-theory dimension formula}
\begin{lemma}[Walk bound]\label{lem:walk}
For one mark of order \(0\le D\le p-2\) and all remaining marks
simple, the rank of the compact intersection is at most the number
of walks from \(D\) to \(0\) in the strip \([0,p-2]\), taking one
unit step per simple mark.
\end{lemma}
Work on unordered ordinary positions away from the marks, using the sign from their volume form. The Hermitian pairing is the compact intersection with the dual loading and the middle-dimensional unit phase chosen below. Put \(k_0=p-2\) and \(G_0=1/p\). At fixed marks \(\mathcal{M}^g\) and \(\mathcal{M}^{G_0}\) have identical characters in these positions. Their quotient is single valued. We use the latter representative only for rank.

For arbitrary orders \(d_i\) of sum \(2J\), take polynomial spin spaces of highest weights \(d_i\) with \(e_i,f_i\) the raising and lowering operators. With the highest tensor \(v\) put \(B(y)=\sum_i f_i/(y-z_i)\). Average the product of \(m\) such factors on \(v\) over all \(m\)-subsets of the \(J\) variables and denote the result by \(W_m\). Write \(Y_m(\Gamma)=\int_\Gamma\mathcal{M}^{G_0}W_m\,\dd^J y\).

The arrangement diagonal formula \cite[Theorem 52 and Remark 54]{BBM} implies
\begin{equation}\label{eq:rankupper}
 \operatorname{rank}\mathfrak h\le\dim\operatorname{span}_\Gamma Y_J(\Gamma).
\end{equation}
For precision, on the ordered cover the diagonal pairing is a sum of equal logarithmic wedges in the two copies, with each selected hyperplane weight once. Terms with a cycle or a free component have zero determinant. Every surviving component is a tree attached to a single mark. Permutation alternation makes the two rational coefficients symmetric. For a tree on labeled roots, symmetrizing its product of inverse differences gives the product of inverse differences from the mark times the inverse product of the numbers of descendants including each root. This follows by expanding into linear extensions of the tree by partial fractions, then averaging over the orders. Both copies give this divisor. Summing a branch with its initial attachment stripped gives the exponential generating series \(b\) satisfying
\[
 (w\partial_w)^2 b=w e^{2b},\quad b(0)=0,\qquad b=-\log(1-w).
\]
Indeed each vertex has an unordered set of children of weight two and its two descendant divisors. The rooted forest at mark \(i\) gives \(e^{-d_i b}=(1-w)^{d_i}\). Its labeled coefficient is \((-1)^m(d_i)_{\underline m}\). Thus up to a common constant and orientation the diagonal is \((-G_0)^J(W_J(y),W_J(y'))/J!\), using the spin form with \(f_i\) transposed to \(e_i\). In particular a zero period tensor pairs trivially with every compact dual. This use of the diagonal theorem allows resonant weights.

For \(E_z=\sum_i z_i e_i\), integration by parts on a closed compact chain gives
\begin{equation}\label{eq:power}
 E_zY_m=m(p-J+m-2)Y_{m-1},\qquad
 \Big(\sum_i e_i\Big)Y_J=0 .
\end{equation}
In detail commute \(E_z\) through one product on an active set. For a removed index \(\mu\), the scalar \(\sum_i d_i z_i/(y_\mu-z_i)\) is replaced under integration by
\(-2J+p+2\sum_{\nu\ne\mu}y_\mu/(y_\mu-y_\nu)\), by differentiating the loading times \(y_\mu\). For two active indices the extra commutator is \(2(y_\mu B_\mu-y_\nu B_\nu)/(y_\mu-y_\nu)\) times the residual product. Adding both removal orders leaves \(2(B_\mu+B_\nu)\). This gives \(2(m-1)\) per removal. Averaging with an inactive index gives one per such index, hence \(J-m\). The sum proves the first formula. For the second use 1 in place of \(z_i\) in the commutation and of \(y_\mu\) in the total derivative. The active terms cancel. The total weight of \(Y_J\) is zero. Therefore \(Y_J\) is invariant and \(E_z^{p-1}Y_J=0\). In the successive applications the scalar in parentheses is \(p-l-1\) at step \(l\), unless the product has already ended.

The kernel dimension of this power on invariant tensors is minimal at generic marks. The topological rank is constant on distinct marks. If \(d_i>k_0\), specializing \(z_i=1\) and the others to zero gives zero kernel on invariants. A nonzero invariant defines a surjection from the dual of the remaining factors to that irreducible factor, and \(e_i^{k_0+1}\) is nonzero on the latter. Next specialize \(z_1=z_2\) in the polynomial matrix of the power. The first two factors split into one copy of each ordinary order from \(|d_1-d_2|\) to \(d_1+d_2\) in steps of two. Choose the remaining marks generic for all these finitely many lists. The sum of the resulting kernel dimensions bounds the original dimension from above. There is no collision of integration chains here. Starting with one order \(D\le k_0\) and all remaining orders one, iteration bounds the rank by the number of walks from \(D\) to zero in steps of one in \([0,k_0]\). A direct application to two high orders would lose part of the upper bound.
More explicitly, it is the dimension of the \emph{generic polynomial
kernel} that is bounded recursively. A specialization can only lower
the matrix rank, hence can only enlarge this kernel. At a merged
mark the raising operator is the sum on the two factors, so the
specialized kernel is the direct sum over their ordinary irreducible
summands. At the last mark invariants survive only at order zero.
No bound in the opposite direction is inferred from a collision.
\hfill\(\square\)

\subsection{Positive intervals at the physical exponent}
\begin{lemma}[Interval lower bound]\label{lem:interval}
Every tree of joins satisfying \eqref{eq:admissible} gives a compact
class with positive norm. For a fixed tree shape the distinct admissible
labelings give orthogonal classes.
\end{lemma}
For a join satisfying \eqref{eq:admissible} regularize the simplex of \(n\) ordinary positions between 0 and 1 with exponents \(-Ag,-Bg,2g\). It has a compact lift even at composite \(p\). To check this locally, a collision in the symmetric product has factors of unordered configurations of \(h\) points on a disk or a punctured disk. The character of an exchange is \(-Q\). In the type \(A\) and \(B\) cellular differentials \cite[Proposition 2.5 and (3.1)]{CMS} the coefficients are signed ratios of parabolic polynomials. Their factors are
\[
 1+Q+\cdots+Q^{l-1}\ (1\le l\le h),\qquad
 1-uQ^s\ (0\le s<h)
\]
with the second family only for a puncture. For \(h\le n\) and \(u=Q^{-A},Q^{-B},Q^{C+2}\) at the three ends, all factors are nonzero. For the last case \(C+2+n-1=A+B-n+1<p\). Rescaling cells reduces the cochains to the augmented simplex, which is acyclic for every deleted factor. This also holds for the dual. The relative-to-absolute comparison on these local collars can thus be inverted near the specified parameters.

Put \(A_l=A-l+1,\ B_l=B-l+1,\ C_l=A+B-n-l+2\). The interval period and its squared norm are respectively
\begin{align}
 S_n&=\frac1{n!}\prod_{l=1}^n
  \frac{\Gamma(1-gA_l)\Gamma(1-gB_l)\Gamma(1+lg)}
       {\Gamma(2-gC_l)\Gamma(1+g)},\label{eq:Sel}\\
 \mathfrak h_n&=\frac{[A+B-n+1]!\,[A-n]!\,[B-n]!}
              {(2\sin\theta)^n[C+1][n]![A]![B]![C]!}.\label{eq:localnorm}
\end{align}
The empty interval has value one in both formulas. For the first use the Selberg integral \cite{FW}. For the second take the standard sum of ordered chambers \cite[Theorem 1]{MY}. Both transfers together have intersection \(n!\) times the unordered one. After dividing this out the product before the common middle phase is
\[
 \prod_{l=1}^n\frac{1-Q^{-C_l}}{(1-Q^{-A_l})(1-Q^{-B_l})}\,
                                     \frac{1-Q}{1-Q^l}.
\]
The choice \(\ii^n\) gives \eqref{eq:localnorm}. Both formulas continue from generic parameters because the local invertibility just proved holds on the complement of finitely many character divisors. Pair with the dual before specializing to real exponents. The integer gamma indices in \eqref{eq:Sel} lie between one and \(p-1\). Thus the period is nonzero and the intersection is positive. To track the phase explicitly, the \(l\)-th quotient contributes \(-\ii q^{n+1-2l}\) times \([C_l]/(2\sin\theta[A_l][B_l][l])\). The exponents sum to zero. Multiplying the \(C_l\) gives \([A+B-n+1]!/[C+1]!\), as required.

Place the intervals of a binary tree in successively separated disks. A cluster with \(n\) internal positions carries exterior order \(A+B-2n\). After extracting these center powers, the remaining cross factors have a continuous logarithm and cancel against their dual in intersection. Distinct paths have different counts in some region and are orthogonal. The norm is the product of \eqref{eq:localnorm}. For one high order followed by simple orders the resulting comb paths exhaust the walk upper bound. This proves positivity on the quotient for these lists.
This proves the lemma and gives equality in Lemma~\ref{lem:walk}.
\hfill\(\square\)

\subsection{Why the particular scalar kills the radical}
\begin{lemma}[Specialization of the scalar]\label{lem:lift}
For \(d_i\le p-2\) the scalar class represented by
\(\mathcal M^g\dd^J y\) lies in the image of compactly supported
cohomology in ordinary cohomology. Its periods factor through the
compact intersection quotient at the physical exponent.
\end{lemma}
A subtlety at resonant parameters is that lifting a class and inverting a generic pairing need not commute with specialization. Here a compactly supported lift of the scalar top form exists before specialization. In a resolution obtained by iterated separation of coincident subsets the orders relative to logarithmic top forms for a group of size \(k\) are
\[
 \lambda_\infty=gk(k+1)-k,\qquad
 \lambda_\mathrm{free}=(k-1)(1+gk),\qquad
 \lambda_i=k+gk(k-1-d_i).
\]
They follow by counting differentials and internal and external powers. Use all infinity faces, free groups of size at least \(p\) and marked groups \(k>d_i\) as one union. Their orders stay strictly positive near the physical parameters. In normal crossing coordinates use a logarithmic lattice with residues \(\lambda\) on this union and \(\lambda-n\) with a sufficiently large nonnegative integer \(n\) on each other face. The top form belongs to the lattice. In a normal variable of residue \(\rho\) the differential on power \(l\ge0\) multiplies by \(l+\rho\). Thus the complex is acyclic along the positive union. Elsewhere it computes the ordinary direct image from the open set. In the only resonant case the remaining factor \(l+\rho\) differs from the circle cochain factor \(e^{2\pi\ii\rho}-1\) by a unit in the parameter germs. The contraction of all other powers preserves convergence since their large-index inverses are \(O(1/l)\). This is the local logarithmic comparison of \cite[Lemmas 22--23]{BBM}.

Remove the positive union and blow down to the symmetric product, taking the sign summand. The restricted map is proper over the configurations with at most \(d_i\) roots at mark \(i\), fewer than \(p\) at each free collision and none at infinity. Here all material orders are at most \(p-2\). A free forbidden group of size at least \(p\) entering a mark therefore remains forbidden, as does a group exceeding the order of that mark, so this is exactly its inverse image. At a collision point of this open part the stalk is the product of the local disk calculations above with at least one acyclic factor. All the same cellular pivots are units over the parameter germs. Hence compact and ordinary extensions agree there, after this direct image. Indeed, write \(j_U\) for the inclusion of the smooth configuration space into this open part and \(\mathcal L\) for the loaded sign system. The cone of \(j_{U!}\mathcal L\to Rj_{U*}\mathcal L\) has zero stalks, also over the parameter germs. On the resolution the logarithmic complex is extension by zero across the positive union by the same stalk test. Taking cohomology on the compact resolution thus gives compact supports on its complement. Proper pushforward there and the preceding comparison give the claimed lift on the configuration space. Smooth resolutions with partitions of unity give a representative of fixed compact support for sufficiently small parameter variations.
To see the implication for periods, denote the natural map from compact
to locally finite middle homology by \(j\), with the loading dual to
the integrand. Intersection against all compact opposite cycles detects
\(j\Gamma\) by duality on the smooth configuration space. Thus a radical
cycle has \(j\Gamma=0\). A compactly supported representative of the
scalar pairs with \(j\Gamma\), and its value on that cycle is zero.
This implication uses a lift of the form, not a limit of inverses.
\hfill\(\square\)

Pair the lift with the opposite-argument form, using the same analytic powers. In a convergence region this equals the diagonal integral by integration by parts and shrinking excisions. To compare to the physical lift one can also vary all powers in the comparison, independently of the fixed-\(g\) time deformation of Appendix \ref{app:contacts}. Start for instance with small positive mutual exponent and mark exponents above \(-1\) whose sum is sufficiently negative for infinity. To remove the auxiliary locations, work first in this latter convergence region. With the mutual exponent reduced, the auxiliary powers \(t_h\) can be set to zero in the absolutely convergent integral. The shifted integrals of Appendix~\ref{app:contacts} are meromorphic jointly in these powers, the material powers and the mutual exponent, by the same transfer identities. Along the slice \(t_h=0\) the convergence inequalities after transfer are convex and include the physical point. Thus the comparison on that slice continues to the specified germ. For generic powers of the remaining arrangement all boundary circle factors are invertible. The compact lift there is unique in cohomology and the pairing continues by finite local-system matrices. Near the physical powers it agrees on that generic locus with the holomorphic pairing of the lift just constructed, hence specializes to the latter. This explains why the diagonal contracts periods with the inverse of the nondegenerate intersection form. No inverse on all ordered cycles at the root is used.

\subsection{From simple intervals to the actual heavy marks}
\begin{proposition}[Rank for the material marks]\label{prop:rank}
For \(0\le d_i\le p-2\) of sum \(2J\), the compact form modulo its
radical is positive and its rank is the number of admissible labelings
of any fixed binary tree with vacuum output.
\end{proposition}
For two simple neighbors the normalized interval inclusions and the empty two-mark disk give orthogonal images. Their dimensions add to the whole walk count by the first two steps. Let \(P_i\) project to the interval and \(D=[2]\). A half turn carries phases \(-e^{\ii\pi g/2}q^{-2}\) on that image and \(e^{\ii\pi g/2}\) on the other, directly from the marked power, the two ordinary gaps and the orientation of the interval. Regularized adjacent intervals meet once at the common endpoint circle. Its coefficient has modulus \(1/(2\sin\theta)\), while each norm squared is \(D/(2\sin\theta)\). The exterior is identical up to a unit phase since both disks of three marks have net order one. Thus \(e_i=DP_i\) obeys
\[
 e_i^2=D e_i,\qquad e_i e_{i\pm1}e_i=e_i,\qquad
 [e_i,e_k]=0\ (|i-k|>1),\qquad
 R_i=e^{\ii\pi g/2}(1-q^{-1}e_i).
\]
Here \(R_i\) is the positive elementary exchange. Compact representatives for a canceled pair can be moved off a small disk at an unmarked point and then transported to the insertion gap. Factoring their intersections there proves independence of the choice on the positive quotient.

In the planar presentation of these relations \cite[Section 6]{Kauffman}, pair two matchings by reflection, giving \(D\) per closed circle. The product of all odd \(P_i\)'s is the diagram projector onto the normalized consecutive cups \(u_0\). Sandwiching any diagram between those projectors multiplies by its pairing with \(u_0\). The consecutive interval vector is fixed by every one of those projectors. Thus the map from diagrams applied to \(u_0\) to diagrams applied to that vector is isometric on the quotient.

Starting with the empty and single idempotents \(f_0,f_1\), put
\[
 F=f_r\otimes1,\qquad
 f_{r+1}=F-\frac{[r]}{[r+1]}F e_r F,\qquad
 \operatorname{ptr} f_r=\frac{[r+1]}{[r]}f_{r-1}\quad(1\le r\le k_0).
\]
Closing the last strand proves the last identity by induction from a circle. In the induction \(e_r F e_r=[r+1]f_{r-1}e_r/[r]\), so the new box is idempotent and kills every neighboring turnback. The complementary projection is a copy of \(f_{r-1}\) by the cup inclusion multiplied by \(\sqrt{[r]/[r+1]}\) and projected with \(F\). The first excluded box \(f_{p-1}\) has trace \([p]=0\). Every closed pairing involving it either has a turnback or its trace times circles, after expanding the other boxes. Thus the diagrams give one orthonormal vacuum vector per walk. The walk rank proved above shows that they exhaust the simple cut.

Split every mark \(d_i\) into that many simple marks in a tiny disk with no ordinary position inside. Exterior loadings agree up to single-valued factors, so every finite intersection matrix is preserved. Internal elementary exchanges have the empty eigenvalue. The image therefore lies in the joint range of the boxes \(f_{d_i}\). More precisely, take any finite family of compact cycles, choose the splitting small enough for their joint support, and compare its Gram matrix with the one in the positive simple quotient. This bounds its rank by the dimension of the projected subspace. It also proves positivity. No map on arbitrary representatives modulo the radical is needed for this bound. In the trace quotient the box classes \(F_r\) satisfy \(F_r F_1=F_{r+1}+F_{r-1}\), \(F_{-1}=F_{k_0+1}=0\). Between individual boxes only the straight identity survives when their labels agree. Thus the coefficient of \(F_0\) in the product counts the projected rank. The ordinary two-step recursion first gives \(F_A F_B=\sum_{C=|A-B|,\,\mathrm{step}\ 2}^{A+B}F_C\) before truncation. The relation \(F_{k_0+1+l}=-F_{k_0+1-l}\) cancels precisely the terms above \(2k_0-A-B\). The remaining list is \eqref{eq:admissible}. The separated interval lower bound attains it. This argument keeps every internal disk empty while splitting. Allowing internal positions there would give a larger space.
The matching upper and lower bounds prove Proposition~\ref{prop:rank}.
\hfill\(\square\)

\subsection{Size on the displacement circle}
\begin{lemma}[Uniform displacement bound]\label{lem:circle}
For the two translated cluster patterns of \eqref{eq:places} and
\(r_0=1/16\), the normalized circular means in \eqref{eq:parseval}
satisfy \(M_P+M_Q\le p^{Cp^2}\) with \(C\) independent of \(p\).
\end{lemma}
We detail the second inequality of \eqref{eq:parseval}, since an uncontrolled fixed-order expansion could dominate the small signal. First take \(2J=O(p)\) simple marks on a bounded real interval, with gaps at least \(p^{-C}\). A noncrossing matching can be represented by ordinary intervals on the semicircles with its matched endpoints as diameters. Start with an innermost cup and use the isometric interval insertion above in reverse order of removal. Moving a neutral two-mark disk past earlier marks preserves the normalized cup up to phase, by the two elementary crossing resolutions. This proves the representation by induction. Nested circles are separated by at least the minimum gap, by subtracting the center distance from the difference of the radii. Use end circles of radius a small fraction of that gap. All required distances are then between \(p^{-C'}\) and \(p^{C'}\), lengths are bounded, and each end coefficient is \(O(p)\). There are \(O(p^2)\) factors of bounded exponent. The normalized matching period is bounded by \(p^{C''p^2}\). This estimate also holds under ambient maps of polynomially bounded Lipschitz constants for the map and its inverse.

A unit walk uses \(O(p)\) boxes of at most \(p-2\) strands and \(O(p)\) square roots of sine ratios. To avoid exponential nesting of the two copies of \(F\), peel a single strand by the single-box recursion \cite[Proposition 3.3]{Morrison}. In translating the loop value \(-[2]\) to \(D=[2]\), send each elementary turnback to \(-e_i\). This preserves the absolute bounds. There are at most \(p\) choices per step with coefficient at most \(p\) in modulus, each leaving just one smaller box. Each step adds at most one cup and cap, so closed circles cost at most \(D^{O(p^2)}\). The coefficient sum is bounded by \(p^{C p^2}\). At most \(2^{2J}\) walks suffice. This gives the same bound, with a changed constant, for the whole simple period vector.

On \(|\delta|=r_0\) split each mark to \(z_i+t l\), \(1\le l\le d_i\), with \(|t|=p^{-4}\). Rotate the cluster offsets and then the small bundles with cutoffs in disjoint annuli of fixed radius ratios. The real configuration has polynomial spacing, and the maps have bounded distortion for bounded representatives of the angles. Further turns act unitarily. For any representative of a heavy unit cycle first split on a disk small enough for its support. The resulting vector has norm one in the simple cut. Transport radially to the indicated circle by the unitary local system. Its norm stays one and its period divided by \(\prod_i\prod_{k<l}(t(k-l))^{g/2}\) is regular at \(t=0\), by keeping a compact exterior support fixed for small \(t\). There is no other collision on the disk. The inverse factor on the boundary costs at most \(p^{C p^2}\). The maximum principle at zero and the supremum over heavy unit cycles give the heavy norm bound.

Finally both \(b_S\) and its reciprocal satisfy the same bound. In \eqref{eq:Sel} there are \(O(p)\) gamma factors of arguments of size \(O(p)\) at distance at least \(1/p\) from any pole. Reflection and Stirling give absolute logarithms \(O(p\log p)\) per factor. The intersection normalization in \eqref{eq:localnorm} costs \(p^{O(p)}\) in either direction. For three marks take the two successive intervals and then move the offsets by a fractional linear transformation. Changing variables in the period, or integrating the three infinitesimal projective fields on the compact support, gives the three powers fixed by \(h\). The fixed shape ratios cost \(e^{O(p^2)}\). The number of clusters is fixed. This proves the uniform estimate used after \eqref{eq:parseval}. \hfill\(\square\)

\section{Direct reduction of the two real lists}\label{app:count}
We now derive the needed row equation from \eqref{eq:table}. The word computation is bilinear. Positivity of the Hermitian compact response was proved separately in Appendix \ref{app:rank}. Keeping these two forms distinct is important for the phase.

\begin{proposition}[The leading contraction at fixed order]\label{prop:realcount}
For each sufficiently large fixed \(p=25M\), let \(\delta\downarrow0\)
on the lift in \eqref{eq:places}. The normalized leading coefficient
of the two real lists is \(H_j^8D_j^{-4}U_{jj}\). The identification
requires only the first value and rows \(0\le n<N\) of
\eqref{eq:initial} once the finite column has been constructed.
\end{proposition}
We first isolate the balanced local coefficients. The exchange calculation
then supplies the external phase. Finally we compare the remaining column
to the initial-value problem. Uniformity as \(p\) grows is the separate
content of Lemma~\ref{lem:circle} and \eqref{eq:parseval}.

\subsection{Local neutrality at fixed order}
Use charge \(j_i=d_i/2\) for a mark and \(-1\) for an ordinary letter \(\mathsf o\). Write \(h(n)=g n(n+1)-n\), also at negative integral \(n\) for the purpose of counting. Around a group of spin sum \(l\) scale \(k\) ordinary positions to its fixed offsets. Including the external subtraction, the scaling power is \(h(l-k)\). For nonzero integral \(n\) this is positive, including \(h(-1)=1\). To control matching at infinity in scaled variables, sort the large absolute radii. The \(s\)-th radius carries at most a constant times \(\langle r_s\rangle^{2g(s-1-l)}\), by assigning each positive pair power to the larger radius. For \(k\le l\) the upper tail is integrable. For \(k>l\) the growth to \(O(\delta^{-1})\) costs at most \(\delta^{-h(l-k)}\). Exterior positions have the integrable unscaled tail of order \(-2g\). For bounded marked collisions isolate a subgroup by an empty annulus among \(J+1\) nested annuli and use the symmetric partition of Appendix \ref{app:contacts}. The transferred derivatives preserve the large-radius bounds by separation. Thus no excess can pay for a deficit elsewhere, and an exterior letter itself forces a deficit. For clarity, a surplus of \(m=k-l>0\) costs at most \(\prod_{s=1}^m\delta^{-1-2g(s-1)}=\delta^{-h(-m)}\). Integrate the ordered surplus radii from the outside of a fixed rescaled ball to the cluster cutoff and drop their ordering for this upper bound. Every deficit leaves a strict positive power. Since the sum of the required counts is \(J\), the surviving balanced term factors by dominated convergence, with unit cross powers from neutrality. In a common gap the counts at its ends already fix their allocation. This proves the fixed-order leading term. Uniform displacement control uses \eqref{eq:parseval} on the full periods.

Let \(\Psi\) be the vector of unphased real integrals of one balanced local list. Define \(E\) by deleting an ordinary letter in all slots with weight \(Q^{-\text{charge to its left}}\), and \(E'\) with the charge to the right. Then \(E\Psi=E'\Psi=0\). To see this integrate one position with the rest fixed and close it above or below. Its decay at infinity is of order \(-2g\). The two branch choices give the two indicated slot factors, including every slot within an ordinary run. For a proof through contacts start with mark powers \(a_i\) of real part in \((-1,0)\) and multiply each ordinary integrand by \((t+\ii L)^{-s}\), \(L>0\), for the upper closure and the reflected version for the lower. For large \(\Re s\) the closure and the other integrations converge absolutely. Continue on \(\Re a_i>-1-d_i,\ \Re(\sum a_i-s)+2g(l-1)<-1\) by \eqref{eq:shift}. The physical point \(s=0\) has no pole.

\subsection{Eliminating the invisible words}
For a homogeneous word \(u\) set \(K u=Q^{-\mathrm{charge}(u)}u\) and \(F u=\mathsf o u-(K u)\mathsf o\). Write \(v_a\) for a named mark of spin \(a\) and \(v_a[r]=F^r v_a\). Both \(E,F\) obey \(D(uv)=D(u)v+(Ku)D(v)\). For \(E'\) the factor \(K\) acts on the right in the first term. Expanding gives
\[
 EF-QFE=1-K^2,\quad E'v_a[r]=0,\qquad
 Ev_a[r]=c_r(a)v_a[r-1],\quad
 c_r(a)=[r]_Q(1-Q^{-2a+r-1}).
\]
Write \(C_r(a)=\prod_{l=1}^r c_l(a)\), \(C_0(a)=1\). Products of \(v_{j_i}[r_i]\) followed by \(\mathsf o^k\) form a triangular basis. The leading word puts \(r_i\) letters immediately before mark \(i\), and the other words move letters to the right. Because \(l<p\), \(E'\Psi=0\) removes every \(k>0\).

In the bilinear inversion pairing of \eqref{eq:table}, a block in one word can be paired first with its assigned subsequence in the other. Crossings with the complement depend only on that allocation and total charges. By the two deletions the only partner of \(v_a[r]\) in elementary words is \(\mathsf o^r v_a\), with value \(C_r(a)\). Hence all \(r>2a\) vanish even inside a longer pairing with opposite order. The truncation respects \(E,F\) since \(c_{2a+1}(a)=0\). In equal order the remaining products are orthogonal with entries \(\prod_i C_{r_i}(j_i)\). The first block must find enough ordinary letters before its own mark. Symmetry gives the opposite inequality, then the same argument applies to the next block. Also \(E^t=F\) by moving a leftmost letter, since the term ending in a letter pairs to zero.

The surviving neutral vector \(T_D\) is killed by \(F\) as well. Indeed
\(EF^k T_D=[k]_Q(1-Q^{k-1})F^{k-1}T_D\),
and \(F^{l+1}T_D=0\). Descend through \(k=2\), using \(l\le p-2\) in the preparations at issue. For a triple \(a,b,c\), expand \(T_D=\sum T_r v_c[r]\). Its last coefficient is the highest vector of the first two marks at \(n=a+b-c\) steps, and \(T_{r-1}=-Q^{r-1-c}F T_r\). The normalized leading coefficient one gives that highest vector as
\begin{equation}\label{eq:highest}
 u_{ab}^c=\sum_{k=0}^n(-1)^k Q^{-ak+k(k-1)/2}
       \frac{C_n(b)}{C_{n-k}(b) C_k(a)}\,v_a[k]v_b[n-k].
\end{equation}
This follows by canceling the two terms of each deletion. The pair is the \(c=0\) case. The isolated periods in Appendix \ref{app:rank} ensure nonzero normalization.

\subsection{Exchanges and frames}
To reverse adjacent named blocks on the right against the desired order on the left, write \(A[u]=v_a[u]\), \(B[t]=v_b[t]\). Direct matching gives
\begin{equation}\label{eq:transfer}
 \mathcal{R}(B[t]A[u])=\sum_{e=0}^{\min(t,\,2a-u)}
 Q^{(a-u)(b-t+e)}\genfrac{[}{]}{0pt}{}{t}{e}_Q
       \prod_{k=0}^{e-1}(1-Q^{-2b+t-e+k})\, A[u+e]B[t-e],
\end{equation}
where the binomial is the factorial ratio using \([\,\cdot\,]_Q\). Indeed \(s=t-e\) letters must be retained for \(B\). In the expansion of \(B[t]\), putting \(l\) letters after the mark has coefficient \((-Q^{-b})^l Q^{l(l-1)/2}\genfrac{[}{]}{0pt}{}{t}{l}_Q\). These \(l\) letters go to \(A\), and choosing the \(s\) among the earlier letters costs \(\genfrac{[}{]}{0pt}{}{t-l}{s}_Q\). The further crossings give \(Q^{(a-u-l)(b-s)}\). Divide by the two diagonal pairings and sum over \(0\le l\le e\). The binomial expansion of the product in \eqref{eq:transfer} gives the answer.

Why can we iterate this two-block calculation in a much longer word? Fix the subsequence of the left word assigned to the adjacent pair on the right. Each outside letter lies to the same side of both right blocks, so its external inversions with the pair depend only on the chosen positions and their charges. Inside the subsequence the marks occur in the desired order \(A,B\). Expand it in the monic triangular basis \(A[r]B[s]\mathsf o^k\). For \(k>0\) both pairings vanish by the right deletion. For \(k=0\) an excessive count vanishes on either side by the single-block pairing. For the remaining terms the identity is exactly \eqref{eq:transfer} tested against the orthogonal products. This expansion never divides by a factorial of the total count, which can reach \(p\). Summing over subsequences proves the replacement at every adjacent step that removes an inversion.

For equal spin \(j\) take unit bilinear components \(e_r=v_j[r]/\sqrt{C_r(j)}\) with the powers in
\[
 C_r(j)=(q-q^{-1})^r q^{r(r-1)-dr}[r]![d]!/[d-r]!
\]
continued consistently. The cup is
\(P=\sum_{r=0}^d(-1)^r q^{j-r}e_r e_{d-r}\).
Its pairing with itself is \(D_j\), and two bends straighten since \(d\) is even. At \(n=2j-l\), the zero-step output in \eqref{eq:transfer} comes only from the last term in \eqref{eq:highest}. The eigenvalue is
\[
 (-1)^n Q^{j^2-2jn+n(n-1)/2}=H_l/H_j^2 .
\]
The transfer commutes with deletion. Pair the two sides against a test product and move \(E\) onto it as \(F\), using the leftmost-letter argument in either order. Nondegeneracy in the truncated product basis gives the identity. By symmetry of the inversion pairing the transpose is the transfer in the opposite ordering, so the same argument intertwines \(F\). The eigenvalue therefore extends to descendants. For either adjacent pair in a vacuum triod it is \(H_j^{-1}\).

Reversing the second word complements all inversions. For the reflection-symmetric triple the unphased integrals are real and the complement phase is \(Q^{-(3j+3j^2)/2}\) by neutrality. Sorting the reversed triple back costs \(H_j^{-3}\), equal to that phase since \(j\) is even. Its squared bilinear value is thus real. Four copies permit division by its square regardless of sign. The pair uses the positive two-point frame and contributes the cube of its squared value in the reference denominator. Translation and positive scaling of the identical offsets preserve these conventions. To see nonvanishing without using a phase of the desired matrix element, apply the same leading-count reduction to each diagonal reference. Its compact expansion has a nonzero vacuum coefficient, the squared norm of the product of the isolated periods in Appendix \ref{app:rank}. Neutral groups in the repeated list have the same order, so the leading chamber coefficient factors into the separate bilinear values, times the common measure phase. Neither local value can vanish. For a pair the two-point convention fixes the square root. The four equal triod factors enter through an even power of the real squared value. The common \((-\ii)^J\) is one here since \(J=96M\).

For \(wv\mapsto vw\) with charges \(h_w,h_v\), routing a single mark through a block extends \eqref{eq:transfer} to the expression
\[
 \sum_e Q^{h_v(h_w+e)}(F^e v)(E^e w)/[e]_Q! .
\]
 To verify it split \(w=w_1 w_2\). The two successive moves give the extra exponent \(-e_2(h_{w_1}+e_1)\) from \(K^{e_2}E^{e_1} w_1\) in the product rule. Splitting \(v\) instead gives \(-e_2 h_{v_1}\) from \(F^{e_1}K^{e_2}v_1\). The two binomial rules agree with the stated coefficients. The single mark keeps \(e<p\). A neutral closed block therefore passes through with coefficient one.

Write the six edge names as \(a,b,s,n,c,d'\) in the order of Section \ref{sec:prem}. After the eleven turns the incidence word is \(a,b,s\mid a,n,c\mid b,n,d'\mid s,c,d'\). Continue within the four triods to
\(s,a,b\mid a,c,n\mid n,d',b\mid d',c,s\).
These are \(2+1+2+3\) further inversions and give \(H_j^{-8}\). No original crossing is undone because within each triple the incidence order initially agrees with the edge list. Therefore the new reduced permutation can be evaluated by the inversion weights directly. Remove the middle and exterior cups by the neutral rule. In the remaining cyclic word \(a,b,a,c,d',b,d',c\) isolate the middle four ends \(a,c,d',b\). Their complement occurs in order \(d',c,a,b\). Moving the last \(b\) over the other three ends brings this to \(b,d',c,a\). The three have total spin \(j\) in the vacuum, giving \(H_j^{-2}\). In the required braid \(b\) passes over \(c,d'\) but under \(a\). Changing the latter overcrossing to an undercrossing costs an inverse \emph{full} exchange on the fixed \(a,b\) channel \(j\), hence \((H_j^{-1})^{-2}=H_j^2\). Hence the planar closure has precisely the phase and cup factors in \eqref{eq:vacuum}.

\subsection{The last count and the initial condition}
The squared bilinear norm of \eqref{eq:highest} is
\begin{equation}\label{eq:countnorm}
 \mathcal{N}_{ab}^c=(q-q^{-1})^n q^{2n(a-b-c-1)}
 \frac{[n]![2b]![a+b+c+1]![2a-n]!}{[2b-n]![2c+1]![2a]!}.
\end{equation}
To verify it divide the sum of the squared coefficients times \(C_k(a)C_{n-k}(b)\) by \(C_n(b)\). With \((z;Q)_k=\prod_{t<k,\,t\ge0}(1-zQ^t)\), \(A=Q^{-2a}\), \(B=Q^{2b-n+1}\), it becomes
\[
 \sum_{k=0}^n\frac{(Q^{-n};Q)_k(B;Q)_k}{(Q;Q)_k(A;Q)_k}
             (A Q^n/B)^k=\frac{(A/B;Q)_n}{(A;Q)_n}.
\]
Multiply by \((A;Q)_n\) and put \(Z=A/B\). The summands are
\((-1)^k Q^{k(k-1)/2}\genfrac{[}{]}{0pt}{}{n}{k}_Q
\prod_{t=0}^{k-1}(Z-AQ^t)(A Q^k;Q)_{n-k}\).
Their sum is the Newton expansion of \((Z;Q)_n\), by multiplying by \(1-ZQ^n\) and using \(Z=(Z-AQ^k)+AQ^k\) for induction. Converting factorials gives \eqref{eq:countnorm}.

The splitting \(I_{ab}^c v_c[l]=F^l u_{ab}^c/\sqrt{\mathcal{N}_{ab}^c}\) is isometric by \(E^t=F\) and the coefficients \(c_l(c)\). At generic \(q\) distinct highest strings are orthogonal by transposition, and their dimensions sum to the product dimension. We use polynomial identities there and specialize only rows regular at the actual weight. Let \(I=I_{jj}^j\). The triod is \((I\otimes1)P/\sqrt{D_j}\). Shifting it cyclically gives the same vector in the other bend. Indeed the ratio on the unique line squares to one by the equal norms and cubes to one because the three component factors \(Q^{j-r_i}\) multiply to one. For the transpose bend,
\((P^t\otimes1)(1\otimes I)=(-1)^j I^t\).
Both sides intertwine the three operations and the component on input \(e_0 e_j\) and output \(e_0\) has ratio
\(q^j(-1)^jQ^{-j(j+1)/2}\sqrt{C_d(j)}/C_j(j)=(-1)^j\).
Here \(j\) is even.

Set
\[
 \widehat\psi_n=(I_{jj}^n\otimes1) I_{nj}^j e_0,\qquad
 \widehat\phi_j=(1\otimes I)I e_0,\qquad
 \widehat\phi_0=e_0P/\sqrt{D_j}.
\]
Closing two trees gives the top component times \(D_j\) because their composition commutes with \(E,F,K\). Four unit triods cost \(D_j^{-2}\). Thus \(T_j^\mathrm{pl}=(\widehat\psi_j,\widehat\phi_j)/D_j\), and the transpose bend gives \((\widehat\psi_0,\widehat\phi_j)=1/\sqrt{D_j}\). Choose norms
\[
 L_n=\sqrt{\mathcal{N}_{jj}^n\mathcal{N}_{nj}^j}
 =(q-q^{-1})^{d/2}q^{-2n(d-n)-d}
 \frac{[n]![d+n+1]!}{[2n]!\sqrt{D_nD_j}}.
\]
Only zero steps in the first register enter the vacuum projection of \(\widehat\psi_n\). The coefficient on that component in \(F^k u_{jj}^n\) is \(Q^{-jk}\). With the raw cup coefficients \(\chi_r=(-1)^r Q^{jr-r(r+1)/2}\), use
\(\chi_r C_r(j)C_{d-r}(j)=C_d(j)(-1)^r Q^{r(r-1-d)/2}\).
The residual sum relative to \(k=0\) is \(\mathcal{N}_{nj}^j/C_n(j)\) by the preceding Newton identity. Therefore
\[
 (\widehat\psi_n,\widehat\phi_0)=
 \frac{(-1)^{d-n}Q^{-(d-n)(n+1)/2}C_d(j)\mathcal{N}_{nj}^j}
       {C_n(j)L_0 L_n}=(-1)^n\frac{\sqrt{D_n}}{D_j}.
\]
On the last two registers put
\(Y=qK^{-1}+q^{-1}K+(q-q^{-1})QK^{-1}FE\).
On a string of initial charge \(l\), the relation for \(EF-QFE\) gives eigenvalue \(2\cos t_l\). The third count in \(L_n\widehat\psi_n\) is at most \(n\). With first count zero its top component is \((0,d-n,n)\) with coefficient one. The symmetric operation \(Y\) increases it by at most one. By triangularity in the generic highest basis the bandwidth is one. On \((0,d-n-1,n+1)\) the only contributing term in \(FE\) is \(K_2 F_3 E_2\), so the coefficient is
\((q-q^{-1})^2q^{2d-4n-2}[d-n][n+1]\).
Multiplication by \(L_{n+1}/L_n\) gives
\[
 -4\sin^2\theta\,\frac{[n+1]^2[d-n][d+n+2]}
                         {[2n+2]\sqrt{D_nD_{n+1}}}=-b_{n+1}.
\]
The diagonal follows from the vacuum projection at \(2\cos\theta\). All row identities for \(n<N\) involve only regular vectors through \(N\). Pairing with \(\widehat\phi_j\) and dividing by \(\sqrt{D_nD_j}\) proves \eqref{eq:initial} with its indicated first value. The common initial-value problem fixes the identification of the real matching scalar with the same compact-cut entry. No vector beyond the root wall enters this check. \hfill\(\square\)

\section{The finite difference leading to three circles}\label{app:sum}
Allow any integer \(0\le s\le N\) in place of \(j\) as the column label, keeping \(d=2j\) fixed. Put \(h=\theta\) and \(b'_n=[d-n]![n]!^2/[d+n+1]!\). The candidate solution of \eqref{eq:initial} with spectral term \([s][s+1]\) is \(u_n=\sum_{\max(n,s)\le t\le\min(n+s,N)} f(n,t)\), with
\[
 f(n,t)=(-1)^t b'_n b'_s
       \frac{[d+t+1]!}{[t-n]!^2[t-s]!^2[d-t]![n+s-t]!^2}.
\]
Only \(t=s\) occurs at \(n=0\), giving \(u_0=(-1)^s/D_j\). Denote the sum by \(u_n(s)\). The next row has
\[
 \frac{u_1}{u_0}=\frac{[s]^2-[d+s+2][d-s]}{[d][d+2]}
                      =\frac{[2][s][s+1]}{[d][d+2]}-1 ,
\]
as required at zero. A term at \(s+1>N\) has zero coefficient by \([p]=0\).

For \(1\le n<N\) put \(U=nh,\ U'=U+h,\ S=(s+1)h,\ x=(t-n)h,\ y=S-x\). In this appendix alone write
\[
 \begin{gathered}
 R(v)=\sin^2((d+1)h)-\sin^2 v,\quad A=R(U)/\sin2U,\quad B=\sin^2 U'/\sin2U',\\
 c_0=\sin(U+U'),\qquad g_0=\sin S,\\
 P(x)=A\sin^2 y+B\sin^2 x+g_0\sin x\sin y,\quad
 G(n,t)=-\frac{\sin^2(U'-y)}{\sin^2 y}\frac{P(x)}{c_0}.
 \end{gathered}
\]
The identity to sum is
\begin{equation}\label{eq:tel}
 \begin{aligned}
 &\sin^2h\big\{a_n^+ f(n+1,t)+a_n^- f(n-1,t)
             +(a_n^++a_n^--[s][s+1])f(n,t)\big\}\\
 &\hspace{25mm}=G(n,t+1)f(n,t+1)-G(n,t)f(n,t).
 \end{aligned}
\end{equation}
In the interior the ratios are
\begin{align*}
 \frac{f(n+1,t)}{f(n,t)}&=\frac{[n+1]^2[t-n]^2}{[d-n][d+n+2][n+s-t+1]^2},\\
 \frac{f(n-1,t)}{f(n,t)}&=\frac{[d-n+1][d+n+1][n+s-t]^2}{[n]^2[t-n+1]^2},\\
 \frac{f(n,t+1)}{f(n,t)}&=-\frac{[d+t+2][d-t][n+s-t]^2}{[t-n+1]^2[t-s+1]^2}.
\end{align*}
After multiplying by \(c_0/f(n,t)\) use the following subtractions of squared sines.
{\small
\begin{align*}
 \frac{R(U+x)P(x)-R(U)A\sin^2y}{\sin^2x}
 &= B R(U+x)+\sin y\{A\sin(2U-y)-g_0\sin(2U+x)\},\\
 \frac{\sin^2(U'-y)P(x)-\sin^2 U'\,B\sin^2x}{\sin^2y}
 &= A\sin^2(U'-y)+\sin x\{B\sin(2U'+x)-g_0\sin(2U'-y)\}.
\end{align*}}
Add the first at \(x+h\) to the second at \(x\), with \(y=S-x\) in each. The sum is \(A\sin^2 U+B R(U')-g_0 c_0\sin(S-h)\), proving \eqref{eq:tel}.

At the boundary use reciprocal factorials, extended by zero below index zero. In the product \(Gf\) perform the cancellations first. The factorials with indices \(t-s,n+s-t\) are replaced by those with indices \(t-s-1,n+s-t+1\), respectively. This defines \(Gf\) even at \(t=n+s+1\). The rule \(1/[k-1]!=[k]/[k]!\) proves the cleared identity through the new edge entries at \(n-1,n+s+1\). At \(N+1\) the numerator contains \([p]\), with all nonnegative denominator indices below \(p\). Thus there is no upper boundary term. The last row \(n=N\) needs care because \(b'_{N+1}\) is singular. For \(t\le N\) the forward summand at \(n=N\) is identically zero by support. Use the identity at generic \(h\) on just this range and then take \(h\to\theta\), retaining \(G(N,N+1) f(N,N+1)\) in its canceled form. It vanishes by \([p]=0\), including \(s=0\). Also \(a_N^+=0\). This proves the terminal equation without evaluating \(b'_{N+1}\). Here \(N+1\le d\) and \(2N+1<p\), so the remaining factorials, including \(n+s-t+1\) on the support of the canceled product, are regular.

Define \(U_{ns}=(-1)^{n+s}\sqrt{D_nD_s}\,u_n(s)\). The sum is real symmetric and \(U_{0s}=\sqrt{D_s}/D_j\). Directly \(4\sin^2\theta\,a_n^+\sqrt{D_n/D_{n+1}}=b_{n+1}\) on the interior, and \(2\cos\theta-4\sin^2\theta(a_n^++a_n^-)=d_n^Y\). The backward coefficient follows by the same substitution. Thus \(YU=UX\) including the two boundary rows. Distinct eigenvalues of the real symmetric \(Y\) make \(U^2=U^{\mathsf T}U\) diagonal. It commutes with \(U\), whose first row has no zero, so all its diagonal entries coincide. The first is
\[
 D_j^{-2}\sum_{s=0}^N[2s+1]=[N+1]^2/D_j^2=1 .
\]
This proves \eqref{eq:input} without using orthogonality of a continued recoupling formula. In particular for the even column \(s=j\), uniqueness gives \(u_n(j)=t_n^\mathrm{pl}\).

At \(n=s=j\) set \(t=j+k\) and use \([p-1-l]![l]!=[p-1]!\). The numerator leaves \(1/[m-k]!\) after reflection. The denominator has four factors \([k]!\) and three factors \([j-k]!\), proving \eqref{eq:short}.

\section{The two-row estimate and its absolute normalization}\label{app:rows}
Use \(X=2\cos t\), \(P_*=\det(X-Y)\), \(B_*=\prod_{i=1}^N b_i\), and define
\[
 \mathsf{G}_s=(X-Y)^{-1}_{ss},\qquad g_i=(X-Y)^{-1}_{i-1,i},\qquad
 \mathcal{D}_i=\mathsf{G}_{i-1}\mathsf{G}_i,\qquad \mathcal{R}_s=D_j V_p R_s/L_s .
\]
All germs start at \(X>2\), \(t=-\ii y\), and continue to the open strip in Lemma \ref{lem:density}.

\subsection{A factorization on the exact mesh}
By cofactors, \(\mathsf{G}_s=B_*L_sR_s/P_*\). On the mesh where the measured component is nonzero, \(\mathcal{R}_s(t_l)=(-1)^l\), since \(L_s(x_l)=U_{ls}/U_{l0}\). Moreover
\begin{equation}\label{eq:mesh}
 V_p(t)P_*(2\cos t)=\frac{2\ee\sin\theta}{\pi}\,D_j B_*\cos(\pi t/\ee).
\end{equation}
Both sides have the \(p\) distinct half-step zeros in one period and frequencies from \(-p/2\) to \(p/2\). Multiply by \(e^{\ii pt/2}\) to compare two polynomials. For the constant use \(s=0,\ t=\theta\). The residue of \(\mathsf{G}_0\dd X/(2\pi\ii)\) is \(D_j^{-2}/(2\pi\ii)\) there, and \(\mathcal{R}_0(\theta)=1\). Equivalently \(P_*'(x_0)=D_j^2 B_* R_0(x_0)\), where \(x_0\) here denotes the first mesh eigenvalue \(2\cos\theta\). This fixes the sign in \eqref{eq:mesh}. Substitution gives exactly
\begin{equation}\label{eq:integrand}
 W_p e^{\ii\phi/\ee}\dd t
     =\frac{-\ii \mathsf{G}_j\dd X}{2\pi}\,\mathcal{R}_j e^{\ii t^2/(2\ee)} .
\end{equation}
Zeros of \(L_j\) have no additional residues in this product.

Eliminate all but two adjacent rows. Their inverse has off-diagonal numerator \(b_i\). Comparing both cofactors yields
\[
 \frac{g_i}{\mathsf{G}_{i-1}}=\frac{R_i}{R_{i-1}},\qquad
 \frac{g_i}{\mathsf{G}_i}=\frac{L_{i-1}}{L_i},\qquad \mathcal{D}_i-g_i^2=g_i/b_i .
\]
Hence
\begin{equation}\label{eq:step}
 \begin{aligned}
 e^{\mathcal{L}_i}&=\sqrt{\mathcal{D}_i}/g_i
     =\frac{1+\sqrt{1+4b_i^2\mathcal{D}_i}}{2b_i\sqrt{\mathcal{D}_i}},\\
 \mathcal{R}_j&=\mathcal{R}_N\exp\left(2\sum_{i=j+1}^N\mathcal{L}_i\right),\qquad
 \mathcal{R}_N=\frac{\pi V_p(t)^2}{2\ee\sin\theta\cos(\pi t/\ee)\,\mathsf{G}_N}.
 \end{aligned}
\end{equation}
The second root in the first line is the continuation \(1+2b_i g_i\), also through a zero. The other factors are nonzero by the real spectra of the deleted blocks and the diagonal imaginary signs. No pointwise principal-root rule on a deformed path is needed.

\subsection{Uniform control through the simple zero of the link}
Write \(\chi(u)=B(u)\) and
\[
 \lambda(u)=X/2-1+\chi(u)+\sqrt{(X/2-1+\chi(u))^2-\chi(u)^2},
 \qquad \Theta(t,u)=2\arcsin\frac{\sin(t/2)}{\sqrt{\chi(u)}}.
\]
Then \(\lambda/\chi=e^{\ii\Theta}\). If
\[
 \mathcal{Q}(t,u)=\int_0^t\arccos\left(\frac{1-\cos u}{B(v)}-1\right)\dd v ,
\]
direct differentiation gives \(\partial_u\mathcal{Q}=-\Theta\), \(\mathcal{Q}(t,a)=Q_0(t)\). The logarithm at \(u=T\) is integrable.

On the infinite constant chain frozen at link \(u=i\ee\), the diagonal and neighbor entries of the resolvent are
\[
 \mathsf{G}^{(0)}=\frac1{\lambda-\chi^2/\lambda},\qquad
 g^{(0)}=\frac{\chi \mathsf{G}^{(0)}}{\lambda}.
\]
These follow by solving the two homogeneous outward equations with the smaller ratio \(\chi/\lambda\). On compact spectral patches in the lemma, resolvent kernels decay exponentially in index distance, uniformly in the row. Indeed conjugate by \(e^{\eta |k-k_0|}\) with small \(\eta>0\), first with a bounded exponent cutoff. The operator perturbation is \(O(\eta)\) in norm by its three diagonals. The spectral distance is bounded below, so the conjugated inverse is bounded. The same applies to the frozen operator.

To cover the terminal rows extend the analytic diagonal and the signed link formula a small fixed angular distance beyond \(T\). The joining link \(b_{N+1}\) is exactly zero, so the old inverse is unchanged. The added block has spectrum within \(O(\delta_1+\ee)\) of 2 by the row sum bound for extension width \(\delta_1\). Choose this width small on the given spectral patch. Elsewhere fill out the chain by uncoupled bounded rows with spectra away from the patch. At a link center the Taylor expansion of the entries about the frozen chain has a first variation odd under reflection in that center, with error bounded by \(C\ee^2(1+|k-i|)^2\) within a fixed angular distance. The remainder beyond that distance is exponentially suppressed. The resolvent identity to second order, summed with the preceding kernel bounds, gives
\[
 \mathsf{G}_{i-1}\mathsf{G}_i=(\mathsf{G}^{(0)})^2+O(\ee^2),\qquad g_i=g^{(0)}+O(\ee^2).
\]
The diagonal first variations are opposite and the off-diagonal one vanishes. The corresponding expansion for a single diagonal centered at its row has zero first variation by reflection as well.

Absolute error in \(g_i\) would not directly control its logarithm. Instead \(b_i/\chi=1+O(\ee^2)\) and \eqref{eq:step} give
\[
 \chi e^{\mathcal{L}_i}=\frac{\chi}{b_i}\frac{1+b_i g_i}{\sqrt{\mathcal{D}_i}}
                       =\lambda(u)+O(\ee^2).
\]
Since \(\lambda(T)=X-2\) stays separated from zero, \(\mathcal{L}_i=\ii\Theta(t,i\ee)+O(\ee^2)\) uniformly through the last positive link. This argument also proves local analytic control of the errors by working on slightly larger patches.

\subsection{The two terminal constants}
Put \(\chi_1=-\chi'(T)=\sin a/c\) and
\(g(u)=\log[\lambda(u)(T-u)/\chi(u)]\), so that \(g(T)=\log[(X-2)/\chi_1]\). Use the regular midpoint rule and Stirling's formula at \(n=N-j,\ T-a=(n+1/2)\ee\),
\begin{align*}
 \sum_{i=j+1}^N g(i\ee)&=\ee^{-1}\int_a^T g(u)\dd u-\tfrac12g(T)+O(\ee),\\
 \sum_{k=1}^n\log(k\ee)&=\ee^{-1}\int_0^{T-a}\log v\dd v+
                              \tfrac12\log(2\pi/\ee)+O(\ee).
\end{align*}
Subtract and exponentiate twice to obtain
\[
 \exp\left(2\sum_{i=j+1}^N\mathcal{L}_i\right)=
 \frac{\ee\chi_1}{2\pi(X-2)}
 \exp\left(\frac{2\ii}{\ee}\int_a^T\Theta(t,u)\dd u\right)[1+O(\ee)] .
\]
At the other end of \eqref{eq:step}, \(\mathsf{G}_N=1/(X-2)+O(\ee)\). The terminal sine product samples \([T,2\pi-T]\) at midpoints. Its integral log difference has derivative
\(\log(\sin[(T-t)/2]/\sin[(T+t)/2])=\ii\partial_t\mathcal{Q}(t,T)\)
with the continued lift. The reference argument \(\theta\) changes that integral from its value at zero by \(O(\ee^2)\) by evenness. It follows that
\begin{align*}
 V_p^2&=\frac{\sin(T-\theta)\sin\theta}{\sin^2 a}
                   e^{2\ii\mathcal{Q}(t,T)/\ee}[1+O(\ee)],\\
 \mathcal{R}_N&=\frac{2\pi(X-2)}{\ee\chi_1}
             e^{\ii[2\mathcal{Q}(t,T)-\pi t]/\ee}[1+O(\ee)] .
\end{align*}
The constants cancel exactly to leading order. The remaining factors in \eqref{eq:integrand}, using the frozen diagonal at \(a\), are
\[
 \mathcal{R}_j=e^{\ii[2Q_0(t)-\pi t]/\ee}[1+O(\ee)],\qquad
 -\ii \mathsf{G}_j\dd X=\frac{\sin a}{B(t)\sin k(t)}[1+O(\ee)]\dd t.
\]
The sign is positive in the continued coefficient at \(t=-\ii y\). This proves \eqref{eq:density}.

For the last real endpoint truncate the real logarithm of the terminal sine below at a fixed negative value and then remove the truncation in the integral. The discarded integral tends uniformly to zero by integrability of the logarithm. This gives the needed upper bound on the product. The lower spectral edge of the tail determinant for \(R_j\) is bounded below by
\(4c^2\sec^2(a/2)-2-O(\ee)>2\cos T\)
by row separation. Its normalized log determinant is therefore equicontinuous on a short final vertical, including the endpoint. The log link product has only the integrable simple zero handled above. Passing from positive height to the endpoint gives \(\ee\log|m_p|\le-2\Im Q_0+o(1)\) uniformly. The cosine denominator has no zero there since \(T/\ee\) is integral. This last estimate was used only where there is a strict loss gap.

\section{The closed axis and its integral longitude}\label{app:geometry}
In the two tetrahedra the simple third meridian has face word \(1,3,2,4\) with the two tree edges opposite. One way to check the marking is to use peripheral loops given by consecutive face pairs \((1,3),(3,2),(2,4),(4,1)\). Shared reflections cancel in their total product, and \(UW\) crosses the four faces in the stated order. Choose the first side of the double as in \eqref{eq:period}. Relabel the faces as \(1,2,3,4\) in this crossing order for the rest of this appendix.

Let \(p_i=X\cdot n_i\) be the products with the outward normals, let \(P\) cyclically permute the normals, and \(R_i\) denote reflection in face \(i\). Put \(u=2c\), \(H=R_1P\). Then
\[
 H(p)=(-p_4,p_1+u p_4,p_2+u p_4,p_3+u p_4).
\]
An eigenvalue \(\lambda\) satisfies \(\xi^2-u\xi-2-u=0\), \(\xi=\lambda+\lambda^{-1}\), by eliminating successively from the first three rows. The two roots are \(\xi_\pm=(u\pm\sqrt{(u+2)^2+4})/2\). Here \(\xi_+>2,\ 1<v=-\xi_-<\sqrt2\). The two real reciprocal eigenvectors span the axis plane. Its successive crossings, up to future normalization, are
\[
 X_0=(-1,-v,-1,0),\qquad X_1=(0,-1,-v,-1).
\]
Indeed \(HX_0=X_1\), \(H^2X_0-\xi_+HX_0+X_0=0\) by the quadratic, and both are positive combinations of vertex rays. Their open chord has strictly negative face products. Reflect successively in the exit faces. In the original two cells one obtains this chord and its three cyclic translates. The return is \(H^4=R_1R_2R_3R_4\). The translation per step is \(\arcosh(\xi_+/2)\), and the normal rotation is \(\varphi=\arccos(\xi_-/2)\) in the chosen orientation. Substitution in \eqref{eq:t0} gives
\[
 4\arcosh(\xi_+/2)=2y_0,\qquad 4\varphi=2x_0+2\pi,\qquad
             2\pi/3<\varphi<3\pi/4 .
\]

Use projective coordinates \(q_i=p_i/\sum_k p_k\), \(r=q_1+q_3\), and
\[
 A=(q_1-q_3)/(q_1+q_3),\qquad B=(q_2-q_4)/(q_2+q_4).
\]
The four crossings project to side midpoints. The two ratios vary strictly monotonically along the positive linear interpolation of adjacent endpoint rays. Each arc is therefore simple and in the indicated quadrant. Chords in the same tetrahedron lie in opposite quadrants. The curve is embedded away from the graph, as illustrated in Figure~\ref{fig:chords}. Sliding \(r\) to \(1/2\) along the curve is an isotopy to the measured section circle. The isotopy extends to a small thickening by a cutoff near the two ends of the product.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.38cm,y=1.38cm,font=\small]
 \foreach \dx/\cell in {0/I,3.65/II}{
  \begin{scope}[shift={(\dx,0)}]
   \draw (-1,-1) rectangle (1,1);
   \foreach \x/\y/\dir/\lab in {-1/0/left/1,0/-1/below/2,1/0/right/3,0/1/above/4}
    \fill (\x,\y) circle (1.5pt) node[\dir=1pt]{\(\lab\)};
   \foreach \x in {-1,1} \foreach \y in {-1,1}
     \draw[fill=white] (\x,\y) circle (2.1pt);
   \node at (0,0) {\(\mathrm{\cell}\)};
   \ifdim\dx pt=0pt
    \draw[directed] (0,1) to[bend right=10] (-1,0);
    \draw[directed] (0,-1) to[bend right=10] (1,0);
   \else
    \draw[directed] (-1,0) to[bend right=10] (0,-1);
    \draw[directed] (1,0) to[bend right=10] (0,1);
   \fi
  \end{scope}
 }
\end{tikzpicture}
\caption{The two section squares after relabeling the faces in crossing order. Glue sides with the same number. Open circles mark the old graph. The arrows orient the section circle.}
\label{fig:chords}
\end{figure}

To fix the lift of the longitude follow the direction of increasing \(r\). On the doubled section its push-off is disjoint from the disk bounded by the circle, after forgetting the graph. This gives the zero-linking framing. In homogeneous face coordinates it is represented by \(Jq\), \(J=\diag(1,-1,1,-1)\), up to positive scale and a multiple of \(q\). It is tangent to the crossed face and transverse to the chord, since its projection to the square vanishes. Project it in the development to the fixed normal plane of the geodesic. The direction never vanishes and along each chord it follows a positive combination of the endpoint vectors. It therefore traverses their short angle. At a crossing \(JP=-PJ\) and the reflection fixes tangent vectors to the face, so the next normal is obtained by \(-H\). The short increment is \(\varphi-\pi\). Its full advance \(4(\varphi-\pi)=2x_0-2\pi\) gives precisely the real part of \(l_S\) in \eqref{eq:period}. An integral shift by the meridian, harmless for the smooth trace, would change the off-shell marking.

% Keep the acknowledgment and bibliography together when they fit.
\ifdim\pagetotal>.45\textheight\newpage\fi
\section*{Acknowledgment}
A generative AI tool (AI) assisted with drafting and checking the analytic presentation.


\begin{thebibliography}{99}
\small
\bibitem{TW} Y. U. Taylor and C. T. Woodward.
\emph{\(6j\) symbols for \(U_q(\mathfrak{sl}_2)\) and non-Euclidean tetrahedra}. \arx{math/0305113}, especially Section 8.
\bibitem{BY} G. Belletti and T. Yang.
\emph{Asymptotics of quantum \(6j\)-symbols and generalized hyperbolic tetrahedra}. \arx{2308.13864}.
\bibitem{CY} Q. Chen and T. Yang. \emph{Volume conjectures for the Reshetikhin--Turaev and the Turaev--Viro invariants}. \arx{1503.02547}.
\bibitem{GGZ} M. Geiller, C. Goeller and C. Zwikel.
\emph{3d gravity in Bondi-Weyl gauge: charges, corners, and integrability}. \arx{2107.01073}.
\bibitem{Raey} J. Raeymaekers. \emph{Quantization of conical spaces in 3D gravity}. \arx{1412.0278}.
\bibitem{Raey2} J. Raeymaekers. \emph{Conical spaces, modular invariance and \(c_{p,1}\) holography}. \arx{2012.07934}.
\bibitem{Ushijima} A. Ushijima. \emph{A volume formula for generalized hyperbolic tetrahedra}. \arx{math/0309216}.
\bibitem{Rivin} I. Rivin. \emph{Volumes and degeneration---on a conjecture of J. W. Milnor}. \arx{math/0512065}.
\bibitem{Milnor} J. W. Milnor. \emph{Hyperbolic geometry and volume}. Chapter 7 of W. P. Thurston, \emph{The Geometry and Topology of Three-Manifolds}, \href{https://library.slmath.org/books/gt3m/PDF/7.pdf}{Theorem 7.2.1}.
\bibitem{BTZ} M. Ba\~nados, C. Teitelboim and J. Zanelli.
\emph{The Black Hole in Three Dimensional Space Time}. Phys. Rev. Lett. 69 (1992), 1849--1851. \arx{hep-th/9204099}.
\bibitem{BHTZ} M. Ba\~nados, M. Henneaux, C. Teitelboim and J. Zanelli.
\emph{Geometry of the 2+1 Black Hole}. Phys. Rev. D 48 (1993), 1506--1525. \arx{gr-qc/9302012}.
\bibitem{BCR} I. Basile, A. Campoleoni and J. Raeymaekers.
\emph{A note on the admissibility of complex BTZ metrics}. \arx{2301.11883}.
\bibitem{BBM} P. Belkale, P. Brosnan and S. Mukhopadhyay.
\emph{Hyperplane arrangements and tensor product invariants}. \arx{1611.01861}.
\bibitem{CMS} F. Callegaro, D. Moroni and M. Salvetti.
\emph{Cohomology of affine Artin groups and applications}. \arx{0705.2823}.
\bibitem{FW} P. J. Forrester and S. O. Warnaar.
\emph{The importance of the Selberg integral}. Bull. Amer. Math. Soc. 45 (2008), 489--534. \arx{0710.3981}.
\bibitem{MY} K. Mimachi and M. Yoshida.
\emph{Intersection numbers of twisted cycles and the correlation functions of the conformal field theory II}. \arx{math/0208097}.
\bibitem{Kauffman} L. H. Kauffman. \emph{Knot diagrammatics}. \arx{math/0410329}.
\bibitem{Morrison} K. Morrison. \emph{A formula for the Jones--Wenzl projections}. \arx{1503.00384}.
\bibitem{II} C. Shen. \emph{Coherence and collective geometry in a twelve-source transition}. Companion manuscript, 27 December 2026.
\end{thebibliography}
\end{document}